\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[width=150mm,height=237mm,centering,headsep=14pt]{geometry}
\usepackage{xcolor,etoolbox}
\usepackage{tcolorbox}
\newif\ifprintcopy
\printcopyfalse
\definecolor{Navy}{HTML}{14355F}
\definecolor{Ocean}{HTML}{1554A1}
\definecolor{Teal}{HTML}{006C70}
\definecolor{Berry}{HTML}{992647}
\definecolor{Wash}{HTML}{EFF5FC}
\definecolor{Hairline}{HTML}{9CB6CF}
\ifprintcopy
  \colorlet{Navy}{black}\colorlet{Ocean}{black}
  \colorlet{Teal}{black}\colorlet{Berry}{black}
  \colorlet{Wash}{white}\colorlet{Hairline}{black!50}
\fi
\usepackage[unicode,bookmarksnumbered,bookmarksdepth=2,linktoc=all,colorlinks=true,
  linkcolor=Ocean,citecolor=Teal,urlcolor=Ocean]{hyperref}
\hypersetup{pdftitle={Large multiplicative sums and nearby zeros of Dirichlet series},
 pdfauthor={Zikang Dong, Ruihua Wang, Weijia Wang, and Hao Zhang}}
\allowdisplaybreaks[1]
\makeatletter
\patchcmd{\@maketitle}{\topskip42\p@}{\topskip26\p@}{}{}
\patchcmd{\@maketitle}{\dimen@34\p@}{\dimen@23\p@}{}{}
\patchcmd{\@settitle}{\bfseries}{\fontsize{13}{16}\selectfont\bfseries\color{Navy}}{}{}
\patchcmd{\@setauthors}{\@topsep30\p@}{\@topsep25\p@}{}{}
\patchcmd{\@setauthors}{\centering}{\centering\color{Teal}}{}{}
\patchcmd{\section}{\scshape}{\scshape\color{Ocean}}{}{}
\patchcmd{\subsection}{\bfseries}{\bfseries\color{Teal}}{}{}
\expandafter\patchcmd\csname\string\proof\endcsname{\itshape}{\itshape\color{Teal}}{}{}
\patchcmd{\@setsubjclass}{\itshape}{\itshape\color{Teal}}{}{}
\patchcmd{\@setkeywords}{\itshape}{\itshape\color{Teal}}{}{}

\let\amsmark\maketag@@@
\def\maketag@@@#1{\amsmark{\textcolor{Ocean}{#1}}}
\let\amsqed\qedsymbol
\renewcommand{\qedsymbol}{\textcolor{Teal}{\amsqed}}
\newcommand{\HeaderRule}{%
  \rlap{\raisebox{-5.5pt}[0pt][0pt]{\color{Hairline}\rule{\textwidth}{.38pt}}}%
  \rlap{\raisebox{-5.5pt}[0pt][0pt]{\color{Teal}\rule{24pt}{1.05pt}}}}
\pretocmd{\@evenhead}{\HeaderRule\color{Navy}}{}{}
\pretocmd{\@oddhead}{\HeaderRule\color{Navy}}{}{}
\apptocmd{\th@plain}{\thm@headfont{\bfseries\color{Ocean}}}{}{}
\apptocmd{\th@remark}{\thm@headfont{\itshape\color{Teal}}}{}{}
\newcommand{\PaperContents}{%
  \begingroup
  \c@tocdepth=1\relax
  \renewcommand{\contentsnamefont}{\normalfont\scshape\color{Navy}}%
  \renewcommand{\tocsection}[3]{%
    \makebox[2.1em][r]{\@ifnotempty{##2}{\color{Teal}\bfseries ##2.}}%
    \hspace{.9em}##3}%
  \renewcommand{\l@section}[2]{%
    \par\addvspace{6.5pt}\noindent\hspace*{1.9em}##1\nobreak
    \hskip.7em{\color{Hairline}\leaders\hbox to .52em{\hss.\hss}\hfill}%
    \nobreak\makebox[2em][r]{##2}\hspace*{1.9em}\par}%
  \pdfbookmark[1]{Contents}{paper-contents}%
  \tableofcontents
  \endgroup
  \clearpage}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\tcolorboxenvironment{theorem}{
  colback=Wash,colframe=Ocean,sharp corners,
  boxrule=0pt,leftrule=2.2pt,boxsep=0pt,
  left=8pt,right=10.2pt,top=7pt,bottom=7pt,after upper={\par\unskip},
  width=\dimexpr\linewidth+20.4pt\relax,
  enlarge left by=-10.2pt,enlarge right by=-10.2pt,
  before skip=7pt,after skip=7pt}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{avglemma}{Averaging lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\Zcal}{\mathcal{Z}}
\newcommand{\Ncal}{\mathcal{N}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\Lapl}{\mathcal L}
\newcommand{\Bbox}{\mathcal B}
\newcommand{\Ract}{M_{\mathrm{act}}}
\newcommand{\ddist}{\mathfrak d}
\newcommand{\sumn}{\mathcal A}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\Wcount}{\mathcal W}
\newcommand{\avlog}{\mathcal M_y}
\newcommand{\Escale}{E}
\begin{document}
\title[Large multiplicative sums]{Large multiplicative sums and nearby zeros\\ of Dirichlet series}
\author{Zikang Dong}
\address{(Zikang Dong) School of Mathematical Sciences, Soochow University,
Suzhou 215006, P. R. China}
\email{zikangdong@gmail.com}
\author{Ruihua Wang}
\address{(Ruihua Wang) School of Fundamental Sciences, Hainan Bielefeld
University of Applied Sciences, Danzhou 578101, P. R. China}
\email{ruih.wan9@gmail.com}
\author{Weijia Wang}
\address{(Weijia Wang) School of Mathematics, Shandong University,
Jinan 250010, P. R. China}
\email{weijiawang@amss.ac.cn}
\author{Hao Zhang}
\address{(Hao Zhang) School of Mathematics, Hunan University,
Changsha 410082, P. R. China}
\email{zhanghaomath@hnu.edu.cn}

\begin{abstract}
Let $F$ be the Dirichlet series of a multiplicative function in
$\mathcal C(1)$ and put $y=\log x$. Suppose that $F$ is
holomorphic and bounded by $\exp M$ on
$1-\delta\le\re s\le2$, $|\im s|\le H+\delta$, with $M,H\ge1$
and $0<\delta\le1/4$. If the partial sum has modulus $x/N$ and
$H\ge cN$, we find one $|\phi|\le cN$ such that the disk about
$1+\ii\phi$ of radius
\[
 R_M=C(L/y)\left(1+\frac{\log(2+M/L)}{1+\log(L/k)}\right)
\]
contains at least $2k$ zeros whenever $c\log(2N)\le L\le y/2$,
$1\le k\le L$ and $R_M\le\delta$. If this disk contains at most
$K$ zeros, more than $k$ lie within $\min\{R_M,R_K\}$.
Averaging the order of a Taylor polynomial gives a weighted
version using a normalized area integral of $\log^+(|F|/y)$
over a left half-disk.
If every disk of radius $\delta$ at height $|u|\le H$ contains
fewer than $2k$ zeros, the normalized sum is
$O(H^{-1}+\exp(-bE_k))$ for $E_k\ge Bk$, where
$E_k=\min\{\delta y,U\log(2+U/k)\}$ and
$U=\delta y/\log(2+M/(\delta y))$.
We also give an estimate using different zero counts on two
concentric disks. Real completely multiplicative examples show
that both radius bounds and the cancellation exponent have the
correct order in the ranges considered. For every prescribed
count we show that the ordinate weight cannot decay faster
by any divergent factor when the radius may vary with height.
For cancellation with fixed radii, put $Z=E/k$ and $P=\log(2+Z)$.
For the ordinate multiplier $\eta Z^2/P$ we determine which $\eta>0$
allow a saving $\exp(-cE/P)$ for each count and uniformly in $k$.
The uniform threshold is $1/(4\pi)$. The optimal uniform $c$ has
order $\epsilon^2$ as $\epsilon=1-2\sqrt{\pi\eta}\downarrow0$.
Its ratio to $\epsilon^2$
has upper limit strictly below one.
We apply the method to zeta sums.
\end{abstract}
\let\SavedTitleCase\uppercasenonmath
\renewcommand{\uppercasenonmath}[1]{}
\maketitle
\let\uppercasenonmath\SavedTitleCase
\PaperContents

\section{Introduction}\label{sec:intro}
When does a large partial sum of a multiplicative function force
zeros of its Dirichlet series near $\re s=1$?
We ask how much local information on the series suffices to locate
these zeros, and how the radius changes if only a few zeros are
required. The two questions are linked. A smaller target count lets
us work in a smaller disk, which in turn gives cancellation for
shorter sums.

\subsection{A local inverse theorem}
Let $f$ be multiplicative with $f(1)=1$. We use the class
$\mathcal C(1)$ of Granville, Harper and Soundararajan~\cite{GHS}.
For $\re s>1$ we have absolutely convergent series
\begin{equation}\label{eq:class}
 F(s)=\sum_{n\ge1}\frac{f(n)}{n^s},\qquad
 \log F(s)=\sum_{n\ge2}\frac{\Lambda_f(n)}{n^s\log n},
 \qquad |\Lambda_f(n)|\le\Lambda(n),
\end{equation}
where $\Lambda$ is the von Mangoldt function and the logarithm
tends to zero as $\re s\to\infty$. In particular $F$ has no zeros
in this half-plane. Exponentiating the second series and majorizing
its coefficients by those of $\log\zeta$ gives $|f(n)|\le1$.
Every completely multiplicative $f$ with $|f|\le1$ belongs to
this class, with $\Lambda_f(n)=f(n)\Lambda(n)$.

For $x>1$ put $y=\log x$ and $S_f(x)=\sum_{n\le x}f(n)$.
For $0<\delta\le1/4$ and $H,M\ge1$ our hypothesis is
\begin{equation}\label{eq:box}
 \begin{gathered}
 \mathcal B(\delta,H)=\{s:1-\delta\le\re s\le2,\ |\im s|\le H+\delta\},\\
 F\ \text{is holomorphic on a neighborhood of }\mathcal B(\delta,H),
 \qquad \max_{\mathcal B(\delta,H)}|F|\le\exp M .
 \end{gathered}
\end{equation}
Write $n_F(u,r)$ for the number of zeros in the open disk
$|s-(1+\ii u)|<r$, counted with multiplicity. The parameters $L$
and $k$ below are real. All unspecified constants are absolute.

\begin{theorem}\label{thm:box}
There exist constants $c,C\ge2$ with the following property.
Assume \eqref{eq:box}, $|S_f(x)|=x/N$ and $H\ge cN$.
There is one $\phi\in\mathbb R$ with $|\phi|\le cN$ such that
\begin{equation}\label{eq:boxcount}
 \color{Berry}
 n_F(\phi,R_M(L,k))\ge 2k,\qquad
 R_M(L,k)=C\frac{L}{y}
 \left(1+\frac{\log(2+M/L)}{1+\log(L/k)}\right)
\end{equation}
simultaneously for all $c\log(2N)\le L\le y/2$ and $1\le k\le L$
for which $R_M(L,k)\le\delta$. Moreover, if the disk in
\eqref{eq:boxcount} contains at most $K$ zeros, then
\[
 \color{Berry}
 n_F\bigl(\phi,\min\{R_M(L,k),R_K(L,k)\}\bigr)> k .
\]
\end{theorem}

The height $\phi$ is selected by a finite Mellin integral in
Proposition~\ref{prop:point}, before $L$ and $k$ are chosen.
Proposition~\ref{prop:local} then uses \eqref{eq:class} and a
bound on one circle to count zeros. For fixed $k$, the smallest
radius in \eqref{eq:boxcount} occurs at
$L_*=\max\{k,c\log(2N)\}$ whenever the range is nonempty.
Indeed, putting $p=1+\log(L/k)$ gives
\[
 \frac{y}{C}\frac{\partial R_M}{\partial L}
 =1+\frac{p-1}{p^2}\log(2+M/L)-\frac{M}{(2L+M)p}>0 .
\]
Thus the same height works for all the minimal radii as $k$ varies.
Theorem~\ref{thm:two} refines both counts using weights.

\newpage
\subsection{Cancellation and the length of the sum}
For $k\ge1$ put
\begin{equation}\label{eq:Ek}
 \color{Berry}
 \Delta=\delta y,\qquad U=\frac{\Delta}{\log(2+M/\Delta)},\qquad
 E_k=\min\{\Delta,\ U\log(2+U/k)\}.
\end{equation}

\begin{theorem}\label{thm:cancel}
There are absolute constants $b>0$ and $B\ge1$ such that the
following holds under \eqref{eq:box}. If $k\ge1$, $E_k\ge Bk$ and
$n_F(u,\delta)<2k$ for every $|u|\le H$, then
\begin{equation}\label{eq:cancel}
 \color{Berry}
 \frac{|S_f(x)|}{x}\ll \frac1H+\exp(-bE_k).
\end{equation}
\end{theorem}

The ratio $M/\Delta$ in \eqref{eq:Ek} comes from retaining $L$
in the denominator of $M/L$ when solving the radius inequality.
Section~\ref{sec:smooth} quantifies the gain for growing $k$.
In the range $M\le\Delta/8$ we obtain cancellation without any
condition on the zeros. Corollary~\ref{cor:sharp-cancel} gives
matching examples for \eqref{eq:cancel} when the growth is large.

Let $\log_j$ denote the $j$-fold iterated natural logarithm. For
sufficiently large $M$ define
\begin{equation}\label{eq:G}
 G(M)=\frac{\log M\,\log_2 M}{\log_3 M}.
\end{equation}

\begin{corollary}\label{cor:box}
Fix $0<\delta\le1/4$ and $\eta>0$. There exists $D=D(\delta,\eta)$
such that, under \eqref{eq:box} with $M$ sufficiently large,
\[
 y\ge D G(M),\quad H\ge y^\eta,\quad
 n_F(u,\delta)<\sqrt{\log y}\quad (|u|\le H)
 \quad\Longrightarrow\quad |S_f(x)|\ll_{\delta,\eta} x/y^\eta .
\]
The same conclusion holds if, for fixed $A>0$ and sufficiently
large $D_1=D_1(\delta,\eta,A)$, the count hypothesis is replaced by
\[
 n_F(u,\delta)\le(\log M)^A,\qquad
 n_F(u,D_1\log_2 M/\log M)<\sqrt{\log y}\qquad(|u|\le H).
\]
The order of $G(M)$ is necessary even for zero-free rectangles.
\end{corollary}

Section~\ref{sec:smooth} tests both branches of $E_1$ and the term $1/H$.

\subsection{A family with zeros in shrinking disks}
The following example tests the radius in Theorem~\ref{thm:box}
by locating zeros near every permissible center. It also shows
where the zero count enters Theorem~\ref{thm:cancel}.

\begin{theorem}\label{thm:family}
For sufficiently large real $Y$, let
\begin{equation}\label{eq:familypars}
 \lambda=Y^{-2/3},\quad x=\exp(Y/2),\quad
 H=\exp(3Y^{1/3}/5),\quad \delta=1/4,\quad M=Y.
\end{equation}
There exists a real completely multiplicative function $f=f_Y$
with $|f|\le1$ satisfying \eqref{eq:box} and
\begin{equation}\label{eq:familymean}
 f(n)=n^{-\lambda}\quad(n\le x),\qquad
 \frac{S_f(x)}{x}\sim\exp(-Y^{1/3}/2).
\end{equation}
Uniformly for $|v|\le H$, we have $n_F(v,\lambda)=0$ and, for
$\lambda<r\le\delta$,
\begin{equation}\label{eq:familycount}
 \color{Berry}
 -2\le n_F(v,r)-\frac{Y}{\pi}\sqrt{r^2-\lambda^2}
 \le C_1Y^{1/3}
\end{equation}
with an absolute constant $C_1$.
\end{theorem}

For this family let $N=x/S_f(x)$ and $L=c\log(2N)$. For each fixed
$0<\varepsilon<1$ and $1\le k\le L^{1-\varepsilon}$, the
infimum of the radii capturing $k$ zeros is asymptotic to
$\lambda$, and $R_M(L,k)\asymp_\varepsilon\lambda$. At the other extreme, $n_F(v,\delta)<\Delta$ for
all $|v|\le H$, but \eqref{eq:cancel} fails with $k=\Delta$
if the condition $E_k\ge Bk$ is dropped.
Section~\ref{sec:construction} proves the theorem and these
consequences.

\newpage
\subsection{Sharpness of the radius and the cancellation exponent}
We now allow $k$ to grow all the way to $L$. The next construction
limits the number of zeros in a strip. Fix $c,C$ as in the proof
of Theorem~\ref{thm:box} in Section~\ref{sub:inverse-proof} and put
\begin{equation}\label{eq:act}
 \Ract(\delta,H)=
 \max\{1,\log\max_{s\in\Bbox(\delta,H)}|F(s)|\},\qquad
 p=1+\log(L/k).
\end{equation}
Thus the growth parameter in the examples is the smallest one
allowed by \eqref{eq:box}.

\begin{theorem}\label{thm:sharp-radius}
There are constants $\theta>0$ and $0<\gamma<1$ depending only on $c,C$.
Let $L\to\infty$, $1\le k\le L$, and let $D$ satisfy
\[
 1\le p\le D,\qquad D=o(\exp(\theta L)).
\]
For each such sequence and all sufficiently large $L$, one can choose
a real completely multiplicative $f$ with $|f|\le1$ and parameters
$x,H,\delta$ satisfying \eqref{eq:box} with $M=\Ract(\delta,H)$
so that $S_f(x)\ne0$ and, for $N=x/|S_f(x)|$,
\begin{align}
 &H\ge cN,\qquad c\log(2N)\le L\le y/2,\qquad
 \log N\asymp L,\qquad y\asymp \ee^{\theta L}L/p,\label{eq:param}\\
 &\log(M/L)\asymp D,\qquad
 R_M(L,k)\asymp D\ee^{-\theta L},\qquad R_M(L,k)\le\delta,\label{eq:scal}\\
 &\color{Berry} n_F(v,\gamma R_M(L,k))<k,\qquad n_F(0,R_M(L,k))\ge 2k\qquad (|v|\le H).\label{eq:lb}
\end{align}
If $D\ge L$ we can take $\delta=1/4$, with $R_M(L,k)=o(\delta)$.
The implied constants are uniform in $L,k,D$, including bounded
$D$. The threshold in $L$ may depend on the sequence through
$D\ee^{-\theta L}\to0$.
\end{theorem}

To state the consequence for the best possible choice of height,
write
\[
 \ddist_k=\inf\{0<r\le\delta:n_F(v,r)\ge k
                         \text{ for some } |v|\le cN\}.
\]
Theorem~\ref{thm:sharp-radius} gives $\gamma R_M(L,k)\le\ddist_k\le R_M(L,k)$.
The upper bound holds at height zero.
In particular the factor $\log(2+M/L)$ is necessary for
$k\asymp L$ as $M/L\to\infty$. For each fixed $0<\alpha\le1$,
Section~\ref{sub:endpoint} gives examples with $\delta=1/4$ and
\begin{equation}\label{eq:endpoint}
 \color{Berry}
 L=c\log(2N),\qquad k=\alpha L,\qquad
 \ddist_k\asymp_\alpha\frac L y\log(2+M/L).
\end{equation}
The examples vary with the parameters and test the uniform order
in $\mathcal C(1)$. They make no claim about the best constants or
a fixed arithmetic $L$-function.

For cancellation we use a narrower rectangle for the same
functions. Denote its width by $\delta_0$, let $M_0=\Ract(\delta_0,H)$ and put
\begin{equation}\label{eq:narrow}
 \Delta_0=\delta_0 y,\qquad
 U_*=\frac{\Delta_0}{\log(2+M_0/\Delta_0)},\quad
 E_k^*=\min\{\Delta_0,U_*\log(2+U_*/k)\}.
\end{equation}

\begin{corollary}\label{cor:sharp-cancel}
The examples in Theorem~\ref{thm:sharp-radius} can be chosen
with a width $0<\delta_0<\delta$ for which
\begin{align}
 &n_F(v,\delta_0)<k\quad (|v|\le H),\qquad
     \log(M_0/L)\asymp D,\qquad \Delta_0\asymp DL/p,\label{eq:sharp-count}\\
 &\color{Berry}
 \log\frac{x}{|S_f(x)|}\asymp E_k^*\asymp L,\qquad
                       \frac{\log H}{E_k^*}\longrightarrow\infty .
                       \label{eq:sharp-exponent}
\end{align}
For $k>1$ the same examples satisfy $n_F(0,\delta_0)\asymp k$ and
$n_F(0,\delta_0)=\eta k+O(k/D+1)$ for a fixed $\eta>0$.
For every fixed $B\ge1$ there exists $\varepsilon_0>0$ such that
$1\le k\le\varepsilon_0L$ ensures $E_k^*\ge Bk$.
\end{corollary}

For $B$ from Theorem~\ref{thm:cancel} and $k\le\varepsilon_0L$,
no exponent of larger order along these examples can replace
$E_k$ uniformly in \eqref{eq:cancel}. When $D/p\to\infty$,
the second term in \eqref{eq:narrow} is $o(\Delta_0)$.
This tests the dependence on $k$ even for disks containing many zeros.
Sections~\ref{sec:models}--\ref{sec:finish} give the construction and
prove both sharpness results.

\newpage
\subsection{Local growth and two concentric disks}\label{sub:twointro}
If the outer disk in Theorem~\ref{thm:box} contains $O(k)$ zeros,
then more than $k$ of them lie within $O(L/y)$ of its center, regardless
of $M$. To quantify this dependence we weight each zero by its
distance from the line and from the selected height.

For $z_v=1+\ii v$ and $r>0$ such that $F$ is holomorphic on a
neighborhood of $|z-z_v|\le r$, write
\begin{equation}\label{eq:avlog}
 \avlog(v,r)=\frac{1}{\pi r^2}\iint_{\substack{|z-z_v|<r\\\re z<1}}
       \log^+\frac{|F(z)|}{y}\,\dd A(z),
\end{equation}
where $\dd A$ is plane area and $\log^+ t=\max\{\log t,0\}$
with value zero at $t=0$. For $0<u\le r$ and $\sigma\ge0$ set
\begin{equation}\label{eq:W}
 \Wcount_\sigma(v,u;r)=
 \sum_{|\rho-z_v|<u}
 \exp\left(-\sigma\left(1-\re\rho+\frac{(\im\rho-v)^2}{r}\right)\right).
\end{equation}
Zeros are counted with multiplicity. For fixed $v,r$, the count
in \eqref{eq:W} increases weakly with $u$ and decreases weakly
with $\sigma$ by \eqref{eq:class}. At $\sigma=0$ it is $n_F(v,u)$.
In this and the next subsection assume $f\in\mathcal C(1)$,
$0<\delta\le1/4$, $H\ge1$ and holomorphy as in \eqref{eq:box},
with no prescribed bound on $|F|$. Define $R_X$ by
\eqref{eq:boxcount} for any $X\ge0$.

\begin{theorem}\label{thm:two}
With $c,C$ as in Theorem~\ref{thm:box}, suppose $|S_f(x)|=x/N$
and $H\ge cN$. One height $|\phi|\le cN$ works simultaneously for all
\[
 c\log(2N)\le L\le y/2,\quad 1\le k\le L,\quad
 R_{\avlog(\phi,r)}(L,k)\le r\le\delta.
\]
Let $p=1+\log(L/k)$, $\sigma=py/(12800L)$ and
$K=\Wcount_\sigma(\phi,r;r)$. For every integer $h\ge1$ put
$u_h=\min\{r,2^{16}(L/y)(1+h/p)\}$. Then
\begin{equation}\label{eq:twomass}
 \color{Berry}
 \Wcount_\sigma(\phi,u_h;r)+\ee^{-h}K\ge2k .
\end{equation}
In particular $K\ge2k$ and
\begin{equation}\label{eq:twomin}
 \color{Berry}
 \Wcount_\sigma(\phi,\min\{r,R_K(L,k)\};r)>k.
\end{equation}
\end{theorem}

If the disk of radius $u_h$ contains fewer than $k$ zeros,
the outer weighted count exceeds $\ee^h k$.
Section~\ref{sub:sharp-two} tests this dependence on $h$.
Proposition~\ref{prop:weight} and Theorem~\ref{thm:ord} test the
two terms in the weight separately for each prescribed $k$.

\subsection{Cancellation with two zero counts}\label{sub:twocancel}
For $X\ge0$ and $r>0$ denote by $\Escale_k(X,r)$ the exponent
in \eqref{eq:Ek} with $M,\delta$ replaced by $X,r$. In particular,
\[
 V=\frac{ry}{\log(2+X/(ry))},\qquad
 \Escale_k(X,r)=\min\{ry,V\log(2+V/k)\}.
\]
This is nonincreasing in $X$. We first state the consequence with
ordinary counts. Fix $k\ge1$, $X,K\ge0$ and $0<u\le r\le\delta$.
Suppose that for every $|v|\le H$ we have
\begin{equation}\label{eq:counts2}
 n_F(v,u)\le k,\qquad n_F(v,r)\le K,\qquad \avlog(v,r)\le X.
\end{equation}
Then
\begin{equation}\label{eq:two-exp}
 \color{Berry}
 E=\min\{\Escale_k(X,r),\Escale_k(K,u)\}\ge Bk
 \quad\Longrightarrow\quad
 |S_f(x)|/x\ll H^{-1}+\ee^{-bE}.
\end{equation}
The growth bound is used at the outer radius. The inner exponent uses the outer zero count $K$ in place of $X$.

\begin{theorem}\label{thm:two-cancel}
There are absolute constants $b>0$ and $B\ge1$ with the following
property. Fix a target $E>0$. For each $|v|\le H$ suppose that
there exist $k\ge1$ and $0<u\le r\le\delta$ such that, with
\[
 \sigma=\frac yE\log(2+E/k),\qquad K=\Wcount_\sigma(v,r;r),
\]
one has
\begin{equation}\label{eq:two-test}
 \Wcount_\sigma(v,u;r)\le k,\qquad
 Bk\le E\le\min\{\Escale_k(\avlog(v,r),r),\Escale_k(K,u)\}.
\end{equation}
Then $|S_f(x)|/x\ll H^{-1}+\exp(-bE)$.
\end{theorem}

The radii and $k$ may vary with $v$. Equations
\eqref{eq:counts2}--\eqref{eq:two-exp} follow by monotonicity.
For example, set $\delta=r=1/4$, $X=\exp(\sqrt y)$, $K=y$,
$k=1$ and $u=(\log y)/\sqrt y$. Then
\[
 \Escale_1(X,r)\asymp\Escale_1(K,u)\asymp\sqrt y\log y,
 \qquad \Escale_1(X,u)\asymp\log y\,\log_2 y .
\]
The inner zero-free disk with the same growth bound $X$ gives
the smaller exponent. At the outer radius, any target $j>K/2$
fails the condition $\Escale_j(X,r)\ge Bj$ since $ry=K/4$.
Section~\ref{sub:sharp-two} tests the inner exponent.
Proposition~\ref{prop:ord-fixed} treats fixed radii and a common $k$.
For the multiplier $\eta Z^2/\log(2+Z)$ with $Z=E/k$ and
$\epsilon=1-2\sqrt{\pi\eta}\downarrow0$, the optimal uniform coefficient
of $E/\log(2+Z)$ is of order $\epsilon^2$ and is at most
$(1-\kappa)\epsilon^2$ for some absolute $\kappa>0$
(Theorems~\ref{thm:eta}, \ref{thm:gap} and~\ref{thm:strict}).
For fixed $k>1$ the threshold is larger, and for $k=1$ every
fixed $\eta>0$ is admissible (Proposition~\ref{prop:eta-k}).

\subsection{Relation to earlier work}
Our starting point is the inverse theorem of Granville and
Soundararajan~\cite[Theorem~1.3]{GS18}. For a primitive character of
conductor $q$ they assume $\sqrt{\log q}\le y\le(\log q)/2$
and a sum of modulus $x/N$ with $1\le N\le y^{1/100}$.
One center then serves for all $cN^6\le L\le y/2$, with at least
$L/360$ zeros in a disk of radius $L\log q/y^2$. For related
work on cusp forms see Lamzouri~\cite{Lam} and Frechette,
Gerbelli-Gauthier, Hamieh and Tanabe~\cite{FGHT}.
Kerr, Klurman and Thorner~\cite[Theorem~1.3]{KKT} obtain radii of the form
\[
 \frac{L}{y}\left(\frac{\log\mathfrak C}{y}\right)^d,
 \qquad 0<d\le1/2,
\]
for a class of $L$-functions of analytic conductor $\mathfrak C$,
with different restrictions on $L$ and $y$. Their hypotheses require
an entire completed function and, in degree one,
$y\ge(\log\mathfrak C)^{49/50}$.
Their use of an Euler product together with a sum over zeros
in \cite[Section~4]{KKT} is particularly relevant here.

The mean-value estimates of \cite{GHS,GS03} relate sums to Euler
products on or to the right of $\re s=1$. Our first step moves
to the left by at most $K\log(2N)/y$. In the second step we
remove the zeros in a disk and estimate the Taylor remainder of
the logarithm of the resulting function. Each removed zero costs
at most $3\exp(p)$, where $p=1+\log(L/k)$. This choice makes
$k\exp(p)=\ee L$. Averaging the Taylor order over a sum of
independent uniform integers reduces the contribution from outside
a smaller disk by $\exp(-h)$. Harmonic measure then transfers the
resulting bound on a semicircle to the point found in the first
step. These steps require neither a functional equation nor a
global zero count.

For related local arguments, Matom\"aki and Ter\"av\"ainen
\cite[Lemma~2.3(i)]{MT} show that a sufficiently large value
of $\zeta$ forces a nearby zero.
Broucke and R\'ev\'esz~\cite[Theorem~6.1]{BR} deduce from a given zero
a lower bound for the sum of the counts in disks at its height
and twice its height.
Here the input is a partial sum, and the conclusion counts zeros
around one height at several scales. Koukoulopoulos
\cite[Theorem~1.2]{Kouk} uses a bound for all sufficiently long
partial sums to obtain an upper bound for the number of zeros
near $1$ and estimates for sums of $\re f(p)/p$ over primes
in intervals determined by the zeros.

Sections~\ref{sec:zeta} and~\ref{sec:criterion} apply
Propositions~\ref{prop:point} and~\ref{prop:local} to the zeta sums of
\cite{DWWZ}, independently of the Riemann hypothesis (RH).
Section~\ref{sec:rh} compares the results with Yang's estimate under RH.

\clearpage
\section{Selecting one large value}\label{sec:mean}
Throughout this section $f\in\mathcal C(1)$ and $\alpha=1+1/y$.
We first show that a single point suffices for the entire argument.

\begin{proposition}\label{prop:point}
There are absolute constants $K\ge96$, $B_0\ge1$ and $y_0\ge2$
with the following property. Suppose $y\ge y_0$, $|S_f(x)|=x/N$
and $b_0=K\log(2N)/y\le1/2$. If $F$ extends holomorphically to a
neighborhood of the rectangle
\[
 \{\alpha-b+\ii v:0\le b\le b_0,\ |v|\le B_0N\},
\]
there exist $|\phi|\le B_0N$ and $0\le b_*\le b_0$ such that
\begin{equation}\label{eq:point}
 \color{Berry}
 s_*=\alpha-b_*+\ii\phi,\qquad |F(s_*)|>4y\exp(b_*y/2).
\end{equation}
\end{proposition}

\subsection{Choosing a frequency}
For $\tau\in\mathbb R$ put $S_{f,\tau}(u)=\sum_{n\le u}f(n)n^{-\ii\tau}$ and
$G_\tau(w)=\ee^{-w}S_{f,\tau}(\ee^w)$ for $w\ge0$ and $G_\tau(w)=0$
for $w<0$. Thus $|G_\tau|\le1$ everywhere. When $N$ is small, we
need a frequency for which this normalized sum varies slowly.

\begin{lemma}\label{lem:slow}
Let $y$ be sufficiently large, $|S_f(x)|=x/N$ and $N\le y^{1/10}$.
There exists $\tau$ with $|\tau|\ll N$ such that $G=G_\tau$ satisfies
\begin{align}
 |G(y-z)-G(y)|&\ll\left(\frac{1+z}{y}\right)^{1/3}
       &&(z\ge0),\label{eq:lip}\\
 |G(y)|&\ge\frac{3}{4N}.\label{eq:meanlarge}
\end{align}
\end{lemma}

\begin{proof}
Put $\theta=1-2/\pi>1/3$. Choose $t_0$ to
attain the maximum
\[
 \max_{|u|\le2y}\prod_{p\le x}
      \abs{\sum_{j\ge0}\frac{f(p^j)}{p^{j(1+\ii u)}}},
\]
where $p$ runs over the primes. This is the truncated Euler product
in Granville and Soundararajan~\cite[(1.3)]{GS03}, with their
parameter $T$ equal to $y=\log x$. By \cite[Theorem~2a]{GS03},
\[
 \frac1N\ll\frac{1}{1+|t_0|}+
           \frac{(\log y)^{1+2\theta}}{y^\theta}.
\]
The second term is $o(1/N)$ uniformly for $N\le y^{1/10}$.
Consequently $|t_0|\ll N$, in particular $|t_0|<y/2$ for large $y$.
We may therefore use this same $t_0$ in \cite[Theorem~4]{GS03}.

Set $\tau=t_0$. For $0\le z\le y/2$, take $w=\ee^z$ in that theorem,
so $1\le w\le\sqrt x\le x/10$. With $v=(z+\log2)/y$ it gives
\[
 |G(y-z)-G(y)|\ll v^\theta\log(1/v)
        +y^{-\theta}(\log y)^{1+2\theta}
 \ll \left(\frac{1+z}{y}\right)^{1/3}.
\]
For $z>y/2$ use $|G|\le1$. This proves the one-sided estimate
\eqref{eq:lip}.

Partial summation, followed by the substitution $u=x\ee^{-z}$ in
the resulting integral, yields the exact identity
\[
 x^{-1-\ii t_0}S_f(x)
  =G(y)-\ii t_0\int_0^\infty \ee^{-(1+\ii t_0)z}G(y-z)\dd z.
\]
Replacing $G(y-z)$ by $G(y)$ using \eqref{eq:lip}, we obtain
\begin{equation}\label{eq:partial}
 x^{-1-\ii t_0}S_f(x)
  =\frac{G(y)}{1+\ii t_0}+O\bigl(|t_0|y^{-1/3}\bigr).
\end{equation}
The error multiplied by $N$ is $O(N^2y^{-1/3})=O(y^{-2/15})$.
Hence $|G(y)|/|1+\ii t_0|\ge3/(4N)$ for $y$ large, proving
\eqref{eq:meanlarge}.
\end{proof}

\subsection{A finite Mellin integral}
\begin{proof}[Proof of Proposition~\ref{prop:point}]
We choose $A_1\ge4$, then $B_0$ and $K\ge96$, and finally $y_0$. The error bounds
used to choose them have absolute implied constants. For $N\le y^{1/10}$
take $\tau$ from Lemma~\ref{lem:slow}, and otherwise take $\tau=0$.
In either case $G=G_\tau$ satisfies $|G(y)|\ge3/(4N)$.

For $N\le y^{1/10}$ we shift the center of the smoothing to
$y_1=y-\Delta_1$ so that \eqref{eq:lip} applies on its central
part. For larger $N$ we keep $y_1=y$. Define
\begin{equation}\label{eq:H}
 (\Delta_1,H_1)=
 \begin{cases}
 \bigl(y/(A_1N^3),\, A_1^2 N^4/y\bigr),& N\le y^{1/10},\\
 (0,\, A_1^2N),& N>y^{1/10}.
 \end{cases}
\end{equation}
In the first case $H_1\Delta_1=A_1N$. In both cases
\begin{equation}\label{eq:Hy}
 3y/4\le y_1\le y,\qquad A_1^2N\le H_1y\le A_1^2N^{11},
 \qquad H_1\le A_1^2N,
\end{equation}
using $N^3\le y$ in the first case and $y<N^{10}$ in the second.

Put $P(z)=(1+z^2)^2$ and consider
\begin{equation}\label{eq:I}
 I=\frac{1}{2\pi\ii}\int_{\alpha-\ii H_1}^{\alpha+\ii H_1}
      \frac{F(s+\ii\tau)}{s}\,\ee^{(s-1)y_1}
      P\left(\frac{s-\alpha}{H_1}\right)\dd s.
\end{equation}
Define
\[
 \kappa(r)=\frac{1}{2\pi}\int_{-1}^1(1-\xi^2)^2\ee^{\ii r\xi}\dd\xi.
\]
The polynomial and its first derivative vanish at both endpoints.
Three integrations by parts give $\kappa(r)\ll(1+|r|)^{-3}$,
and Fourier inversion gives $\int_{\mathbb R}\kappa(r)\dd r=1$.
For $\re s>1$ we have
\[
 \frac{F(s+\ii\tau)}{s}
    =\int_0^\infty S_{f,\tau}(\ee^w)\ee^{-sw}\dd w.
\]
On the integration line the integrand on the right is bounded by
$\ee^{-w/y}$, so the integrals may be interchanged.
Taking $s=\alpha+\ii H_1\xi$ and $z=y_1-w$ gives
\begin{equation}\label{eq:conv}
 I=\int_{\mathbb R}H_1\kappa(H_1z)\ee^{z/y}G(y_1-z)\dd z .
\end{equation}
Here $\ee^{z/y}G(y_1-z)$ vanishes for $z>y_1$ and has modulus at
most $\ee$ everywhere. We estimate $I-G(y)$ using the integral of
$\kappa$, taking absolute values of the kernel in all error terms.

If $N\le y^{1/10}$ and $|z|\le\Delta_1$, then
$0\le\Delta_1+z\le2\Delta_1\le y/2$. By \eqref{eq:lip} and
$|\ee^{z/y}-1|\ll\Delta_1/y$,
\[
 \abs{\ee^{z/y}G(y_1-z)-G(y)}
 \ll y^{-1/3}+(\Delta_1/y)^{1/3}.
\]
The remaining part of the error is
$\ll\int_{|r|>H_1\Delta_1}|\kappa(r)|\dd r\ll(H_1\Delta_1)^{-2}$.
If $N>y^{1/10}$, then $y_1=y$. For $|z|\le1$ the interval between
$\ee^{y-z}$ and $\ee^y$ contains $O(\ee^y|z|+1)$ integers.
Including the change of normalization in $G$, this gives
\[
 \abs{\ee^{z/y}G(y-z)-G(y)}\ll |z|+\ee^{-y}.
\]
This holds also for $|z|>1$ by boundedness. The finite first
absolute moment of $\kappa$ now gives an error $O(H_1^{-1}+\ee^{-y})$.
Since $N\le \tfrac12\ee^{y/(2K)}$, we conclude that
\begin{equation}\label{eq:normalized}
 N|I-G(y)|\ll
 \begin{cases}
 y^{-7/30}+A_1^{-1/3}+A_1^{-2},&N\le y^{1/10},\\
 A_1^{-2}+\ee^{-3y/4},&N>y^{1/10}.
 \end{cases}
\end{equation}
Thus for $A_1$ and $y_0$ sufficiently large we have
\begin{equation}\label{eq:Ilarge}
 |I|\ge 1/(2N).
\end{equation}

Put $b_0=K\log(2N)/y\le1/2$. Suppose that
\begin{equation}\label{eq:nopoint}
 |F(\alpha-b+\ii v)|\le4y\ee^{by/2}
 \qquad(0\le b\le b_0,\quad |v-\tau|\le H_1).
\end{equation}
Shift the segment in \eqref{eq:I} to $\re s=\alpha-b_0$.
By \eqref{eq:Hy} and $|\tau|\ll N$ we can fix $B_0$ in terms of
$A_1$ so that $|\tau|+H_1\le B_0N$. The rectangle lies in
$\re s>1/2$, and $F(s+\ii\tau)$ is holomorphic there by hypothesis.
At $s=\alpha-b+\ii\xi$ its argument has imaginary part $\tau+\xi$.
As $y_1-y/2\ge y/4$, \eqref{eq:nopoint} implies
\begin{equation}\label{eq:decay}
 \abs{\frac{F(s+\ii\tau)}s\,\ee^{(s-1)y_1}}
 \le 8\ee y\,\ee^{-by/4}.
\end{equation}

Denote the new vertical integral by $V$ and the two horizontal
ones by $U_\pm$, including the factor $1/(2\pi\ii)$. With
$W=b_0y=K\log(2N)$ we have $b_0/H_1\le W$ by \eqref{eq:Hy}, whence
\[
 |V|\ll yH_1\ee^{-W/4}(1+W^4)\ll yH_1(2N)^{-K/8}.
\]
On each horizontal side $|P(-b/H_1\pm\ii)|=(b/H_1)^2(4+(b/H_1)^2)$.
Integrating \eqref{eq:decay} with this weight gives
\[
 |U_+|+|U_-|\ll y\int_0^{b_0}\ee^{-by/4}
          \bigl((b/H_1)^2+(b/H_1)^4\bigr)\dd b
 \ll (H_1y)^{-2}+(H_1y)^{-4}.
\]
Consequently, by \eqref{eq:Hy} and $K\ge96$,
\begin{equation}\label{eq:shift}
 \begin{aligned}
 N(|U_+|+|U_-|)&\ll A_1^{-4},\\
 N|V|&\ll A_1^2\,2^{-K/8}N^{12-K/8}
            \le A_1^2\,2^{-K/8}.
 \end{aligned}
\end{equation}
Choose $A_1$ so that the horizontal contribution in
\eqref{eq:shift} is less than $1/4$ and the terms involving
$A_1$ in \eqref{eq:normalized} contribute less than $1/8$.
Next choose $K$ so that $N|V|<1/4$. Finally take $y_0$ large
enough for \eqref{eq:Ilarge} and Lemma~\ref{lem:slow}.
Then $N|I|<1/2$, contradicting \eqref{eq:Ilarge}.
Thus \eqref{eq:nopoint} fails at some $(b_*,\phi)$, and
$|\phi|\le H_1+|\tau|\le B_0N$.
\end{proof}

\section{Counting zeros around the selected height}\label{sec:local}
We first bound the error from one zero. Averaging over the
degree of the polynomial will then give a much smaller bound
for zeros outside a prescribed disk.

\begin{lemma}\label{lem:one}
For every integer $j\ge1$ and all $z\in\mathbb C$,
\begin{equation}\label{eq:one}
 \mathcal E_j(z):=\log|1-z|+\re\sum_{\ell=1}^j\frac{z^\ell}{\ell}
                   \le3|z|^j ,
\end{equation}
where $\mathcal E_j(1)=-\infty$.
\end{lemma}

\begin{proof}
If the segment from $0$ to $z$ misses $1$, differentiation gives
\begin{equation}\label{eq:oneintegral}
 \mathcal E_j(z)=-\re\int_0^1\frac{z^{j+1}t^j}{1-tz}\dd t .
\end{equation}
For $|z|\le1$ we have $|1-tz|\ge t|1-z|$ for $0\le t\le1$.
If $|1-z|\ge1/(2j)$ this gives $|\mathcal E_j(z)|\le2|z|^j$.
Otherwise $\mathcal E_j(z)\le1+\log j-\log(2j)$ and
$|z|^j\ge(1-1/(2j))^j\ge1/2$.

For $R=|z|>1$ put $w=(1-1/j)z/R$. The logarithmic series gives
$\mathcal E_j(w)\le |w|^{j+1}/((j+1)(1-|w|))\le1$. Also
\[
 \log\frac{|1-z|}{|1-w|}
 \le\log(2+j(R-1))\le1+j(R-1)\le R^j .
\]
The absolute change in the polynomial is at most
$\int_{1-1/j}^R\sum_{\ell=1}^j t^{\ell-1}\dd t\le1+(R^j-1)$,
by splitting the integral at one. This proves \eqref{eq:one}.
\end{proof}

\begin{avglemma}
Let $p\ge1$, let $m\ge2p$ be an integer and fix an integer $h\ge1$.
There is a probability distribution on the integers
$\lceil m/2\rceil\le j\le m$, independent of $z$, such that
\begin{equation}\label{eq:average}
 \left|\mathbb E\mathcal E_j(z)\right|
 \le \ee^{-h}\max_{\lceil m/2\rceil\le n\le m}|z|^n
\end{equation}
whenever $|z|\le1+p/m$ and $m|1-z|\ge100(p+h)$.
\end{avglemma}

\begin{proof}
If $h\ge m/4$ the stipulated region is empty, since $|1-z|\le5/2$.
In that case take $j=m$. Otherwise put $j_0=\lceil m/2\rceil$,
$q=\lfloor m/(2h)\rfloor$ and $j=j_0+U_1+\cdots+U_h$, with the
$U_i$ independent and uniform on $\{0,\ldots,q-1\}$. Then
$q\ge m/(4h)$ and $qh\le\lfloor m/2\rfloor=m-j_0$. We have
\[
 \mathbb E w^j=w^{j_0}\left(\frac{1-w^q}{q(1-w)}\right)^h .
\]
Write $b=|1-z|$. Since $(1-t)|z|\le |1-tz|+p/m$, we have
$b\le2|1-tz|+p/m$ for $0\le t\le1$. Thus $mb\ge100(p+h)$ gives
$|1-tz|\ge b/4$, so \eqref{eq:oneintegral} applies. Taking the
expectation inside this integral and using the identity above at
$w=tz$ gives
\[
 |\mathbb E\mathcal E_j(z)|
 \le \frac{4|z|}{(j_0+1)b}
       \left(\frac{8}{qb}\right)^h
       |z|^{j_0}\max\{1,|z|^{qh}\}.
\]
Here $4|z|/((j_0+1)b)\le12/(mb)\le1$ and
$8/(qb)\le32h/(mb)\le0.32<\ee^{-1}$. The remaining factor is
$\max\{|z|^{j_0},|z|^{j_0+qh}\}$, giving \eqref{eq:average}.
The cancellation occurs before taking the absolute value.
\end{proof}

\subsection{From one large value to nearby zeros}
Fix $0<a_0<1/100$ so small that $\log((s-1)\zeta(s))$ has a
bounded analytic branch on $|s-1|\le8a_0$. Such a branch exists
by the Laurent expansion at $1$ (see \cite[Chapter~2]{Titch}).

\begin{proposition}\label{prop:local}
Let $f\in\mathcal C(1)$ and let $F$ be as in \eqref{eq:class}.
There is an absolute $L_0\ge1$ with the following property.
Let $y\ge2$, $L_0\le L\le y/2$, $1\le k\le L$ and $\alpha=1+1/y$.
Suppose \eqref{eq:point} holds for some $\phi\in\mathbb R$
and $0\le b_*\le L/y$. Put
\begin{equation}\label{eq:pars}
 p=1+\log(L/k),\qquad d=\frac{64L}{y},\qquad
 a=\frac{md}{p},\qquad W=\frac{L2^m}{6},
\end{equation}
where $m$ is an integer with $m\ge2p$ and $a\le a_0$.
If $F$ extends holomorphically to a neighborhood of
$|s-s_*|\le16a$ and
\begin{equation}\label{eq:circle}
 \max_{|s-s_*|=16a}|F(s)|\le y\exp W,
\end{equation}
then $n_F(\phi,9a)\ge2k$. Suppose further that \eqref{eq:circle}
holds with $W$ replaced by $L2^{\lceil m/2\rceil}/6$.
For any $r\ge9a$ such that $F$ is holomorphic on a neighborhood
of $|s-z_\phi|\le r$, put $\sigma=py/(12800L)$ and
$K=\Wcount_\sigma(\phi,r;r)$. Then \eqref{eq:twomass} holds
for every integer $h\ge1$, with $u_h=\min\{r,1024d(1+h/p)\}$.
\end{proposition}

\begin{proof}
We have $a\ge2d$ and
\begin{equation}\label{eq:budget}
 1\le p\le1+\log L\le L,\qquad k\ee^p=\ee L.
\end{equation}
For the first assertion use the single Taylor order $j=m$.
For the second fix $h\ge1$ and use the distribution of the
averaging lemma. Write $j_0=m$ in the first case and
$j_0=\lceil m/2\rceil$ in the second. Set $W_0=L2^{j_0}/6$.
In either case we argue by contradiction, assuming that the
claimed inequality fails.

\smallskip
\noindent\textcolor{Teal}{\textit{Removing nearby zeros.}}
Let $\Zcal$ be the multiset of zeros with $|\rho-s_*|\le8a$.
Since $L\ge1$, we have
$|s_*-(1+\ii\phi)|=|1/y-b_*|\le L/y=d/64$. Thus
$8a+d/64<9a$, so every removed zero lies strictly inside the
disk of radius $9a$ about $z_\phi$. We place no bound on their
number when estimating the zero-free factor.
The function
\[
 g(s)=F(s)\prod_{\rho\in\Zcal}\frac{8a}{s-\rho}
\]
is analytic on $|s-s_*|\le16a$ after the removable singularities
are filled in. Each zero in $\Zcal$ is removed with its full multiplicity.
Thus $g$ has no zeros on $|s-s_*|\le8a$. At $s_*$ every factor
has modulus at least one, while on $|s-s_*|=16a$ every factor
has modulus at most one. In particular $|g(s_*)|>4y$.

Choose the analytic logarithm $B(s)=\log(g(s)/g(s_*))$ for
$|s-s_*|<8a$ with $B(s_*)=0$. By the circle bound with $W_0$ and the
maximum modulus principle applied to $g$ in the larger disk,
$\re B(s)\le W_0$. The map $B/(2W_0-B)$ takes the disk of radius
$8a$ into the closed unit disk and vanishes at $s_*$. Schwarz's
lemma bounds its modulus by $3/4$ on $|s-s_*|\le6a$. Thus
\begin{equation}\label{eq:bc}
 \max_{|s-s_*|\le6a}|B(s)|\le6W_0.
\end{equation}

\smallskip
\noindent\textcolor{Teal}{\textit{The Taylor remainder.}}
Consider all points
\begin{equation}\label{eq:rect}
 s=\alpha-b+\ii v,\qquad b\ge0,\qquad b^2+(v-\phi)^2\le d^2.
\end{equation}
Write $z_0=1+a+\ii v$ and $D=z_0-s=a+b-1/y$. Then
\[
 |z_0-s_*|\le a+d+d/64\le2a,\qquad
 0\le D\le a+d=a(1+p/m)\le3a/2 .
\]
For each order $j_0\le j\le m$ and analytic germ $g_1$ at $z_0$ let
\[
 \mathcal T_j g_1=\sum_{\ell=0}^j
       \frac{g_1^{(\ell)}(z_0)}{\ell!}(-D)^\ell.
\]
The circle $|z-z_0|=4a$ lies in $|z-s_*|\le6a$, and $D/(4a)\le3/8$.
Cauchy's estimate and \eqref{eq:bc} therefore give
\begin{equation}\label{eq:tail}
 |B(s)-\mathcal T_j B|
 \le6W_0\sum_{\ell>j}(3/8)^\ell\le6W_0\,2^{-j_0}=L.
\end{equation}

For $s$ away from the zeros, restoring the factors in $g$ gives
\begin{equation}\label{eq:restore}
 \begin{split}
 \log|F(s)|={}&\re\mathcal T_j\log F
       +\re(B(s)-\mathcal T_j B)\\
 &+\sum_{\rho\in\Zcal}\mathcal E_j\left(\frac{D}{z_0-\rho}\right).
 \end{split}
\end{equation}
To verify this identity, take logarithms only in a neighborhood
of $z_0$. There $\log F(z)$ differs from
$B(z)+\sum_{\rho\in\Zcal}\log(z-\rho)$ by a constant.
At the target point $s$, the corresponding identity for real
parts holds directly by taking absolute values in the product for
$g$. The constant cancels on subtracting the real part of the
Taylor polynomial. Each factor contributes exactly
\[
 \log\frac{|s-\rho|}{|z_0-\rho|}
       +\re\sum_{\ell=1}^j\frac{1}{\ell}
            \left(\frac{D}{z_0-\rho}\right)^\ell .
\]
Only the Taylor series of $B$ is used beyond $z_0$.
In particular no convergence of a Taylor series for $\log F$ at
$s$ is required, even if the segment from $z_0$ to $s$ crosses a zero.

\smallskip
\noindent\textcolor{Teal}{\textit{The zero contribution.}}
For each removed zero put $z=D/(z_0-\rho)$. By \eqref{eq:class},
$\re\rho\le1$, whence $a\le|z_0-\rho|\le10a$ and $|z|\le1+p/m$.
For the first assertion, \eqref{eq:one} gives a contribution
at most $3\ee^p$ per zero, so the sum is at most $6k\ee^p$
under the contrary assumption.

For the second assertion we retain the distance of each zero
from the line and from the selected height. Write $\rho=\beta+\ii\gamma$,
$X=|z_0-\rho|^2/a^2\in[1,100]$ and
\[
 w_\rho=\exp\left(-\sigma\left(1-\beta+
                               \frac{(\gamma-\phi)^2}{r}\right)\right).
\]
Concavity gives $\tfrac12\log X\ge(X-1)/50$ on $[1,100]$, by
comparison at the endpoints. Since $D\le a+b$ and
$d-b\ge(v-\phi)^2/(2d)$ by \eqref{eq:rect},
\begin{align*}
 \log |z|
 &\le \frac ba-\frac{X-1}{50}\\
 &\le \frac pm-\frac{(v-\phi)^2}{2da}
       -\frac1{50}\left(\frac{2(1-\beta)}a+
                        \frac{(\gamma-v)^2}{a^2}\right)\\
 &\le \frac pm-\frac1{100a}
          \left(1-\beta+\frac{(\gamma-\phi)^2}{r}\right).
\end{align*}
In the last step use $(\gamma-\phi)^2\le
2(\gamma-v)^2+2(v-\phi)^2$, $d\le a/2$ and $r\ge9a$.
Since $m/(200a)=py/(12800L)=\sigma$, this yields
\begin{equation}\label{eq:weight-bound}
 \max_{\lceil m/2\rceil\le n\le m}|z|^n\le\ee^p w_\rho .
\end{equation}
For $|\rho-z_\phi|<u_h$, \eqref{eq:one} therefore bounds the
contribution from above by $3\ee^p w_\rho$ for every order.
All removed zeros lie strictly within $r$. Thus a removed zero
outside the inner open disk can occur only if $u_h<r$, in
which case $|\rho-z_\phi|\ge1024d(1+h/p)$.
As $|s-z_\phi|\le d+1/y\le2d$,
\[
 m|1-z|=m\frac{|s-\rho|}{|z_0-\rho|}
 \ge \frac{m}{10a}\bigl(1024d(1+h/p)-2d\bigr)\ge100(p+h).
\]
For each such zero, \eqref{eq:average} and \eqref{eq:weight-bound}
give $|\mathbb E\mathcal E_j(z)|\le\ee^{p-h}w_\rho$. Linearity of
expectation applies to the finite sum with the same distribution
of $j$ for every zero. Thus if \eqref{eq:twomass} fails,
\[
 \mathbb E\sum_{\rho\in\Zcal}\mathcal E_j\left(\frac{D}{z_0-\rho}\right)
 \le 3\ee^p\bigl(\Wcount_\sigma(\phi,u_h;r)
             +\ee^{-h}\Wcount_\sigma(\phi,r;r)\bigr)<6k\ee^p .
\]

\smallskip
\noindent\textcolor{Teal}{\textit{The Euler product.}}
On $\re z>1$ use \eqref{eq:class}. Termwise differentiation
at $z_0$ and $\re(\Lambda_f(n)n^{-\ii v})\le\Lambda(n)$ give
\begin{equation}\label{eq:euler}
 \begin{split}
 \re\mathcal T_j\log F
 &=\sum_{n\ge2}\frac{\re(\Lambda_f(n)n^{-\ii v})}{n^{1+a}\log n}
         \sum_{\ell=0}^j\frac{(D\log n)^\ell}{\ell!}\\
 &\le \sum_{\ell=0}^j\frac{(-D)^\ell}{\ell!}
       (\log\zeta)^{(\ell)}(1+a).
 \end{split}
\end{equation}
The inner sum is nonnegative since $D\ge0$. It is finite, so the
series converges absolutely for every $a>0$ regardless of $D/a$.
Use $\log\zeta(z)=-\log(z-1)+\log((z-1)\zeta(z))$ near $1+a$,
choosing real values on the real axis. The analytic term contributes
$O(1)$ by Cauchy's estimate on $|z-(1+a)|=4a_0$, since
$D/(4a_0)\le3/8$.
The pole contributes at most
\begin{align*}
 \log(1/a)+\sum_{\ell=1}^j\frac{(D/a)^\ell}{\ell}
 &\le \log(m/a)+O(1)+\sum_{\ell=1}^m\frac{(1+p/m)^\ell-1}{\ell}\\
 &\le \log y+O(1)+\ee^p .
\end{align*}
Indeed $m/a=p/d\le y$, and the last sum is bounded by
$(p/m)\sum_{j=1}^m(1+p/m)^{j-1}\le\ee^p$.

Average \eqref{eq:restore} over the orders just described, using
\eqref{eq:tail}, the zero contribution and \eqref{eq:euler}.
In both cases, throughout \eqref{eq:rect},
\begin{align}
 \log|F(s)|&\le \log y+O(1)+L+\ee^p+6k\ee^p\notag\\
 &\le \log(2y)+22L .\label{eq:arc}
\end{align}
At a zero the inequality holds with left side $-\infty$.
By \eqref{eq:budget} the coefficient of $L$ in the first line
is at most $1+7\ee<22$. Take $L_0$ large enough to absorb the
absolute $O(1)$ term.

\smallskip
\noindent\textcolor{Teal}{\textit{Returning to the fixed point.}}
On $\re s=\alpha$ absolute convergence gives
$|F(s)|\le\zeta(\alpha)\le1+y\le2y$. Write
$s=\alpha+\ii\phi-dz$ in the half disk $\re z>0$, $|z|<1$.
The image of its closure lies in \eqref{eq:rect}. Use the analytic
branch
\[
 A(z)=\frac{1}{2\ii}\operatorname{Log}\frac{1+\ii z}{1-\ii z}
      =\arctan z
\]
with the principal logarithm. The fraction has real and imaginary
parts proportional to $1-|z|^2$ and $2\re z$, respectively. Thus
\[
 \omega(z)=\frac4\pi\re A(z)
     =\frac2\pi\arctan\left(\frac{2\re z}{1-|z|^2}\right)
\]
lies between zero and one, with limiting values zero on the open
diameter and one on the open semicircle. Consider the analytic function
\[
 F(\alpha+\ii\phi-dz)\exp\bigl(-(88L/\pi)A(z)\bigr).
\]
Its modulus has boundary upper limit at most $2y$ on the diameter
by absolute convergence, and on the semicircle by \eqref{eq:arc}
since the exponential has limiting modulus $\ee^{-22L}$ there.
At $z=\pm\ii$ the same upper limit follows from continuity of
$F$ and the bound $\ee^{-22L\omega(z)}\le1$. The maximum modulus
principle now gives
\begin{equation}\label{eq:hm}
 \log|F(\alpha+\ii\phi-dz)|\le\log(2y)+22L \omega(z).
\end{equation}
For $0\le b_*/d\le1/64$ we have $\omega(b_*/d)=(4/\pi)\arctan(b_*/d)\le4b_*/(\pi d)$,
so \eqref{eq:hm}, with the diameter bound if $b_*=0$, gives
\[
 \color{Berry}
 \log|F(s_*)|\le\log(2y)+\frac{88}{64\pi}b_*y
              <\log(4y)+\frac12 b_*y .
\]
This contradicts the assumed lower bound at $s_*$.
\end{proof}

\subsection{Deducing the inverse theorems}\label{sub:inverse-proof}
The following consequence of subharmonicity allows us to use only
the left half of the disk in \eqref{eq:avlog}. If $y\ge1$, $r\le\delta$,
$|v|\le H$ and $|z-z_v|\le r/2$, then
\begin{equation}\label{eq:submean}
 \log^+\frac{|F(z)|}{y}
 \le4\avlog(v,r)+\frac{16}{\pi ry}.
\end{equation}
Indeed, average the subharmonic function on the left over the
disk of radius $r/2$ about $z$. On the right half of the larger disk
we have $|F(1+t+\ii w)|\le\zeta(1+t)\le2/t$ for $0<t\le r$.
The integral there is at most
$2r\int_0^{2/y}\log(2/(yt))\dd t=4r/y$, proving the claim.

\begin{proof}[Proof of Theorems~\ref{thm:two} and~\ref{thm:box}]
Write $K_{\rm pt}$ for the constant $K$ in
Proposition~\ref{prop:point}. Choose the absolute constants so that
\[
 c\ge\max\{K_{\rm pt},B_0,L_0/\log 2,y_0/\log 2\},\qquad
 C\ge\max\{2^{17},576/a_0\}.
\]
If $c\log(2N)>\delta y$, take $\phi=0$. In fact $R_X(L,k)\ge
CL/y>\delta$ for every candidate $L,k$ and every $X\ge0$.
Otherwise $y\ge y_0$ and $b_0=K_{\rm pt}\log(2N)/y\le\delta$.
The rectangle of Proposition~\ref{prop:point} lies in
$\Bbox(\delta,H)$ since $H\ge cN$. Select $s_*$ there, with
$|\phi|\le cN$, before choosing $L,k,r$.

Fix a triple as in Theorem~\ref{thm:two} and put $X=\avlog(\phi,r)$.
Use \eqref{eq:pars} with
\[
 m=\left\lceil8\bigl(p+\log(2+X/L)\bigr)\right\rceil .
\]
Then $m\ge14$, $m\ge2p$ and $b_*\le b_0\le L/y$. Since
$m\le9(p+\log(2+X/L))$, we have
\[
 a\le576\frac Ly\left(1+\frac{\log(2+X/L)}p\right)
       =\frac{576}{C}R_X(L,k)\le \frac{576}{C}r .
\]
In particular $a\le a_0$ and $17a\le r/2$. The disk of radius
$16a$ about $s_*$ lies within $r/2$ of $z_\phi$ since
$|s_*-z_\phi|\le L/y<a$. By \eqref{eq:submean}, throughout this disk
\[
 \log^+\frac{|F|}{y}\le4X+\frac{16}{\pi ry}
 \le2L\exp(m/8)\le L2^{\lceil m/2\rceil}/6.
\]
Here $X/L\le\exp(m/8-1)$, $ry\ge CL$ and
$2^{m/2}\exp(-m/8)\ge12$ for $m\ge14$.
The second assertion of Proposition~\ref{prop:local} proves
\eqref{eq:twomass}.

The count $K$ is finite since $F$ is holomorphic near the
closed disk and is nonzero to the right of the line.
For all sufficiently large $h$, $u_h=r$, giving
$(1+\ee^{-h})K\ge2k$. Thus $K\ge2k$. Now take the positive
integer $h=1+\lfloor\log(K/k)\rfloor$. Then $\ee^{-h}K<k$ and
$h\le 1+\log(K/k)=p+\log(K/L)\le p+\log(2+K/L)$, so
\[
 u_h\le\min\{r,2^{17}(L/y)(1+\log(2+K/L)/p)\}
       \le\min\{r,R_K(L,k)\}.
\]
Indeed, \eqref{eq:twomass} gives
$\Wcount_\sigma(\phi,u_h;r)\ge2k-\ee^{-h}K>k$.
Monotonicity in the inner radius proves \eqref{eq:twomin}.

Under \eqref{eq:box} we have $\avlog(\phi,r)\le
M_+=\max\{M-\log y,0\}\le M$ for $y\ge1$. Take $r=R_M(L,k)\le\delta$.
Then $R_{\avlog(\phi,r)}(L,k)\le r$ and $n_F(\phi,r)\ge K\ge2k$.
If $n_F(\phi,r)\le K_0$, then $K\le K_0$ and $R_K\le R_{K_0}$.
Dropping the weights in \eqref{eq:twomin} proves the second
assertion of Theorem~\ref{thm:box}. The same argument works
with $M_+$ in place of $M$.
\end{proof}

\section{Cancellation and zero-free examples}\label{sec:smooth}

\subsection{Solving the radius inequality}
\begin{proof}[Proof of Theorems~\ref{thm:cancel} and~\ref{thm:two-cancel}]
Let $c,C$ be the constants in Theorem~\ref{thm:two}.
Choose $0<\tau<1$ so small that, with $A_\tau=1+\log(1/\tau)$,
\[
 C\tau(1+6A_\tau^2)\le1,\qquad
 12800\tau\log(3/\tau)\le1 .
\]
This is possible since $\tau\log^2(1/\tau)\to0$. Set $B=1/\tau$
and $b=\tau/c$. We first solve a numerical inequality. Suppose
$k\ge1$, $M\ge0$ and $E_k\ge Bk$ in \eqref{eq:Ek}, so that
$\Delta\ge1$.
Write
\[
 w=\log(2+M/\Delta),\qquad L=\tau E_k,\qquad p=1+\log(L/k).
\]
We have $k\le L\le\tau\Delta\le y/4$ and $p\ge1$. By
\eqref{eq:Ek}, $\Delta=wU$ with $w\ge\log2$, so both terms in
the minimum are at least $U\log2$. Consequently
\begin{equation}\label{eq:trap}
 \tau U\log2\le L\le \tau U\log(2+U/k).
\end{equation}
The lower bound controls both logarithms that occur in solving
for the radius. In fact
\begin{align}
 \log(2+M/L)
 &\le w+\log\left(\frac{w}{\tau\log2}\right)
   \le 3 A_\tau w,\label{eq:costw}\\
 \log(2+U/k)
 &\le \log\left(2+\frac{1}{\tau\log2}\right)+\log(L/k)
   \le 2 A_\tau p .\label{eq:costp}
\end{align}
For \eqref{eq:costw} use $\Delta/L\le w/(\tau\log2)$,
$w/(\tau\log2)\ge1$ and $\log(w/\log2)\le w/\log2$.
For \eqref{eq:costp} use $U\le L/(\tau\log2)$, $L/k\ge1$ and
$\log(2+1/\log2)<2$.

Using $L\le\tau\Delta$ in the first term of the radius and
the upper bound in \eqref{eq:trap} in the second gives
\begin{align*}
 \frac{R_M(L,k)}{\delta}
 &= C\frac{L}{\Delta}\left(1+\frac{\log(2+M/L)}{p}\right)\\
 &\le C\tau\left(1+
     \frac{\log(2+U/k)\log(2+M/L)}{wp}\right)
 \le C\tau(1+6 A_\tau^2)\le1 .
\end{align*}
Now assume the hypotheses of Theorem~\ref{thm:cancel}, including
\eqref{eq:box}. If $S_f(x)=0$ we are done. Otherwise put
$N=x/|S_f(x)|$. If both $cN\le H$ and $c\log(2N)\le L$ held,
Theorem~\ref{thm:box} would give some $|\phi|\le H$ with
$n_F(\phi,\delta)\ge n_F(\phi,R_M(L,k))\ge2k$. Hence at least
one inequality fails, and
\[
 \frac1N\le \frac cH+2\exp(-L/c)=\frac cH+2\exp(-bE_k).
\]

The numerical argument above also applies for every $X\ge0$,
$k\ge1$ and $0<r\le1/4$. Replace $M,\delta$ by $X,r$ and use
the monotonicity of $R_X$ in $L$ to obtain
\begin{equation}\label{eq:solved}
 Bk\le E\le\Escale_k(X,r)
 \quad\Longrightarrow\quad
 k\le\tau E\le y/2,\qquad R_X(\tau E,k)\le r .
\end{equation}
For Theorem~\ref{thm:two-cancel}, fix $E$ as in its hypotheses.
Suppose $S_f(x)\ne0$, set $N=x/|S_f(x)|$ and assume
$cN\le H$ and $c\log(2N)\le L=\tau E$. Choose the height $\phi$
from Theorem~\ref{thm:two}. Only now choose $k,u,r$ satisfying
\eqref{eq:two-test} at $v=\phi$. Applying \eqref{eq:solved} twice
gives $k\le L\le y/2$, $R_{\avlog(\phi,r)}(L,k)\le r$ and
$R_K(L,k)\le u$. Put $p=1+\log(L/k)$. By the choice of $\tau$,
\[
 \log(2+E/k)\le \log(3/\tau)+\log(L/k)
 \le p\log(3/\tau),\qquad
 \sigma=\frac yE\log(2+E/k)\le\frac{py}{12800L}=:\sigma_* .
\]
For the fixed outer radius $r$, the weights decrease weakly
with the rate, since $\re\rho\le1$. Hence
$K_*=\Wcount_{\sigma_*}(\phi,r;r)\le K$ and
$u_*=\min\{r,R_{K_*}(L,k)\}\le R_K(L,k)\le u$.
Keeping the same $r$ in both weights, the strict inequality in
\eqref{eq:twomin} gives
\[
 k<\Wcount_{\sigma_*}(\phi,u_*;r)
 \le\Wcount_{\sigma_*}(\phi,u;r)
 \le\Wcount_\sigma(\phi,u;r)\le k .
\]
This contradiction includes the equality case in the first
condition of \eqref{eq:two-test}. The same dichotomy as above
gives $1/N\le c/H+2\exp(-bE)$.
\end{proof}

\subsection{The dependence on the growth bound}
The weaker substitution $\log(2+M/L)\le\log(2+M)$ in the
radius inequality leads to the scale
\[
 U_0=\frac{\Delta}{\log(2+M)},\qquad
 E_{k,0}=\min\{\Delta,U_0\log(2+U_0/k)\}.
\]
For $\Delta\ge1$ we have $U\ge U_0$ and $E_k\ge E_{k,0}$.
The ratio of the exponents can be unbounded even when both
are much larger than $k$. For instance, take
$M=\Delta\log\Delta$ and $k=\Delta/(\log\Delta)^2$ as
$\Delta\to\infty$. Then
\[
 U_0\sim\frac{\Delta}{\log\Delta},\qquad
 U\sim\frac{\Delta}{\log_2\Delta},\qquad
 \log(2+U/k)\sim2\log_2\Delta.
\]
Thus $E_{k,0}\sim\Delta\log_2\Delta/\log\Delta$, whereas
$E_k=\Delta$ eventually. For $k=1$ and $\Delta\ge1$, the two exponents have
the same order. Indeed if $M\ge\Delta^2$ then $U\asymp U_0$,
and if $M<\Delta^2$ then $U_0\gg\Delta/\log(2+\Delta)$
and $E_{1,0}\asymp\Delta$.

When $M\le\Delta/8$ we have the stronger conclusion
\begin{equation}\label{eq:smallM}
 \frac{|S_f(x)|}{x}\ll H^{-1}+\exp(-b_1\Delta)
\end{equation}
for an absolute $b_1>0$, without any restriction on the zeros.
To see this, we may assume $y\ge y_0$ and $S_f(x)\ne0$, since
otherwise the trivial estimate suffices. Put $N=x/|S_f(x)|$.
If $B_0N>H$ or $K\log(2N)>\Delta/2$, the result follows with
$b_1=1/(2K)$. In the remaining case the rectangle of
Proposition~\ref{prop:point} lies in $\mathcal B(\delta,H)$,
so we have \eqref{eq:point} with $|\phi|\le H$ and $b_*\le\delta/2$.
The image of the closed right half of the unit disk under
$s=\alpha+\ii\phi-\delta z$, with $\alpha=1+1/y$, lies in
$\mathcal B(\delta,H)$. On the diameter $|F|\le2y$, and on the
arc $|F|\le\exp M$. The proof of \eqref{eq:hm}, with $M$ in
place of $22L$, gives
\[
 \log|F(s_*)|\le\log(2y)+\frac{4M b_*}{\pi\delta}
 \le\log(2y)+\frac{b_*y}{2\pi}.
\]
This contradicts \eqref{eq:point}, proving \eqref{eq:smallM}.

There is also a version requiring only
$\sup_{|v|\le H}\avlog(v,\delta)\le\Delta/64$. Make the same
preliminary reductions, now assuming $\Delta\ge12$ and
$K\log(2N)\le\Delta/3$ and taking $b_1=1/(3K)$. Use the same
half-disk with radius $\delta/3$. It is contained within
$\delta/2$ of $z_\phi$, since $1/y\le\delta/12$.
By \eqref{eq:submean} the arc bound for $\log(|F|/(2y))$ is at most
$\Delta/16+16/(\pi\Delta)\le\pi\Delta/24$.
Its contribution at $s_*$ is therefore at most
$(12b_*/(\pi\delta))(\pi\Delta/24)=b_*y/2$, again a contradiction.
At $b_*=\delta/3$ the arc bound itself suffices, since
$\pi\Delta/24<\Delta/6$.

\subsection{The length needed for a logarithmic saving}
\begin{proof}[Proof of the upper bound in Corollary~\ref{cor:box}]
Fix $D>6\eta/(b\delta)$ and take $k=\sqrt{\log y}$. For
$y\ge D G(M)$ and $M$ sufficiently large in terms of
$\delta,\eta,D$ we have $\Delta\ge1$ and
\[
 U\ge U_0=\frac{\delta y}{\log(2+M)}
   \ge\frac{\delta D}{2}\frac{\log y}{\log_2 y},\qquad
 \log(2+U/k)\ge\tfrac13\log_2 y .
\]
Indeed $y\log_2 y/\log y$ is eventually increasing and its value at
$D G(M)$ is asymptotic to $D\log M$. For the last inequality use
$U/k\ge (\delta D/2)\sqrt{\log y}/\log_2 y$. Since also
$\Delta\ge(\delta D/6)\log y$ for large $y$, we have
$E_k\ge(\delta D/6)\log y\ge Bk$. Hence $bE_k>\eta\log y$,
and Theorem~\ref{thm:cancel} gives the result since $H\ge y^\eta$.

For the second assertion suppose $|S_f(x)|>x/y^\eta$.
If $cN>H$ we already have $1/N<c/H$. Otherwise put
$L=c\log(2y^\eta)$. Since $b=\tau/c$ and
$b\delta D/6>\eta$, we have $k\le L\le \tau E_k$ for large $M$.
By \eqref{eq:solved} and monotonicity, $R_M(L,k)\le\delta$.
Apply Theorem~\ref{thm:two} with $r=\delta$,
$h=\lceil(A+1)\log_2 M\rceil$ and $p=1+\log(L/k)$.
Here $p\sim\tfrac12\log_2 y$ and $L\asymp_\eta\log y$, so
\[
 u_h\ll_{\eta,A}\frac{\log y}{y}
      \left(1+\frac{\log_2 M}{\log_2 y}\right)
 \ll_{\delta,\eta,A} \frac{\log_2 M}{\log M}.
\]
The middle expression is largest at $y=D G(M)$ for large $M$.
Choose $D_1$ to dominate this bound. Then the unweighted counts
give a left side in \eqref{eq:twomass} smaller than
$k+1/\log M<2k$, a contradiction.
\end{proof}

\subsection{A zero-free family}
For $z\ge2$ define the completely multiplicative function $f_z$ by
$f_z(p)=1$ for primes $p\le z$ and $f_z(p)=0$ for $p>z$. Then
\begin{equation}\label{eq:finite}
 F_z(s)=\prod_{p\le z}(1-p^{-s})^{-1},\qquad S_{f_z}(x)=\Psi(x,z),
\end{equation}
where $\Psi(x,z)$ counts integers up to $x$ whose prime factors are
all at most $z$. The product is holomorphic and zero-free in
$\re s>0$. Fix $0<\delta\le1/4$. For every $H\ge1$ the exact
maximum of $|F_z|$ in the rectangle is $F_z(1-\delta)$. Write
$M_z=\log F_z(1-\delta)$. The primes in $(z/2,z]$ give a lower
bound by the prime number theorem, and summing over all integers
gives the upper bound
\begin{equation}\label{eq:Mz}
 \frac{z^\delta}{\log z}\ll_\delta M_z\ll_\delta z^\delta,
 \qquad \log M_z\sim\delta\log z .
\end{equation}

We use Hildebrand's estimate in the form quoted in
\cite[(1.2)]{Gor}. In the two ranges below we have $x\ge z$ and
$\log z\ge(\log_2 x)^{5/3+1/6}$ for all large $z$, so that
\begin{equation}\label{eq:hil}
 \frac{\Psi(x,z)}x=(1+o(1))\rho_D(u),\qquad
 u=\frac{y}{\log z},\qquad -\log\rho_D(u)\sim u\log u
 \quad(u\to\infty),
\end{equation}
where $\rho_D$ is the Dickman function. For the last assertion,
the identity $u\rho_D(u)=\int_{u-1}^u\rho_D(v)\dd v$ and monotonicity give
\[
 \varepsilon\rho_D(u-1+\varepsilon)
 \le u\rho_D(u)\le \rho_D(u-1)
 \qquad(u>1,\quad0<\varepsilon<1).
\]
Iteration and Stirling's formula bound
$-\log\rho_D(u)/(u\log u)$ between $1+o(1)$ and
$1/(1-\varepsilon)+o(1)$. Letting $\varepsilon$ tend to zero
gives the stated asymptotic.

\begin{proposition}\label{prop:finite}
For fixed $0<\delta\le1/4$ the family \eqref{eq:finite} has the
following two properties, with $M=M_z$ in \eqref{eq:Ek}.
\begin{enumerate}
\item For $z=\exp((\log m)^2)$ and $x=z^m$ as $m\to\infty$,
\[
 E_1\sim m\log m,\qquad
 |S_{f_z}(x)|/x=\exp\bigl(-(1+o(1))E_1\bigr).
\]
\item For each fixed $h>0$, take
$y=h(\log z)\log_2 z/\log_3 z$ and $x=\exp y$. As $z\to\infty$,
\[
 y/G(M_z)\sim h/\delta,\qquad |S_{f_z}(x)|/x=y^{-h+o(1)} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
In the first case $y=m(\log m)^2$ and $\log y\sim\log m$.
By \eqref{eq:Mz}, $\log M_z\sim\delta(\log m)^2$. In particular
$\log\Delta=o(\log M_z)$, so
\[
 \log(2+M_z/\Delta)\sim\log M_z,\qquad
 U\sim m,\qquad U\log(2+U)\sim m\log m=o(\Delta).
\]
Now $u=m$, and \eqref{eq:hil} gives the first assertion.
In the second case \eqref{eq:Mz} gives
$G(M_z)\sim\delta(\log z)\log_2 z/\log_3 z$.
Here $u=h\log_2 z/\log_3 z$ and $u\log u\sim h\log y$,
so \eqref{eq:hil} again gives the result.
\end{proof}

Taking $H=\exp(2E_1)$ in the first case shows that no exponent
of larger order than $E_1$ is possible uniformly in
\eqref{eq:cancel} for $k=1$. The same example tests the radius
itself. For any fixed $A\ge c$ set $N=x/\Psi(x,z)$ and
$L=A\log(2N)$. Then
\[
 \frac{L}{y}\sim\frac{A}{\log m},\qquad
 \frac{\log(2+M_z/L)}{1+\log L}\sim\delta\log m .
\]
Replacing the last quotient in \eqref{eq:boxcount} for $k=1$
by a term of smaller order along this sequence would give a radius
tending to zero. It would eventually be admissible and force a
zero of $F_z$. This tests the growth-dependent part of the
radius. Section~\ref{sec:construction} treats a family with
zeros in shrinking disks.

Finally, if $0<D<\eta/\delta$, choose $\delta D<h<\eta$ in
the second case and take $H=y^\eta$. Then $y\ge D G(M_z)$
eventually, whereas $y^\eta |S_{f_z}(x)|/x\to\infty$.
This proves the sharpness assertion of Corollary~\ref{cor:box}.

\subsection{The other terms in the cancellation bound}

The finite products above test the term $U\log(2+U)$ when it
is smaller than $\delta y$. Two simple families account for the
remaining features of \eqref{eq:cancel}.

\begin{proposition}\label{prop:others}
There are zero-free examples satisfying \eqref{eq:box} and
$E_1\to\infty$ in each of the following ranges.
\begin{enumerate}
\item For each fixed $0<\delta\le1/4$ one can take $H=\exp y$
and obtain
\[
 E_1=\delta y,\qquad
 \frac{|S_f(x)|}{x}\sim\frac{\exp(-\delta y)}{\ee(1-\delta)}.
\]
\item With $\delta$ allowed to depend on $H$, there are examples
as $H\to\infty$ with
\[
 E_1\ge H,\qquad \frac{|S_f(x)|}{x}\sim\frac{1}{2H}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), put $\theta=\delta+1/y$ and $f(n)=n^{-\theta}$.
Throughout the rectangle $\re(s+\theta)\ge1+1/y$, so
$F(s)=\zeta(s+\theta)$ is holomorphic and zero-free there, and
$|F(s)|\le1+y$. Take $M=\log(1+y)$. Since $M/\Delta\to0$,
we have $U\sim\Delta/\log2$, whence
$U\log(2+U)>\Delta$ for all large $y$. Thus $E_1=\Delta$.
Integral comparison gives
\[
 x^{-1}\sum_{n\le x}n^{-\theta}
 =\frac{x^{-\theta}}{1-\theta}+O(x^{-1}),
\]
which proves the first assertion.

For (2), take $f(n)=n^{2\ii H}$ and $H\ge2$. The series is
$F(s)=\zeta(s-2\ii H)$. On the compact rectangle
$1\le\re s\le2$, $|\im s|\le H+1$, it is holomorphic and
zero-free by the classical nonvanishing of $\zeta$ on $\re s=1$
\cite[Chapter~3]{Titch}. Compactness gives some
$0<\delta=\delta_H\le1/4$ and finite $M=M_H\ge1$ for which
\eqref{eq:box} holds and $F$ is zero-free throughout
$\mathcal B(\delta,H)$. Fix these parameters before choosing $y$.
As $y\to\infty$ with $H$ fixed, $\Delta\to\infty$ and
$M_H/\Delta\to0$, so again $U\sim\Delta/\log2$ and eventually
$E_1=\Delta$.
Choose $y$ large enough that $E_1\ge H$. Euler summation gives
\[
 \frac{S_f(x)}x=\frac{x^{2\ii H}}{1+2\ii H}
           +O\bigl((1+Hy)\ee^{-y}\bigr).
\]
The error is $o(1/H)$ as $H\to\infty$ since $y\ge4H$.
\end{proof}

In (1) the pole lies just outside the left side of the rectangle.
In (2) the pole lies above it. In particular the latter example
precludes replacing $1/H$ by $o(1/H)$ in a bound uniform in
$\delta$, even if the exponential term is retained.

\section{A completely multiplicative family with nearby zeros}
\label{sec:construction}

Throughout this section $Y,\lambda,x,H,\delta,M$ are as in
\eqref{eq:familypars}. We start with the coefficients $n^{-\lambda}$,
whose sum up to $x$ has the desired size. To cancel the pole of
$\zeta(s+\lambda)$ without changing any of these coefficients up
to $x$, we modify the Euler factors at primes near $\exp(mY)$
for $m=1,2,\ldots$. The factor we want to introduce is
\[
 1-\exp\bigl(-Y(s-1+\lambda)\bigr).
\]
Its logarithm is a sum of exponentials with frequencies $mY$.
In each block of primes we match sufficiently many moments to
realize one exponential up to an error that is summable throughout
the rectangle.

There is a related qualitative result for Helson zeta functions.
Andersson~\cite[Theorem~2]{Andersson} represents suitable analytic
functions as a Helson zeta function times a zero-free entire
function. Here we need simultaneous control of the coefficients
up to $x$, the growth on an expanding rectangle and the locations
of the zeros. The construction below gives all three estimates
with real coefficients of modulus at most one.

\subsection{Matching moments on blocks of primes}
For an integer $m\ge1$ write
\begin{equation}\label{eq:block}
 u=mY,\qquad w=\exp(-4u^{1/3}/5),\qquad
 J=\lfloor u\rfloor,\qquad b_m=\frac{\exp(-\lambda u)}{m}.
\end{equation}
For primes $p$ put $t_p=\log p-u$ and set
$I_m=\{p:|t_p|\le w\}$. The notation $u,w,J,t_p$ is local to a
block. The blocks are disjoint and all their primes exceed $x$.

\begin{lemma}\label{lem:moments}
For all sufficiently large $Y$ and every $m\ge1$ there are real
numbers $d_p$, $p\in I_m$, with $|d_p|\le1/2$ such that
\begin{equation}\label{eq:match}
 \sum_{p\in I_m}\frac{d_p}{p}P(t_p)=b_m P(0)
 \qquad(\deg P\le J).
\end{equation}
The same coefficients work for all complex polynomials of these
degrees.
\end{lemma}

\begin{proof}
First take a real polynomial $P$ and let $\|P\|$ denote its
supremum norm on $[-w,w]$. Markov's inequality on this interval
(see Harris~\cite[Theorem~1]{Harris}) gives
$\|P'\|\le J^2\|P\|/w$. At a point of maximum modulus, at least
one of the two directions along the interval has length at least
$w$. Thus some subinterval $[a,a+\ell]\subset[-w,w]$ of length
$\ell=w/(2J^2)$ satisfies $|P(t)|\ge\|P\|/2$ throughout.

We need a prime count uniform in both $a$ and $m$. Put
$X_0=\exp(u+a)$ and $X_1=\exp(u+a+\ell)$. Then
$X_1-X_0\asymp\ee^u\ell$, and
$\operatorname{li}(X_1)-\operatorname{li}(X_0)\asymp\ee^u\ell/u$.
By Johnston and Yang~\cite[Corollary~1.3]{JY}, for $j=0,1$,
\[
 |\pi(X_j)-\operatorname{li}(X_j)|
 \ll \ee^u u^{0.515}\exp(-0.827\sqrt u)
 =o\left(\frac{\ee^u w}{J^2u}\right).
\]
Indeed $J\le u$ and $\sqrt u$ grows faster than $u^{1/3}$.
The estimate is uniform for $u\ge Y$ as $Y\to\infty$.
It follows that $\pi(X_1)-\pi(X_0)\gg\ee^u w/(J^2u)$, so
for some absolute $c_0>0$ we have
\begin{equation}\label{eq:sampling}
 \sum_{p\in I_m}\frac{|P(t_p)|}{p}
 \ge c_0\frac{w}{J^2u}\|P\|\ge2b_m\|P\|.
\end{equation}
For the last step, $\lambda u=mY^{1/3}\ge u^{1/3}$ gives
$b_m J^2u/w\le u^3\exp(-u^{1/3}/5)=o(1)$ uniformly in $m$.

On the real subspace of $\ell^1(I_m)$ consisting of vectors
$(P(t_p)/p)_{p\in I_m}$, the rule
\[
 (P(t_p)/p)_{p\in I_m}\longmapsto b_m P(0)
\]
is well defined and has norm at most $1/2$ by
\eqref{eq:sampling}. Extend it with the same norm by the
Hahn--Banach theorem. Finite-dimensional $\ell^1$ duality gives
real coefficients $d_p$ with $\max |d_p|\le1/2$ satisfying
\eqref{eq:match}. Apply the identity to the real and imaginary
parts of $P$ to obtain the complex version.
\end{proof}

\subsection{The Euler product on the rectangle}
Choose $d_p$ in each block as in Lemma~\ref{lem:moments}, and put
$d_p=0$ outside the blocks. Define $f$ by complete multiplicativity
from
\begin{equation}\label{eq:fconstructed}
 f(p)=p^{-\lambda}-d_p .
\end{equation}
On a block $p^{-\lambda}\le\exp(-\lambda(Y-1))<1/2$ for large
$Y$. Thus $|f|\le1$ and $f\in\mathcal C(1)$. For $n\le x$ all
prime divisors lie outside the blocks, so $f(n)=n^{-\lambda}$.
Integral comparison, uniformly for $0<\lambda\le1/2$, gives
\[
 \frac{S_f(x)}x=\frac{x^{-\lambda}}{1-\lambda}+O(x^{-1})
 \sim \exp(-Y^{1/3}/2).
\]
This proves \eqref{eq:familymean}.

\begin{lemma}\label{lem:representation}
Let $\Omega=\{s:\re s>2/3,\ |s-1|<2H\}$. There is a holomorphic
function $g$ on $\Omega$ with $\sup_\Omega|g|\ll1$, uniformly in
$Y$, such that $F$ continues to $\Omega$ as
\begin{equation}\label{eq:representation}
 \color{Berry}
 F(s)=\zeta(s+\lambda)
       \bigl(1-\exp(-Y(s-1+\lambda))\bigr)\exp g(s).
\end{equation}
At $s=1-\lambda$ the right-hand side has a removable singularity
with value $Y\exp g(1-\lambda)$. This continuation satisfies
\eqref{eq:box} with the parameters in \eqref{eq:familypars}.
\end{lemma}

\begin{proof}
For $s\in\Omega$ define
\[
 R_m(s)=\sum_{p\in I_m}d_p p^{-s}
              -b_m\exp(-(s-1)u).
\]
Take the Taylor polynomial of degree $J$ at $t=0$ of
$\exp(-(s-1)t)$ in \eqref{eq:match}. Its constant term is one.
On $|t|\le w$ the remainder is bounded by
$\exp(2Hw)(2Hw)^{J+1}/(J+1)!$. We have
\[
 2Hw\le 2\exp(-u^{1/3}/5),\qquad
 \sum_{p\in I_m}\frac1p\ll1 ,
\]
where the second estimate follows even by summing over all
integers in the block. Factoring $\exp(-(s-1)u)$ out of the
prime sum and using $\re s>2/3$ yields
\begin{equation}\label{eq:Rm}
 |R_m(s)|\ll\ee^{u/3}(2Hw)^{J+1}
 \ll\exp(-c_2 u^{4/3})
\end{equation}
with an absolute $c_2>0$, since $J+1>u$. Thus $\sum_m R_m(s)$
converges absolutely and uniformly on $\Omega$. The same holds for
\[
 G_2(s)=\sum_p\sum_{j\ge2}
       \frac{f(p)^j-p^{-j\lambda}}{j p^{js}},
 \qquad
 |G_2(s)|\le2\sum_p\sum_{j\ge2}\frac{1}{j p^{2j/3}}\ll1 .
\]
Set $g=G_2-\sum_{m\ge1}R_m$. This gives the asserted analyticity
and uniform bound.

Only on $\Omega\cap\{\re s>1\}$ do we now take logarithms,
using the absolutely convergent Euler products. By
\eqref{eq:fconstructed} the terms with $j=1$ contribute
$-\sum_p d_p p^{-s}$. Hence
\begin{align*}
 \log F(s)-\log\zeta(s+\lambda)
 &=g(s)-\sum_{m\ge1}\frac{\exp(-mY(s-1+\lambda))}{m}\\
 &=g(s)+\log\bigl(1-\exp(-Y(s-1+\lambda))\bigr).
\end{align*}
Exponentiation gives \eqref{eq:representation} on the overlap.
The residue of $\zeta$ at $1$ is one, so the apparent pole at
$1-\lambda$ is removable with the stated nonzero value. The
product therefore extends $F$ holomorphically to all of $\Omega$.

For large $Y$ the closed rectangle $\mathcal B(\delta,H)$ lies
in $\Omega$. Write $z=s+\lambda$ and $v=z-1$. Euler summation
gives $\zeta(z)-1/(z-1)=O(1+|z|)$ for $\re z\ge3/4$.
Since $\re v\ge-1/4$ in the rectangle,
\[
 \abs{\frac{1-\exp(-Yv)}{v}}
 =\abs{\int_0^Y\exp(-tv)\dd t}\le Y\ee^{Y/4}
\]
with the continuous interpretation at zero. Also
$|1-\exp(-Yv)|\le2\ee^{Y/4}$. Consequently
\[
 \max_{\mathcal B(\delta,H)}|F|
 \ll(Y+H)\ee^{Y/4}\le\ee^Y
\]
for all sufficiently large $Y$, as required.
\end{proof}

The bound $M=Y$ also has the correct order for this family.
At $s=3/4$ we have $\zeta(3/4+\lambda)\to\zeta(3/4)\ne0$,
as follows from the alternating Dirichlet series for
$(1-2^{1-s})\zeta(s)$ on the real interval $(0,1)$. Thus
\eqref{eq:representation} gives
$\log|F(3/4)|=Y/4-Y^{1/3}+O(1)$. Together with the upper
bound just proved, this yields
\[
 \log\max_{\mathcal B(\delta,H)}|F|=Y/4+O(Y^{1/3}).
\]

\subsection{Counting zeros in open disks}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:family}]
It remains to prove \eqref{eq:familycount} and the zero-free
assertion. By Lemma~\ref{lem:representation}, the zeros of $F$
in the rectangle are precisely the following two multisets,
restricted to the rectangle,
\begin{equation}\label{eq:zerosfamily}
 1-\lambda+\frac{2\pi\ii j}{Y}\quad(j\in\mathbb Z\setminus\{0\}),
 \qquad
 \rho-\lambda\quad(\zeta(\rho)=0).
\end{equation}
The first zeros come from a simple factor. Multiplicities add
in the product, and the index $j=0$ is excluded by the pole
cancellation. For $|v|\le H$ and $|s-(1+\ii v)|<\lambda$
we have $\re(s+\lambda)>1$, so neither multiset meets this disk.

Fix $\lambda<r\le\delta$. For the first multiset the condition is
\[
 \left|\frac{2\pi j}{Y}-v\right|<\sqrt{r^2-\lambda^2},\qquad j\ne0 .
\]
The number of integers in an open interval differs from its
length by at most one. Deleting $j=0$ if necessary, the count
therefore lies between $Y\sqrt{r^2-\lambda^2}/\pi-2$ and
$Y\sqrt{r^2-\lambda^2}/\pi+1$.

For the second multiset apply Jensen's formula to the entire
function $P(z)=(z-1)\zeta(z)$ about $w_v=2+\ii v$. The disk
$|z-(1+\lambda+\ii v)|<r$ is contained in
$|z-w_v|<7/5$, since $1-\lambda+r\le5/4$. We have
$|P(w_v)|\ge1/\zeta(2)$ by the absolutely convergent series for
$1/\zeta(w_v)$. On $|z-w_v|\le8/5$ we have $\re z\ge2/5$,
so Euler summation gives $|P(z)|\ll(2+|v|)^2$. Each zero within
$7/5$ contributes at least $\log(8/7)$ to the Jensen sum at radius
$8/5$ (or take the limit from below). Their number is therefore
$O(\log(2+|v|))=O(Y^{1/3})$ uniformly for $|v|\le H$.
Combining the two counts proves \eqref{eq:familycount}.
\end{proof}

\subsection{What the example shows}
First consider the smallest radii in Theorem~\ref{thm:box}.
For the family above let $N=x/S_f(x)$ and $L=c\log(2N)$.
By \eqref{eq:familymean},
\[
 N\sim\exp(Y^{1/3}/2),\quad H/N\to\infty,\quad
 L\sim(c/2)Y^{1/3},\quad L/y\sim c\lambda .
\]
In particular $L\le y/2$ and $H\ge cN$ for large $Y$. Since
$\log(2+M/L)\sim(2/3)\log Y$ and $\log L\sim(1/3)\log Y$,
\begin{equation}\label{eq:radiiattained}
 R_M(L,1)\sim3Cc\lambda,\qquad
 R_M(L,k)\asymp_\varepsilon\lambda
 \quad(1\le k\le L^{1-\varepsilon})
\end{equation}
for every fixed $0<\varepsilon<1$. In this range
$1+\log(L/k)\ge1+\varepsilon\log L$ and all the radii are
eventually admissible.

To compare with the actual radii, let
\[
 d_k(v)=\inf\{0<r\le\delta:n_F(v,r)\ge k\},\qquad
 r_k=\sqrt{\lambda^2+\pi^2(k+2)^2/Y^2}.
\]
Whenever $r_k\le\delta$, the lower bound in \eqref{eq:familycount}
gives $n_F(v,r_k)\ge k$, even with the open-disk convention.
Since $n_F(v,\lambda)=0$, we have
\begin{equation}\label{eq:actualradii}
 \color{Berry}
 1\le \frac{d_k(v)}{\lambda}\le\frac{r_k}{\lambda}
   =\sqrt{1+\frac{\pi^2(k+2)^2}{Y^{2/3}}}\qquad (|v|\le H).
\end{equation}
Thus for any $K_Y\ge1$ with $K_Y=o(Y^{1/3})$ one has
$d_k(v)\sim\lambda$ uniformly for $|v|\le H$ and $1\le k\le K_Y$. In particular the predicted radii in
\eqref{eq:radiiattained} have the correct order for every
allowed center in the indicated range of $k$. When $k\asymp L$,
\eqref{eq:actualradii} still gives $d_k(v)\asymp\lambda$, whereas
$R_M(L,k)\asymp\lambda\log Y$. To attain the larger radius we
will use the different distribution of zeros constructed in
Sections~\ref{sec:models}--\ref{sec:finish}.

We next test the hypotheses of Theorem~\ref{thm:cancel}. Here
$\Delta=Y/8$, $U=\Delta/\log 10$ and $E_1=\Delta$ for large
$Y$. For every fixed $b>0$,
\begin{equation}\label{eq:examplefailure}
 H^{-1}+\exp(-b\Delta)
 =o\left(\frac{S_f(x)}x\right),
\end{equation}
since $3/5>1/2$. In particular \eqref{eq:box} alone cannot imply
\eqref{eq:cancel} with $k=1$.

Even if the inequalities $n_F(v,\delta)<k$ are retained, one
cannot simply omit the condition $E_k\ge Bk$. Indeed, by
\eqref{eq:familycount},
\[
 n_F(v,\delta)=(2/\pi+o(1))\Delta<\Delta
 \qquad(|v|\le H).
\]
With $k=\Delta$ the count hypothesis holds, whereas
\[
 E_\Delta=\frac{\log(2+1/\log 10)}{\log 10}\,\Delta
 \asymp\Delta.
\]
By \eqref{eq:examplefailure} the conclusion \eqref{eq:cancel}
fails for this choice of $k$ for every fixed $b>0$.
This shows the need for a restriction on $k$ but does not
determine the best constant in that restriction.

\subsection{Sharpness at moderate growth and of the weight}\label{sub:sharp-weight}
We now restrict the rectangle of Theorem~\ref{thm:family}, keeping
$f,x,H$ unchanged. This covers the complementary range $D\le p$
at a different length $y$ from Theorem~\ref{thm:sharp-radius}.

\begin{proposition}\label{prop:moderate}
Let $L\to\infty$, $1\le k\le L$ and $1\le D\le p=1+\log(L/k)$.
There are real completely multiplicative examples with $|f|\le1$
satisfying \eqref{eq:box} with $M=\Ract(\delta,H)$ and
\[
 \log N\asymp L,\quad c\log(2N)\le L\le y/2,\quad
 H\ge cN,\quad y\asymp L^3,\quad \log(M/L)\asymp D .
\]
For some fixed $\gamma_0>0$, simultaneously for $|v|\le H$,
\begin{equation}\label{eq:moderate}
 \color{Berry}
 n_F(v,\gamma_0 R_M(L,k))=0,\qquad
 n_F(v,R_M(L,k))\ge 2k,\qquad R_M(L,k)\asymp L/y.
\end{equation}
The radius $R_M(L,k)$ is at most $\delta$.
\end{proposition}

\begin{proof}
Take $Y=(L/c)^3$, $\lambda=Y^{-2/3}$ and $y=Y/2$ in
Theorem~\ref{thm:family}. Then $\log N\sim L/(2c)$ and
$\log H=3L/(5c)$. Put $\delta=A\ee^D\lambda$ for a large
fixed $A$. Since $\ee^D\le\ee L$, this width tends uniformly
to zero. By \eqref{eq:representation} and the proof of
Lemma~\ref{lem:representation},
\[
 \log\max_{\Bbox(\delta,H)} |F|
       =(\delta-\lambda)Y+O(\log(Y+H)).
\]
For the upper bound use
$|(1-\ee^{-Yz})/z|\le Y\exp((\delta-\lambda)Y)$ with
$z=s-1+\lambda$. At the real point $1-\delta$ the factor
$|\zeta(1-\delta+\lambda)|\asymp1/(\delta-\lambda)$ by the
Laurent expansion, and $|1-\ee^{Y(\delta-\lambda)}|
\asymp\ee^{Y(\delta-\lambda)}$. Hence $M\asymp A\ee^D L/c$
with constants independent of $A$ for $A$ sufficiently large.
Choose $A$ so large that $\log(M/L)\asymp D$ for $D\ge1$.
Since $D\le p$ and $L/y=2c\lambda$,
\[
 C L/y\le R_M(L,k)\ll_{c,C}(1+\log A)\lambda.
\]
We may thus fix $A$ with $R_M(L,k)<\delta$ throughout.
All zeros in the rectangle have real part at most $1-\lambda$
by \eqref{eq:zerosfamily}, giving the first count for small enough
$\gamma_0$. Since $Y\lambda=L/c$ and $C\ge2^{17}$, the first
multiset alone contributes at least
\[
 \frac{Y}{\pi}\sqrt{(2Cc\lambda)^2-\lambda^2}-2
 =\frac{L}{\pi c}\sqrt{4C^2c^2-1}-2\ge 2L
\]
to the second count for large $L$. For fixed $L,D$ this works at
every allowed height and simultaneously for all $1\le k\le L$
such that $D\le1+\log(L/k)$.
\end{proof}

\begin{proposition}\label{prop:weight}
Let $g(t)\to\infty$ as $t\to\infty$. In \eqref{eq:W} multiply
either $1-\re\rho$ or $(\im\rho-v)^2/r$ by $g(L)$, leaving the
other term unchanged. With these weights Theorem~\ref{thm:two}
fails. The same holds for Theorem~\ref{thm:two-cancel} with
multiplier $g(E)$, even with $u=r$. For the horizontal term
the counterexamples allow any prescribed $1\le k\le L$ in the
inverse theorem and $1\le k\le E/B$ for cancellation. For the
ordinate term they allow both $k=L$ and $k\to\infty$ with
$k=o(L)$, taking $E=BL$ for cancellation.
\end{proposition}

\begin{proof}
Fix the proposed $c,C\ge2$, $b>0$, $B\ge1$. Take $E=BL$
and fix $c'>\max\{c,1/(bB)\}$. Use the construction of
Proposition~\ref{prop:moderate} with $D=1$, $Y=(L/c')^3$ and
$r=\delta=A\ee\lambda$. Then $Y\lambda=L/c'$, $y\lambda=L/(2c')$,
$\log N\sim L/(2c')$ and $\log H=3L/(5c')$. In particular
$c\log(2N)\le L\le y/2$ and $H\ge cN$ for large $L$.
As before, $M\asymp ry=A\ee L/(2c')$ with comparison constants
independent of large fixed $A$. We may thus fix $A$ so large
that for every $1\le k\le L$ and $|v|\le H$,
\[
 R_{\avlog(v,r)}(L,k)\le R_M(L,k)\le r,\qquad
 \Escale_k(M,r)\ge E,\qquad M\ge L.
\]
Indeed $\Escale_k(M,r)\gg ry$ since $M\ll ry$. With
$p=1+\log(L/k)$, both $\sigma=py/(12800L)$ and
$\sigma=(y/E)\log(2+E/k)$ satisfy $\sigma\lambda\gg_{c',B}p$.
Write $G$ for $g(L)$ or $g(E)$ as appropriate and $\widetilde K(v)$
for the modified count on the entire disk.

\smallskip
\noindent\textcolor{Teal}{\textit{Distance from the line.}}
Every zero has $1-\re\rho\ge\lambda$ by \eqref{eq:zerosfamily}.
Since $n_F(v,r)\ll_{A,c'} L$ by \eqref{eq:familycount},
\begin{equation}\label{eq:weight-test}
 \widetilde K(v)\ll_{A,c'} L\exp(-G\sigma\lambda)=o(k)
\end{equation}
uniformly in $v,k$, using $L/k=\ee^{p-1}$.

\smallskip
\noindent\textcolor{Teal}{\textit{Distance from the selected height.}}
For the first multiset in \eqref{eq:zerosfamily}, drop the horizontal
decay and extend the sum to all lattice points. Its contribution
is at most
\[
 \sum_{j\in\mathbb Z}
   \exp\left(-\frac{G\sigma}{r}(2\pi j/Y-v)^2\right)
 \ll 1+Y\sqrt{\frac r{G\sigma}}
 \ll_{A,c',B}1+\frac L{\sqrt G}.
\]
The first inequality follows by comparison with the Gaussian
integral on either side of the maximum, retaining at most two
terms separately. It is uniform in the translation $v$.

For the shifted zeta zeros we need a count $o(L)$ at this
smaller radius. Put $P(z)=(z-1)\zeta(z)$ and $w=1+2r+\ii v$.
The relevant zeta zeros lie in $|z-w|<3r$, since
$|z-(1+\lambda+\ii v)|<r$ and $\lambda<r$. We have
$|P(w)|\ge |w-1|/\zeta(1+2r)\gg r|w-1|$.
For $|z-w|\le4r$, put $X=\lceil2H\rceil$ and $\xi=\re z\ge1-2r$.
Euler summation gives, with the continuous value at $z=1$,
\[
 P(z)=(z-1)\sum_{n\le X}n^{-z}+X^{1-z}
           +O\bigl(|z-1|\,|z|X^{-\xi}\bigr).
\]
Since $\log X\asymp_{c'} L$, $r\asymp_{A,c'} L^{-2}$, $|z|\ll X$
and $|z-1|\le3|w-1|$, we get
$\max_{|z-w|\le4r}|P(z)|\ll1+|w-1|\log X$.
Jensen's formula therefore bounds the number inside $3r$ by
\[
 \ll 1+\log\frac{1+|w-1|\log X}{r|w-1|}\ll_{A,c'}\log L,
\]
where $|w-1|\ge2r$. Thus $\widetilde K(v)\ll_{A,c',B}
\log L+L/\sqrt G=o(L)$, which suffices for $k=L$.
We may also take $k=L/\min\{G^{1/4},\sqrt L\}$. Indeed,
\[
 \frac{\widetilde K(v)}{k}
 \ll_{A,c',B}\frac{\log L}{\sqrt L}+G^{-1/4}=o(1)
\]
uniformly in $v$, while $k\ge\sqrt L$ and $k/L\to0$.

For either modification the outer count is $o(k)$ at every
permitted height, contradicting the requirement $K\ge2k$ in
Theorem~\ref{thm:two}. For Theorem~\ref{thm:two-cancel} take $u=r$.
Then $\widetilde K(v)<k\le L\le M$, so both exponents in
\eqref{eq:two-test} are at least $\Escale_k(M,r)\ge E\ge Bk$.
Yet $H^{-1}+\exp(-bE)=o(1/N)$ since
$1/(2c')<\min\{3/(5c'),bB\}$. Taking $L=E/B$ gives the full
range of prescribed counts for the horizontal term.
\end{proof}

For the ordinate term the lattice bound suffices when
$\log L+L/\sqrt G=o(k)$. Theorem~\ref{thm:ord} covers every
prescribed $k$ using two choices of radius.

\section{A model with a prescribed number of zeros}\label{sec:models}
We begin the proof of Theorem~\ref{thm:sharp-radius}.
Write $w=T(s-1)$. We first choose $q<k$ ordinates so that their
exponential sum is small at frequencies $t\ge1$. This allows a
product $P(w)$ with $q$ zeros to have a logarithm given by a Laplace
transform with small density on the right. Its size on the left
will force a large partial sum. Directly using $P$ would allow
excessive growth on the full rectangle. We truncate the Laplace
transform of $P$ itself and control the resulting change in its
logarithm on the right. This retains exactly $q$ zeros in
$\re w\ge-R$, even though the final rectangle extends much farther.
The parameter $R$ will be a large constant times $D$ in
Theorem~\ref{thm:sharp-radius}.

\subsection{Choosing the ordinates}\label{sec:nodes}
Use $\widehat\nu(t)=\int_{\mathbb R}\ee^{\ii tv}\nu(v)\dd v$.
All constants until the final choice of parameters are absolute.

\begin{lemma}\label{lem:quad}
For every sufficiently large even integer $q$ there are an even
probability density $\nu_q$ and a symmetric list of real numbers
$v_1,\ldots,v_q$ with the following properties. For a fixed
$0<\kappa<1/4$, independent of $q$,
\begin{align}
 &0\le\widehat\nu_q(t)\le1,\qquad
 \widehat\nu_q(t)\ge1/2\ \ (|t|\le2\kappa),\label{eq:positive}\\
 &\sumn_q(t):=\sum_{j=1}^q\ee^{\ii t v_j}
       =q\widehat\nu_q(t)+O(1+t^2),\quad t\in\mathbb R,\qquad
 |\sumn_q(t)|\ll1+t^2\quad (|t|\ge1).\label{eq:osc}
\end{align}
Moreover, uniformly for $U\ge1$,
\begin{equation}\label{eq:node-tail}
 \nu_q(v)\ll(1+v^2)^{-1},\qquad
 \#\{j:|v_j|>U\}\ll q/U+1.
\end{equation}
The conclusions also hold for $q=0,1$. Use any one of the above
densities in both cases, with the empty list for $q=0$ and the
single node $v_1=0$ for $q=1$.
\end{lemma}

\begin{proof}
Fix $h=1/2$ and $B=128$. Write $l=\log q$ and take
\[
 \nu_q(v)=c_q\,\frac{\cosh h-\cos(hv)}{1+v^2}\,
                         \exp(-v^2/(Bl)),\qquad \int\nu_q=1 .
\]
Since $\cosh h>1$, $c_q\asymp1$ and
$\nu_q(v)\asymp g(v):=\exp(-v^2/(Bl))/(1+v^2)$.
Twice integrating by parts gives
\[
 \frac{\cosh h-\cos(hv)}{1+v^2}
     =\int_0^h\sinh(h-u)\cos(uv)\dd u .
\]
The Fourier transform of the Gaussian is
$\sqrt{\pi Bl}\exp(-Blt^2/4)$. Averaging its translates by
$\pm u$ in the last identity gives nonnegativity and, for $|t|\ge1$,
\[
 \widehat\nu_q(t)\ll\sqrt l\,\exp(-Bl(|t|-h)^2/4)\ll q^{-2}.
\]
Uniform domination by a constant times $(1+v^2)^{-1}$ gives the
lower bound in \eqref{eq:positive} by continuity at zero, uniformly
in $q$.

Partition $\mathbb R$ into $q$ consecutive intervals of $\nu_q$-mass
$1/q$, and take $v_j$ to be the barycenter of the $j$th interval.
The nodes are symmetric. Let $V$ be the left endpoint of the
rightmost interval. We claim
\[
 V\asymp l,\qquad g(V)\asymp 1/q,\qquad
 \int_{-V}^V\frac{\dd v}{\nu_q(v)}\ll q .
\]
Indeed, at $v=\alpha l$ for fixed $\alpha>0$,
$\int_v^\infty g(u)\dd u\asymp_\alpha g(v)$ by integration over
$[v,v+1]$ for the lower bound and exponential decay for the upper
bound. Since $g(\alpha l)\asymp_\alpha l^{-2}q^{-\alpha^2/B}$,
bracketing $\sqrt B$ by two positive constants gives $V\asymp l$.
The comparison is uniform for $\alpha$ in a compact subinterval
of $(0,\infty)$, so it applies at $V$. For $0\le v\le V$,
\[
 g(v)^{-1}\le g(V)^{-1}\exp(-V(V-v)/(Bl)),
\]
which proves the last estimate.

For each bounded interval $I$ of the partition, Cauchy--Schwarz gives
$|I|^2\le q^{-1}\int_I\nu_q^{-1}$. The squared lengths therefore
sum to $O(1)$. Taylor's formula about each barycenter cancels the
linear term and bounds the discrepancy on $I$ by
$t^2|I|^2/2$ after multiplication by $q$. The two unbounded
intervals cost at most four in total. This proves \eqref{eq:osc}.
Each node belongs to its interval. The intervals outside $[-U,U]$
have total mass $O(1/U)$, and at most two more cross its endpoints.
This proves \eqref{eq:node-tail}. For $q=0,1$ the claims follow
directly from $\sumn_0=0$ and $\sumn_1=1$.
\end{proof}

\subsection{A factor with one zero}
For a kernel $u$ on $[0,\infty)$ write
$\Lapl u(w)=\int_0^\infty u(t)\ee^{-wt}\dd t$ whenever this
integral converges absolutely.

Recall the Dickman function $\rho_D$ from \eqref{eq:hil}, determined by $\rho_D(t)=1$
on $[0,1]$ and $t\rho_D'(t)=-\rho_D(t-1)$ for $t>1$, with continuous
matching at $1$. Integrating the equation gives
$t\rho_D(t)=\int_{t-1}^t\rho_D(u)\dd u$ for $t\ge1$. This excludes a first
zero, so $\rho_D$ is positive and nonincreasing. Iterating
$\rho_D(t)\le\rho_D(t-1)/t$ gives $\rho_D(t)\le1/\lfloor t\rfloor!$.
Define
\[
 h_0(t)=\mathbf1_{[1,\infty)}(t)\frac{\rho_D(t-1)}{t},\qquad
 E(z)=1-\Lapl h_0(z)=z\Lapl\rho_D(z),
\]
where $h_0$ is taken to be zero below $1$. The last equality
follows by integration by parts. Both transforms are entire. We have
$E'(z)=\int_1^\infty\rho_D(t-1)\ee^{-zt}\dd t=\ee^{-z}\Lapl\rho_D(z)$, so $0$ is a simple zero and there
are no other zeros by uniqueness for $E'=(\ee^{-z}/z)E$ off $0$.
Integration of this equation gives
\begin{align}
 E(z)&=\exp\left(-\int_1^\infty \ee^{-zt}\frac{\dd t}{t}\right)
                   &&(\re z>0),\label{eq:Er}\\
 E(z)&=E'(0)z\exp\left(\int_0^1(\ee^{-zt}-1)\frac{\dd t}{t}\right)
                   &&(z\in\mathbb C).\label{eq:El}
\end{align}
For \eqref{eq:Er} use the limit $E(x)\to1$ as $x\to+\infty$.
In particular, for $r>0$ and $u$ real,
\begin{equation}\label{eq:refl}
 \log\frac{|E(-r+\ii u)|}{|E(r+\ii u)|}
     =2\int_0^1\sinh(rt)\cos(ut)\frac{\dd t}{t}.
\end{equation}
For $R\ge1$ we will also use
\begin{equation}\label{eq:Ebound}
 |\log|E(z)||\le 2\ee^R\qquad(\re z\ge-R,\ |z|\ge1).
\end{equation}
If $|\im z|\ge1$, integrate $E'/E$ horizontally towards $+\infty$.
Otherwise first move vertically away from the real axis to imaginary
part $1$ or $-1$, keeping the modulus at least one. Each segment
costs at most $\ee^R$. The upper bound for $\log|E|$ extends to
$|z|<1$ by the maximum modulus principle.

\subsection{Growth of the product on the left}
Take $q$ and $v_j$ from Lemma~\ref{lem:quad}. Fix a sufficiently
large absolute $\beta\ge2$, independent of $q$. Put
\begin{equation}\label{eq:model}
 P(w)=\exp\left(\int_2^3 \ee^{-(w+\beta)t}\dd t\right)
                   \prod_{j=1}^q E(w+\beta-\ii v_j).
\end{equation}
The extra exponential ensures growth on the left even when $q=0$.
For $\re w\ge0$, \eqref{eq:Er} gives $P=\exp(\Lapl\lambda)$ with
\begin{equation}\label{eq:lambda}
 \lambda(t)=\ee^{-\beta t}
  \left(\mathbf1_{[2,3]}(t)-\mathbf1_{[1,\infty)}(t)\sumn_q(t)/t\right).
\end{equation}
The kernel is defined to be zero below $1$ and is real by symmetry.
For later use set
\[
 \norm{u}_\sigma=\int_0^\infty\ee^{\sigma t}|u(t)|\dd t+
       \operatorname*{ess\,sup}_{t\ge0}\ee^{\sigma t}|u(t)|.
\]
By \eqref{eq:osc} we can and do take $\beta$ so large that
$\norm{\lambda}_1\le1/100$. We also impose the absolute
lower bound on $\beta$ from Lemma~\ref{lem:ord-kernel} below.
Its proof uses only \eqref{eq:osc} and \eqref{eq:lambda}.

For $a>0$ put
\begin{equation}\label{eq:Z}
 Z_q(a)=\int_2^3\ee^{at}\dd t+
             2q\int_0^1\sinh(at)\widehat\nu_q(t)\frac{\dd t}{t}.
\end{equation}
Write $Z(a)=Z_q(a)$ when $q$ is fixed.

\begin{lemma}\label{lem:growth}
Uniformly for $a\ge1$,
\begin{align}
 \log|P(-\beta-a)|&=Z(a)+O(\ee^a),\label{eq:real}\\
 \sup_{\re w\ge-\beta-a}\log|P(w)|&\le Z(a)+O(\ee^a).\label{eq:half}
\end{align}
There are absolute $a_{\min}\ge\beta+2$ and $0<\xi<1/8$ such that for $a\ge a_{\min}$
\begin{align}
 (q+1)\ee^{\kappa a}&\ll Z(a)\ll(q+1)\ee^{3a},\quad Z(a)\ge\ee^{2a},
                      \label{eq:scale}\\
 Z(a-1)&\le(1-4\xi)Z(a),\qquad Z(a+1)\ll Z(a).\label{eq:gap}
\end{align}
\end{lemma}

\begin{proof}
On $w=-\beta-a+\ii u$ use \eqref{eq:refl} term by term. By
\eqref{eq:Er} and \eqref{eq:osc} the logarithm of the modulus
of the reflected product satisfies
\[
 \left|\log\left|\prod_j E(a+\ii(u-v_j))\right|\right|
 \le \int_1^\infty \ee^{-at}|\sumn_q(t)|\frac{\dd t}{t}\ll1.
\]
By symmetry $\sum_j\cos((u-v_j)t)=\sumn_q(t)\cos(ut)$, whence
\begin{align*}
 \log|P(w)|={}&\int_2^3\ee^{at}\cos(ut)\dd t\\
 &+2q\int_0^1\sinh(at)\widehat\nu_q(t)\cos(ut)\frac{\dd t}{t}
       +O(\ee^a).
\end{align*}
Indeed $\int_0^1\sinh(at)(1+t^2)\dd t/t\ll\ee^a$, since
$\sinh(at)\le at\ee^{at}$. Now use \eqref{eq:positive} and put
$u=0$ for equality up to the error. For each fixed $a,q$, $P(w)\to1$
as $|w|\to\infty$ in this half-plane. For $E$ this follows by the
horizontal integration in \eqref{eq:Ebound}, with bound
$\ee^a/|\im z|$ for the integral when $|\im z|\ge1$, and from
\eqref{eq:Er} for $\re z\to+\infty$. The exponential in
\eqref{eq:model} has the same limit by direct integration.
The maximum modulus principle proves \eqref{eq:half}.

The interval $[\kappa,2\kappa]$ gives the second term of
\eqref{eq:Z} a lower bound $\gg q\ee^{\kappa a}$ for large $a$.
The upper bound follows from $\widehat\nu_q\le1$. The portion
$t<\kappa/2$ is $O(qa\ee^{\kappa a/2})=o(Z(a))$ uniformly as
$a\to\infty$. For $t\ge\kappa/2$ the ratio
$\sinh((a-1)t)/\sinh(at)$ is at most $\ee^{-\kappa/2}$, and the
first integral decreases by at least the same factor. Thus
$Z(a-1)\le\ee^{-\kappa/2}Z(a)+O(qa\ee^{\kappa a/2})$.
Take $\xi=(1-\ee^{-\kappa/2})/8$ and increase $a_{\min}$ so that
the error is at most $4\xi Z(a)$ for every $q$.
The second follows from
$\sinh((a+1)t)/\sinh(at)\le(1+1/a)\ee^t$ for $t>0$, since
$(1-\ee^{-u})/u$ decreases for $u>0$.
\end{proof}

\section{Truncation and realization by primes}\label{sec:realization}
We need the approximation to $P$ in $\re w\ge-R$ for two reasons.
It must preserve the number of zeros and the large value
in \eqref{eq:real}. Farther to the left we only need an upper
bound. Truncating the Laplace transform of $P$ gives a function
of finite exponential type. We also estimate its logarithm on
the right to make the construction by primes possible.

\subsection{Truncating the Laplace transform}

\begin{lemma}\label{lem:truncate}
Let $R\ge R_0$ for an absolute $R_0$ sufficiently large and set
$W_R=(q+1)\ee^{5R}$. There is an entire
function $Q$ satisfying
\begin{align}
 &|Q(w)-P(w)|\le\ee^{-W_R/2}\quad(\re w\ge-R),\label{eq:near}\\
 &\log|Q(w)|\le XW_R+O((q+1)\ee^{3R})\quad(\re w\ge-X,\ X\ge0).
                                                \label{eq:far}
\end{align}
It has exactly $q$ zeros, with multiplicity, in $\re w\ge-R$.
For $\re w\ge0$ it has a representation $Q(w)=\exp(\Lapl\mu(w))$
with $\mu$ real, supported in $[1,\infty)$ and
$\norm{\mu}_1\le1/50$.
\end{lemma}

\begin{proof}
Convolution on $[0,\infty)$ is submultiplicative for
$\norm{\cdot}_\sigma$ by the $L^1$ and $L^\infty$ convolution
bounds applied after weighting. Adjoin the unit point mass $\mathbf e_0$ at zero
with $\norm{c\mathbf e_0+u}_\sigma=|c|+\norm u_\sigma$.
The series $\exp_* u=\mathbf e_0+\sum_{n\ge1}u^{*n}/n!$ converges
in this norm if $\norm u_\sigma<\infty$. The Laplace transform
converts each convolution to multiplication for $\re w\ge-\sigma$.

We have $P=1+\Lapl u$, where $\mathbf e_0+u$ is the convolution of
\[
 \exp_*(\mathbf1_{[2,3]}(t)\ee^{-\beta t})\quad\text{and the }q
 \text{ factors }\quad
 \mathbf e_0-h_0(t)\ee^{(-\beta+\ii v_j)t}.
\]
In particular $u$ is real by symmetry. The factorial bound for
$\rho_D$ gives
\[
 \norm{h_0}_{R+1}\le 2\sum_{j\ge1}
  \frac{\exp((R+1)(j+1))}{(j-1)!}\le \exp(O(\ee^R)).
\]
The norm of the kernel inside the convolution exponential is
$O(\ee^{3R})$ at weight $R+1$. Hence
$\norm u_{R+1}\le\exp(O(q\ee^R+\ee^{3R}))$.
Put $d=u\mathbf1_{(W_R,\infty)}$ and $Q=1+\Lapl(u-d)$.
Compact support gives entireness. For $\re w\ge-X$,
$|Q(w)|\le1+\ee^{XW_R}\norm u_{R+1}$, proving \eqref{eq:far}.
Also
\[
 \norm d_R\le\ee^{-W_R}\norm u_{R+1}\le\ee^{-W_R/2}
\]
proves \eqref{eq:near}, since
$(q\ee^R+\ee^{3R})/W_R\ll\ee^{-2R}$ independently of $q$.

For $\re w\ge-R$ outside the unit disks about $-\beta+\ii v_j$,
\eqref{eq:Ebound} gives
$|P(w)|\ge\exp(-2q\ee^R-\ee^{3R})>\ee^{-W_R/2}$.
For $q>0$ the disks lie inside the rectangle
$|\re w+\beta|\le2$, $|\im w|\le2+\max_j|v_j|$, which lies in
$\re w\ge-R$ for large $R$. Rouch\'e's theorem gives exactly $q$
zeros inside this rectangle, and the lower bound excludes any
others in the half-plane. For $q=0$ the lower bound applies
everywhere there.

Finally, the Laplace transform of $\exp_*(-\lambda)$ is $1/P$
for $\re w\ge0$ by \eqref{eq:lambda}. Take $r=d*\exp_*(-\lambda)$.
Then $\norm r_1\le\norm d_R\exp(\norm\lambda_1)\le2\ee^{-W_R/2}$
and $\Lapl r=(\Lapl d)/P$ on $\re w\ge0$. Hence
\[
 Q/P=1-\Lapl r,\qquad
 Q=\exp(\Lapl\mu),\qquad
 \mu=\lambda-\sum_{n\ge1}\frac{r^{*n}}{n}.
\]
Indeed the power series for $\log(1-\Lapl r)$ converges absolutely.
The correction to $\lambda$ converges in $\norm{\cdot}_1$ with
norm at most $\norm r_1/(1-\norm r_1)\le4\ee^{-W_R/2}$.
Since $r$ vanishes below $W_R$, each $r^{*n}$ is supported in
$[nW_R,\infty)$.
This proves the assertion without choosing any logarithm across
a zero.
\end{proof}

\subsection{Matching an integral on each block of primes}
In Lemma~\ref{lem:moments} the target was evaluation at a single
point. Here it is integration against a bounded density. The prime
sampling inequality below therefore compares two averages of
the absolute value of a polynomial.

\begin{lemma}\label{lem:prime}
Let $T\ge T_0$, with $T_0$ sufficiently large, and let
$H\ge1$ satisfy $\log(2H)\le T_0^{1/3}/2$.
Suppose $\mu\in L^1([0,\infty))$ is real, supported in
$[T_0/T,\infty)$, and $t|\mu(t)|\le1/50$ almost everywhere.
Put $Q(w)=\exp(\Lapl\mu(w))$ for $\re w>0$ and
$\Omega=\{\re s>2/3,\ |s-1|<2H\}$.
There exist a real completely multiplicative $f$ with $|f|\le1$,
$f(p)=0$ for $p<\ee^{T_0}$, and a holomorphic $g$ on $\Omega$ such that
\begin{equation}\label{eq:realize}
 \color{Berry}
 F(s)=\ee^{g(s)}Q(T(s-1))\quad(s\in\Omega,\ \re s>1),
 \qquad \sup_\Omega |g|\ll\ee^{-T_0/4}.
\end{equation}
The implied constant is absolute. If $Q$ extends to an entire
function, the identity continues $F$ to all of $\Omega$.
\end{lemma}

\begin{proof}
Set $\omega(t)=t\mu(t)$. Changing variables and using the support gives
\[
 \Lapl\mu(T(s-1))=\int_{T_0}^\infty\omega(v/T)\ee^{-(s-1)v}
                         \frac{\dd v}{v}\qquad(\re s>1).
\]
Partition $[T_0,\infty)$ consecutively into half-open intervals
$I=[u,u+\ell)$ with $\ell=\exp(-u^{1/3})$ and put
$J=\lfloor u\rfloor$. For every real polynomial $B$ of degree
at most $J$ we claim that
\begin{equation}\label{eq:prime-quadrature}
 \sum_{\log p\in I}\frac{|B(\log p-u)|}{p}
     \ge\frac12\int_I|B(v-u)|\frac{\dd v}{v}.
\end{equation}
In this proof $p$ in sums denotes a prime. Let $K$ be the maximum
of $|B|$ on $[0,\ell]$. Markov's inequality
\cite[Theorem~1]{Harris} gives $\max|B'|\le2J^2K/\ell$. Thus
$|B|\ge K/2$ on a subinterval of length $\ell/(4J^2)$ and the
integral is
$\gg K\ell/(uJ^2)$. Divide $I$ into $J^6$ equal subintervals.
On each subinterval $I'$,
\[
 \sum_{\log p\in I'}\frac1p=(1+o(1))\int_{I'}\frac{\dd v}{v}
\]
uniformly for $u\ge T_0$. Indeed \cite[Corollary~1.3]{JY} gives
\[
 \pi(X)=\operatorname{li}(X)+O\big(X\exp(-c_0\sqrt{\log X})\big),
 \qquad c_0=0.8,
\]
after absorbing the logarithmic factor in the error. Apply this
at both exponentiated endpoints. The count has main term
$\asymp\ee^u\ell/(uJ^6)$ and relative error
$O(uJ^6\exp(-c_0\sqrt u)/\ell)=o(1)$, including any endpoint
correction of size $O(1)$. The weight $1/p$ varies by a factor $1+o(1)$.
The oscillation of $|B|$ on each subinterval is at most $2K/J^4$.
Using its infimum on each subinterval costs $O(K\ell/(uJ^4))$
in the integral. This proves \eqref{eq:prime-quadrature}.

On the subspace of vectors $(B(\log p-u)/p)_{\log p\in I}$
the functional $B\mapsto\int_I\omega(v/T)B(v-u)\dd v/v$
is well defined with $\ell^1$-operator norm at most $1/25$.
By the real Hahn--Banach theorem and finite-dimensional duality
there are real values $|f(p)|\le1/25$ such that
\[
 \sum_{\log p\in I}\frac{f(p)}p B(\log p-u)
       =\int_I\omega(v/T)B(v-u)\frac{\dd v}{v}
\]
simultaneously for all these polynomials. Complex linearity gives
the same identity for complex polynomials. Set all prime
values below $\ee^{T_0}$ to zero and extend completely multiplicatively.

For $s\in\Omega$ put
\[
 R_I(s)=\sum_{\log p\in I} f(p)p^{-s}
      -\int_I\omega(v/T)\ee^{-(s-1)v}\frac{\dd v}{v}.
\]
Take the degree $J$ Taylor polynomial of $\ee^{-(s-1)t}$ at zero.
For $0\le t\le\ell$ its error is at most
$\ee^{2H\ell}(2H\ell)^{J+1}/(J+1)!$. Since
$\log(2H)\le T_0^{1/3}/2\le u^{1/3}/2$, we have
$2H\ell\le\exp(-u^{1/3}/2)$. The matching identity
and $|\ee^{-(s-1)u}|\le\ee^{u/3}$ now give
\[
 |R_I(s)|\ll\ee^{u/3}(2H\ell)^{J+1}\ll\exp(-c_1u^{4/3})
\]
for an absolute $c_1>0$. Here $\sum_{\log p\in I}1/p\ll1$ even
by summing over all integers in the interval. At most
$O(\exp((n+1)^{1/3}))$ intervals start in $[n,n+1)$, so
$\sum_I\sup_\Omega|R_I|\ll\exp(-c_2T_0^{4/3})$ for some
absolute $c_2>0$. Put
\[
 g(s)=\sum_I R_I(s)+\sum_p\sum_{j\ge2}\frac{f(p)^j}{jp^{js}} .
\]
The second sum is bounded absolutely on $\Omega$ by
$O(\sum_{n\ge\ee^{T_0}}n^{-4/3})=O(\ee^{-T_0/3})$.
Both sums converge normally, proving the assertion about $g$.
On $\Omega\cap\{\re s>1\}$ the Euler product gives
$\log F(s)=g(s)+\Lapl\mu(T(s-1))$. Exponentiation proves
\eqref{eq:realize}.
\end{proof}

\section{Sharpness of the radius, exponent and weights}\label{sec:finish}
The next proposition converts the growth of the model on the
negative real axis into a lower bound for a partial sum. We use
two concentric circles to isolate Taylor coefficients of orders
comparable to $m$. Their Dirichlet series have weights concentrated
at the required scale of $\log x$.

\subsection{Extracting a large partial sum}\label{sub:extract}
For $a\ge a_{\min}$ let
\begin{equation}\label{eq:units}
 Z=Z_q(a),\qquad m=aZ,\qquad T=\ee^m,\qquad H=\exp(m^2).
\end{equation}
We take $m\to\infty$ with $R\ge\max\{R_0,a+\beta+2\}$
and $R=o(T)$. In particular, $R$ need not tend to infinity.
Apply Lemma~\ref{lem:prime} with $T_0=T$ and $Q,\mu$ from
Lemma~\ref{lem:truncate}. Indeed $\log(2H)=o(T^{1/3})$ and
$t|\mu(t)|\le\ee^t|\mu(t)|\le1/50$ almost everywhere.
For the resulting $f$ write $\mathcal F(w)=F(1+w/T)$ where defined.

\begin{proposition}\label{prop:extract}
After an absolute increase of $a_{\min}$, there is an $x>1$
with $S_f(x)\ne0$ such that, writing $y=\log x$ and $N=x/|S_f(x)|$,
\begin{equation}\label{eq:sum}
 \color{Berry}
 d_1TZ\le y\le d_2TZ,\qquad m-O(1)\le\log N\le C_0m
\end{equation}
for absolute $0<d_1<d_2$ and $C_0\ge1$, uniformly in $q,a,R$.
\end{proposition}

\begin{proof}
Since $m=aZ\ge a\ee^{2a}$, we have $a\le(\log m)/2$ and
$\log m=o(Z)$. Put $r_0=2a+\beta$. If $|z|\le r_0+1$, then
$w=a+z$ satisfies $\re w\ge-\beta-a-1\ge-R$ and
$|w|\le3a+\beta+1=o(T)$. Thus \eqref{eq:near} applies and
$1+w/T\in\Omega$. Expand $\mathcal F(a+z)=\sum_{j\ge0}c_jz^j$
on this closed disk.
Equations \eqref{eq:real}--\eqref{eq:gap}, \eqref{eq:near} and
\eqref{eq:realize} give
\begin{align}
 \log|\mathcal F(a-r_0)|&\ge(1-\xi)Z,\label{eq:largeG}\\
 \log\max_{|z|\le r_0-1}|\mathcal F(a+z)|&\le(1-3\xi)Z,\label{eq:smallG}\\
 \log\max_{|z|\le r_0+1}|\mathcal F(a+z)|&\le C_2 Z.\label{eq:outerG}
\end{align}
Indeed $a-r_0=-\beta-a$ and the two leftmost points for the
disks are $-\beta-(a\mp1)$. At the real point \eqref{eq:real} gives
$|P(a-r_0)|\ge\exp(Z/2)$, so the additive error in
\eqref{eq:near} changes its logarithmic modulus by at most one.
For each upper bound apply \eqref{eq:half} to the corresponding
half-plane before adding this error. The resulting errors $O(\ee^{a+1}+1)$ can be made
at most $\xi Z$ by increasing $a_{\min}$, using $Z\ge\ee^{2a}$.

Take $\epsilon=\xi/4$ and $B_1=4(C_2+3)$. Since $2a\le r_0\le3a$,
\[
 \log\frac{r_0}{r_0-1}\le\frac1a,\qquad
 \log\frac{r_0+1}{r_0}\ge\frac1{4a}.
\]
Cauchy's estimate on the smaller disk bounds the sum of the moduli
of the terms with $0\le j\le\epsilon m$ at $-r_0$ by
\[
 (1+\epsilon m)\exp((1-3\xi)Z)
       \left(\frac{r_0}{r_0-1}\right)^{\epsilon m}
      \le\exp((1-2\xi)Z)
\]
for large $m$, since $m/a=Z$. On the larger disk \eqref{eq:outerG}
bounds the corresponding sum for $j>B_1m$ by
\[
 (r_0+1)\exp(C_2Z)\left(\frac{r_0}{r_0+1}\right)^{B_1m}
 \le\exp(-Z)
\]
after summing the geometric series. Thus \eqref{eq:largeG}
forces some integer $\epsilon m<j\le B_1m$ with
\begin{equation}\label{eq:coeff}
 |c_j|a^j\ge\exp(-C_3m).
\end{equation}
Indeed the intervening terms have sum of modulus at least
$\tfrac12\exp((1-\xi)Z)$. There are $O(m)$ such terms, and
$(a/r_0)^j\ge 3^{-B_1m}$ throughout this range.

Set $V=T/a$ and $g_j(t)=t^j\ee^{-t}/j!$ for $t\ge0$.
For each fixed integer $j\ge0$ the differentiated series converges absolutely and
uniformly on $\re w\ge a/2$. Evaluating at $w=a$ gives
\[
 (-1)^j c_j a^j=\sum_{n\ge1}\frac{f(n)}n
                                     g_j(\log n/V).
\]
Now take $j\ge1$ from \eqref{eq:coeff}. With $t=(\log u)/V$
the derivative of $u^{-1}g_j(t)$ is
$u^{-2}(g_{j-1}(t)-(V+1)g_j(t))/V$. Partial summation gives
\begin{equation}\label{eq:gamma}
 |c_j|a^j\le\int_0^\infty
 \frac{|S_f(\ee^{Vt})|}{\ee^{Vt}}
 \big((V+1)g_j(t)+g_{j-1}(t)\big)\dd t .
\end{equation}
The boundary at infinity vanishes by $|S_f(u)|\le u$ and at
$t=0$ we have $j\ge1$. Both $g_j$ and $g_{j-1}$ integrate to one.
For $i=j,j-1$ and any $z>0$,
\[
 \int_0^{d_1m}g_i(t)\dd t\le\ee^{zd_1m}(1+z)^{-i-1},
 \qquad
 \int_{d_2m}^\infty g_i(t)\dd t\le\ee^{-d_2m/2}2^{i+1}.
\]
Choose $z>1$ so that $\epsilon\log(1+z)\ge C_3+5$, then choose
$0<d_1\le1/z$ and $d_2/2\ge C_3+5+(B_1+1)\log 2$.
Since $\epsilon m<i+1\le B_1m+1$, both tails are at most
$\exp(-(C_3+4)m)$. Even after multiplication by $V+2\le\ee^m+2$,
their contribution to \eqref{eq:gamma} is $o(\ee^{-C_3m})$.
The weight in \eqref{eq:gamma} has integral $V+2$. Hence
\eqref{eq:coeff} gives some $t\in[d_1m,d_2m]$ with
$|S_f(\ee^{Vt})|/\ee^{Vt}\ge\exp(-(C_3+2)m)$.
Taking $x=\ee^{Vt}$ gives $d_1TZ\le y\le d_2TZ$ since $Vm=TZ$,
and gives $\log N\le(C_3+2)m$.

For the reverse estimate note that $y/T\ge d_1Z\to\infty$ and
$f$ vanishes on primes below $\ee^T$. Partial summation of the prime number theorem with the
error used in Lemma~\ref{lem:prime} gives
\[
 \sum_{\ee^T\le p\le x}\frac1p
 =\int_T^y\frac{\dd v}{v}+O(1)=\log(y/T)+O(1).
\]
Indeed the integrated error is $\ll\int_T^\infty
\exp(-c_0\sqrt v)\dd v$. Thus
\[
 \sum_{n\le x}\frac{|f(n)|}{n}
 \le\prod_{\ee^T\le p\le x}(1-1/p)^{-1}\ll y/T .
\]
Using $\log n=\sum_{d\mid n}\Lambda(d)$
and complete multiplicativity, we get
\[
 \sum_{n\le x}|f(n)|\log n
   \le\sum_{\ell\le x}|f(\ell)|\sum_{d\le x/\ell}\Lambda(d)
   \ll xy/T,
\]
where the last step uses Chebyshev's bound. Splitting at $\sqrt x$
now gives $|S_f(x)|/x\ll x^{-1/2}+1/T\ll\ee^{-m}$. This proves
\eqref{eq:sum}.
\end{proof}

\subsection{Matching the inverse radius}\label{sub:match}
\begin{proof}[Proof of Theorem~\ref{thm:sharp-radius}]
We first fix two constants so that the upper bound for the
required radius can be attained at height zero. Fix the constants
$a_{\min},d_1,d_2,C_0$ of Proposition~\ref{prop:extract}.
Choose $J>4/\kappa$ sufficiently large, and set
$C_8=1+d_2(J+1)$, so that for all $a\ge a_{\min}$,
\begin{equation}\label{eq:realtest}
 \tfrac12 Z_q(Ja)>(C_8+3)aZ_q(a).
\end{equation}
This choice is uniform in $q$. Indeed \eqref{eq:scale} bounds
$Z_q(Ja)/(a Z_q(a))$ below by a constant times
$\exp((\kappa J-3)a)/a$, whose minimum for $a\ge a_{\min}$
grows exponentially in $J$.
Fix $\theta>0$ with $\max\{2cC_0,C_8\}\theta<1$.
By \eqref{eq:scale} there is a fixed $K_0$ such that
$a_{\min}Z_q(a_{\min})\le K_0(q+1)$ for every allowed $q$.
Choose $0<\eta<\min\{1/2,\theta/(2K_0)\}$. Let $q$ be the largest
even integer at most $\eta k$ if it meets the large-$q$ threshold
in Lemma~\ref{lem:quad}. Otherwise take $q=1$ for $k>1$ and $q=0$
for $k=1$. In particular $q<k$, $q+1\asymp k$ and $q=\eta k+O(1)$.
Select $a\ge a_{\min}$ by
\begin{equation}\label{eq:target}
 m=aZ_q(a)=\theta L .
\end{equation}
Indeed $a_{\min}Z_q(a_{\min})\le K_0(2+\eta L)<\theta L$ for
large $L$, and $aZ_q(a)$ is continuous, strictly increasing and
unbounded by \eqref{eq:Z}. By \eqref{eq:scale},
\[
 \kappa a+\log a-O(1)\le\log(L/k)
                    \le3a+\log a+O(1),\qquad a\asymp p.
\]
In particular $a\le C_5p$ for a fixed $C_5$.

Put $R=B_2D$ for a sufficiently large fixed $B_2$. We specify
the order of the choices below. We require
$R\ge\max\{R_0,2(Ja+\beta+2)\}$, possible since $a\le C_5p\le C_5D$.
Write $P_0=C_5/(d_1\theta)$, so that \eqref{eq:sum} will give
$L/y\le P_0p/T$. Fix $C_6=2+10CP_0$ and $A>4C_6$ before
choosing $B_2$. Require also
\begin{equation}\label{eq:bchoice}
 B_2\ge 12\cdot 2^{16}P_0,\qquad B_2\ge 2\log A.
\end{equation}
All subsequent lower bounds on $B_2$ depend only on fixed constants,
including the thresholds in the proof of Corollary~\ref{cor:sharp-cancel}.
We have $R=o(T)$ by hypothesis. Take the function of
Lemma~\ref{lem:prime} and the $x$ given by
Proposition~\ref{prop:extract}. By \eqref{eq:sum} and \eqref{eq:target},
\[
 m-O(1)\le\log N\le C_0m,\qquad
 d_1Tm/a\le y\le d_2Tm/a.
\]
Thus $\log H=m^2\ge\log(cN)$ and $c\log(2N)\le cC_0\theta L+O(1)<L$.
Also $y\asymp TL/p$ and $p\le1+\log L$, so $y\ge2L$ eventually.
This proves \eqref{eq:param} independently of $D$.

\smallskip
\noindent\textcolor{Teal}{\textit{Counting in a strip.}}
Put $\delta=AR/T$.
This is at most $1/4$ eventually. When $D\ge L$ we may instead
take $\delta=1/4$. In either case $\delta T\ge2R$ for large $L$.
Write $\Bbox=\Bbox(\delta,H)$. Since $1-\delta\ge3/4$ and
$1+H+\delta<2H$ eventually, $\Bbox\subset\Omega$. The only zeros of
$F$ in $\Bbox$ come from $Q$ by \eqref{eq:realize}. Thus
Lemma~\ref{lem:truncate} implies the stronger bound
\begin{equation}\label{eq:strip}
 \color{Berry}
 \#\{\rho\in\Bbox:F(\rho)=0,\ \re\rho\ge1-R/T\}\le q<k,
\end{equation}
with multiplicity. Every disk of radius $R/T$ about $1+\ii v$
for $|v|\le H$ lies in this region.

\smallskip
\noindent\textcolor{Teal}{\textit{Measuring the actual growth.}}
With $M=\Ract(\delta,H)$, \eqref{eq:far} gives
\begin{equation}\label{eq:Mup}
 M\le \delta T(q+1)\ee^{5R}+O((q+1)\ee^{3R}+1).
\end{equation}
For a lower bound evaluate at $w=-\beta-R/2$, so
$s=1+w/T$ belongs to $\Bbox$ and $\re w\ge-R$.
Equations \eqref{eq:real}, \eqref{eq:scale}, \eqref{eq:near} and
\eqref{eq:realize} give
\[
 M\ge\log|\mathcal F(-\beta-R/2)|\ge \tfrac12 Z_q(R/2)
                                  \gg(q+1)\ee^{\kappa R/2}.
\]
The error is $O(\ee^{R/2}+1)$ and $Z_q(R/2)\ge\ee^R$.
Consequently the real point alone gives
\begin{equation}\label{eq:pointgrowth}
 \log\left(\frac{\log|\mathcal F(-\beta-R/2)|}{L}\right)
 \ge \kappa R/2-\log(L/k)-O(1)\ge 10D+2\log(4A)
\end{equation}
on increasing $B_2$, since $1\le p\le D$ and the implicit
constant is independent of $B_2$. On the other hand, $q+1\ll L$,
so \eqref{eq:Mup} gives $\log(M/L)\le5R+\log(AR)+O(1)$ for
$\delta=AR/T$, and at most $5R+m+O(1)$ for $\delta=1/4$ when
$D\ge L$. Since $\log(AR)\le R$ for $R\ge B_2$ sufficiently
large and $m\le R$ in the fixed-width case, $\log(M/L)\le7R$.
These bounds also hold if $D$ stays bounded.

\smallskip
\noindent\textcolor{Teal}{\textit{Admissibility and the lower bound.}}
Using $L/y\asymp p/T$ and $D\ge p$ in \eqref{eq:boxcount} gives
\[
 R_M(L,k)\asymp \frac pT\left(1+\frac Dp\right)
               \asymp\frac{D}{T}=\frac{R}{B_2 T}.
\]
In fact $\log(2+M/L)\le8R$ and $L/y\le P_0p/T$ give
$R_M(L,k)\le C_6R/T$. By the choice of $A$, both widths give
$R_M(L,k)\le\delta/4$ for large $L$. At fixed width the ratio
tends to zero.
Taking $\gamma=1/(2C_6)$ in \eqref{eq:strip} proves the strict
inequality in \eqref{eq:lb}.

\smallskip
\noindent\textcolor{Teal}{\textit{The upper bound at height zero.}}
It remains to show that the larger disk centered at $1$ contains
at least $2k$ zeros. Put
\[
 s_*=1-\frac{\beta+Ja}{T}=1+\frac1y-b_*,
 \qquad b_*=\frac1y+\frac{\beta+Ja}{T}.
\]
Since $a\ge\beta$ and $y\le d_2TZ_q(a)$,
\[
 b_*y\le1+d_2(J+1)m\le C_8m\le L .
\]
The point $T(s_*-1)=-\beta-Ja$ is in the half-plane of
\eqref{eq:near}. At this point \eqref{eq:real}, \eqref{eq:near}
and \eqref{eq:realize} give
\[
 \log|F(s_*)|\ge\tfrac12 Z_q(Ja)
     >(C_8+3)m>\log(4y)+b_*y/2.
\]
For the first inequality use $Z_q(Ja)\ge\ee^{2Ja}$ to absorb
$O(\ee^{Ja}+1)$, increasing $J$ at the outset if necessary.
The second is \eqref{eq:realtest}, and the last uses
$\log(4y)\le2m$ for large $m$.
We have thus verified \eqref{eq:point} with $\phi=0$.
To distinguish the parameters of Proposition~\ref{prop:local}
from $m,a$ in \eqref{eq:units}, put
\[
 m'=\left\lceil8\big(p+\log(2+M/L)\big)\right\rceil,\qquad
 a'=\frac{64m'L}{py}.
\]
Here $m'\ge8p$ and $M/L\le\exp(m'/8)\le2^{m'}/6$. Rounding
up gives $m'\le9(p+\log(2+M/L))$, whence
\[
 a'\le\frac{576}{C}R_M(L,k),\qquad
 a'\le a_0,\qquad 17a'\le R_M(L,k)\le\delta
\]
by the choice of $C$ in Section~\ref{sub:inverse-proof}.
Since $|s_*-1|\le L/y<a'$, the closed disk of radius $16a'$
about $s_*$ lies in $\Bbox$. In fact
$M/L\le\exp(m'/8)\le 2^{\lceil m'/2\rceil}/6$ since $m'\ge14$.
Thus the stronger circle bound of Proposition~\ref{prop:local}
holds. We obtain both $n_F(0,R_M(L,k))\ge2k$ and \eqref{eq:twomass}
with $\phi=0$ and $r=R_M(L,k)$.
\end{proof}

\subsection{The smallest admissible parameter}\label{sub:endpoint}
Set
\[
 L_*=\max\{k,c\log(2N)\}.
\]
Then $L_*\asymp L$ by \eqref{eq:param} and
$1+\log(L_*/k)\asymp1+\log(L/k)$, since the difference is bounded
and both are at least one. The radii at $L_*$ and $L$ therefore
have the same order. The monotonicity proved after
Theorem~\ref{thm:box} gives $R_M(L_*,k)\le R_M(L,k)$, so the
smaller parameter is admissible.
Even the refinement $M_+=\max\{M-\log y,0\}$ makes no difference
to the order, since $\log y=\theta L+O(\log L)\le M/2$ by
\eqref{eq:pointgrowth}.

One can prescribe the exact ratio at the endpoint. Fix
$0<\alpha\le1$ and start the construction with
$k=\alpha c\theta L/4$, $D=L$ and $\delta=1/4$. Afterwards put
\[
 L'=c\log(2N),\qquad k'=\alpha L'.
\]
By \eqref{eq:sum}, $c\theta L/2\le L'\le L$ for large $L$, so
$k'\ge k>q$. Now $L'$ is the smallest permitted parameter for $k'$.
Since $y\asymp_\alpha TL$ and $\log(M/L)\asymp L$,
\[
 R_M(L',k')\asymp_\alpha R_M(L,k')\asymp_\alpha L/T=o(\delta).
\]
The strip bound \eqref{eq:strip} gives $\ddist_{k'}\ge R/T$
at the new target, while Theorem~\ref{thm:box} at $L',k'$ gives
$\ddist_{k'}\le R_M(L',k')$ at some permitted height. This proves
\eqref{eq:endpoint}, namely
\[
 \color{Berry}
 \ddist_{k'}\asymp_\alpha
       \frac{L'}{y}\log(2+M/L')\qquad(k'=\alpha L').
\]
The same order is attained at height zero. Indeed, keep the
original $L$ and $s_*$, so that $b_*y\le L$ still holds. In the
last step of the preceding proof replace $k$ by $k'$ in $p,m',a'$.
Since $k'\le L$ and $R_M(L,k')\le\delta$, the same circle estimate
gives $n_F(0,R_M(L,k'))\ge k'$ for the same $f$.

\subsection{The cancellation exponent and the zero count}
\begin{proof}[Proof of Corollary~\ref{cor:sharp-cancel}]
Return to the original $k,L,D$ of Theorem~\ref{thm:sharp-radius}.
Take $\delta_0=R/T$, with $R=B_2D$ as in its proof, and use
\eqref{eq:narrow}. Since $\delta T\ge2R$, we have
$0<\delta_0<\delta$. Every disk of radius $\delta_0$ about
$1+\ii v$, $|v|\le H$, lies in the region counted in \eqref{eq:strip}.
For the growth on $\Bbox(\delta_0,H)$ note that $\beta+R/2<R$.
Thus \eqref{eq:pointgrowth} and $M_0\le M$ imply
\[
 10D\le\log(M_0/L)\le7R,\qquad
 \Delta_0\asymp DL/p\gg L .
\]
Since $\log(\Delta_0/L)=O(1+\log D)$, we have
$\log(2+M_0/\Delta_0)\asymp D$. For large $D$ this follows
by subtraction, and on a bounded interval of $D$ the lower
bound $\log 2$ suffices. Hence $U_*\asymp L/p$. Consequently
\[
 \log(2+U_*/k)=\log(2+\ee^{p-1}/p)+O(1)\asymp p .
\]
Indeed the left side is bounded above and below by positive constants
for bounded $p$, and equals $p-\log p+O(1)$ for large $p$.
Thus $U_*\log(2+U_*/k)\asymp L$ and $\Delta_0\gg L$, giving
$E_k^*\asymp L$. This proves \eqref{eq:sharp-exponent} since
$\log N\asymp L$ and $\log H=\theta^2L^2$.
In particular $\Delta_0/E_k^*\asymp D/p$, so that if $D/p\to\infty$
then $E_k^*=U_*\log(2+U_*/k)$ eventually.

We next count zeros in the single disk centered at $1$. We claim
\begin{equation}\label{eq:many-central}
 \color{Berry}
 q-O(q/R+1)\le n_F(0,R/T)\le q.
\end{equation}
Only the lower bound for $q>0$ needs proof. Let
$z_j=-\beta+\ii v_j$ be the zeros of $P$, and put
$\log^- t=\max\{0,-\log t\}$ for $t>0$, with $\log^-0=+\infty$.
There is an $h\in[R/2,R/2+1]$ such that
\[
 \sum_{j=1}^q\log^-\!\big|h-|z_j|\big|\le 2q ,
\]
by integration in $h$, since $\int_{\mathbb R}\log^-|t|\dd t=2$.
On $|w|=h$ the reverse triangle inequality gives
$|w-z_j|\ge\big|h-|z_j|\big|$. Since $E(z)/z$ extends without
zeros on $|z|\le1$, we have $|E(z)|\gg|z|$ there. For
$|w-z_j|\ge1$ use \eqref{eq:Ebound}, noting that
$\re(w-z_j)\ge-R$. From \eqref{eq:model}, uniformly on the circle,
\begin{align*}
 \log|P(w)|&\ge-\ee^{3R}-q(2\ee^R+C_9)
                  -\sum_{j=1}^q\log^-\!\big|h-|z_j|\big|\\
 &\ge-\ee^{3R}-q(2\ee^R+C_9+2)>-W_R/2
\end{align*}
for an absolute $C_9$ and all large $R$, independently of $q$.
By \eqref{eq:near} and Rouch\'e's theorem, $Q$ has as many zeros
as $P$ in $|w|<h$. Since $h<R$, these zeros give zeros of $F$
in $|s-1|<R/T$ with the same multiplicities by \eqref{eq:realize}.
Every $|v_j|\le R/3$ gives $|z_j|<R/2\le h$ for large $R$.
By \eqref{eq:node-tail} at most $O(q/R+1)$ nodes fail this test.
This proves \eqref{eq:many-central}.

Since $q=\eta k+O(1)$ and $R=B_2D$, the count is
$\eta k+O(k/D+1)$, hence asymptotic to $\eta k$ if both $k$ and
$D$ tend to infinity. For uniformity, \eqref{eq:many-central}
gives at least $q/2$ zeros once $q$ and $R$ exceed fixed
thresholds. For the finitely many smaller positive $q$ we
choose $B_2$ large enough that all nodes satisfy $|v_j|\le B_2/3$.
The count then equals $q$. This includes $q=1$, with $v_1=0$.
Since $q\asymp k$ for $k>1$, the claimed comparison follows.
For $k=1$ the strip contains no zeros.

Finally choose $c_7>0$ so that $E_k^*\ge c_7L$ uniformly.
For any fixed $B\ge1$ put $\varepsilon_0=\min\{1,c_7/B\}$.
Then $1\le k\le\varepsilon_0L$ implies $E_k^*\ge Bk$.
Taking $B$ from Theorem~\ref{thm:cancel}, we see that in this
range all its hypotheses hold on the smaller rectangle.
For any fixed $b_1>0$ and any proposed exponent $E'_k$ with
$E'_k/E_k^*\to\infty$ along these restricted examples,
\[
 H^{-1}+\exp(-b_1E'_k)=o(1/N)
\]
by \eqref{eq:sharp-exponent}, contradicting such a bound for
$|S_f(x)|/x=1/N$.
\end{proof}

For instance, take $D=L$ and $k=L/\log L$. Then $E_k^*/k\asymp\log L$
and the central disk contains $\sim\eta k$ zeros. Evaluating the
zero-free exponent on this same rectangle gives
\[
 \frac{E_1^*}{E_k^*}
 =\frac{\min\{\Delta_0,U_*\log(2+U_*)\}}{E_k^*}
 \asymp\frac{\log L}{1+\log\log L}\longrightarrow\infty .
\]
Thus replacing $E_k$ by $E_1$ under the hypothesis of fewer than
$k$ zeros would fail even when $E_k/k\to\infty$.

\subsection{Sharpness for two concentric disks}\label{sub:sharp-two}
We retain the construction of Theorem~\ref{thm:sharp-radius} and
put $r_*=R_M(L,k)$ and $\delta_0=R/T$. Thus $r_*\le\delta/4$.
Here we relate the growth, the number of zeros and the weighted
count on the same examples.

\begin{proposition}\label{prop:two-sharp}
With $\sigma=py/(12800L)$, set
\[
 K_*=\Wcount_\sigma(0,r_*;r_*),\qquad
 K^+=\sup_{|v|\le H} n_F(v,\delta/2).
\]
Uniformly in the range of Theorem~\ref{thm:sharp-radius},
\begin{align}
 &k\exp(10D)\le K_*\le K^+\ll M,\qquad
   \log(K_*/L)\asymp\log(K^+/L)\asymp D,\label{eq:big-mass}\\
 &\log\bigl(\avlog(0,r)/L\bigr)\asymp D
                          \qquad(\delta_0\le r\le\delta).
                          \label{eq:area-sharp}
\end{align}
In particular the infimum $\ddist_k$ over all permitted centers
satisfies
\begin{equation}\label{eq:radius-K}
 \color{Berry}
 \ddist_k\asymp R_{K_*}(L,k)\asymp R_{K^+}(L,k)\asymp R_M(L,k).
\end{equation}
\end{proposition}

\begin{proof}
Use \eqref{eq:twomass} at height zero as proved at the end of
Section~\ref{sub:match}. Take $h=\lceil10D\rceil$. By
\eqref{eq:bchoice}, $p\le D$ and $L/y\le P_0p/T$,
\[
 2^{16}(L/y)(1+h/p)\le 12\cdot 2^{16}P_0D/T\le \delta_0 .
\]
Thus the inner count is at most $q<k$ by \eqref{eq:strip}.
It follows that $K_*\ge(2k-q)\ee^h>k\exp(10D)$, while
$K_*\le K^+$ by inclusion. In particular $r_*>\delta_0$.

To bound $K^+$ fix $|v|\le H$ and apply Jensen's formula at
$w=1+\delta/8+\ii v$. The closed disk of radius $3\delta/4$
about $w$ lies in $\Bbox(\delta,H)$ and the zeros counted by
$n_F(v,\delta/2)$ lie within $5\delta/8$ of $w$.
By \eqref{eq:class}, $|F(w)|\ge1/\zeta(1+\delta/8)$.
Hence
\[
 n_F(v,\delta/2)\log(6/5)\le M+\log(1+8/\delta)\ll M.
\]
The last step uses $\delta\ge R/T$, $\log T=\theta L$ and
\eqref{eq:pointgrowth}. Since $\log(L/k)=p-1\le D$ this proves
\eqref{eq:big-mass}.

For \eqref{eq:area-sharp} take the point
$z=1-(\beta+R/2)/T$. The disk of radius $\delta_0/4$ about $z$
lies in the left half of $|s-1|<\delta_0$ for $R>4\beta$.
The submean inequality and \eqref{eq:pointgrowth} imply
\[
 \avlog(0,r)\ge
 \left(\frac{\delta_0}{4r}\right)^2(\log|F(z)|-\log y)
 \ge \frac{L}{2}\left(\frac{A\delta_0}{r}\right)^2\exp(10D).
\]
Here $\log y=\theta L+O(\log L)$. If $\delta=A\delta_0$ the
last ratio is at least one. In the fixed-width case $D\ge L$
we have $\log(r/\delta_0)\le\log T=\theta L\le D$.
Together with $\avlog(0,r)\le M$ this proves \eqref{eq:area-sharp}.
Now \eqref{eq:radius-K} follows from \eqref{eq:big-mass},
\eqref{eq:boxcount} and \eqref{eq:lb}.
\end{proof}

For $D/p\to\infty$, \eqref{eq:radius-K} shows that the factor
$\log(2+K/L)/p$ in the inner radius of \eqref{eq:twomin} has the
correct order. In fact, the obstruction persists if the height is
chosen afresh. The outer radius $r_*$ satisfies
$R_{\avlog(v,r_*)}(L,k)\le r_*$ at every $|v|\le H$. At each such
height and for $h=\lceil10D\rceil$ we have
\[
 \Wcount_\sigma(v,u_h;r_*)\le n_F(v,\delta_0)\le q<k,
 \qquad
 \Wcount_\sigma(v,r_*;r_*)\le K^+\le k\exp(O(D)).
\]
Here $u_h\le\delta_0$ as above and $L/k=\ee^{p-1}\le\ee^D$.
In particular, along $D=L\to\infty$ no choice of height can
replace the lower bound $k\ee^h$ in the alternative following
\eqref{eq:twomin} by $k\exp(g(h))$ with $g(h)/h\to\infty$.

\begin{corollary}\label{cor:two-sharp}
Take $D=L$ and $\delta=1/4$ in the same examples. For the two
radii $u=\delta_0$ and $r=\delta/2$ we have \eqref{eq:counts2}
with $X=M$ and $K=K^+$, and
\begin{equation}\label{eq:two-obstruction}
 \color{Berry}
 \Escale_k(M,r)/L\longrightarrow\infty,\qquad
 \Escale_k(K^+,u)\asymp L\asymp\log N.
\end{equation}
Thus the inner term of \eqref{eq:two-exp} has the correct order
when $1\le k\le\varepsilon_1 L$ for sufficiently small fixed
$\varepsilon_1>0$, even with the actual outer zero count.
For the weighted test, let $E/L\to\infty$ with
$E\le\Escale_k(M,r)$. Put
$\sigma_E=(y/E)\log(2+E/k)$ and $K_E(v)=\Wcount_{\sigma_E}(v,r;r)$.
For these same radii and $k$,
\begin{equation}\label{eq:weighted-obstruction}
 \inf_{|v|\le H}\Escale_k(K_E(v),u)\asymp L .
\end{equation}
\end{corollary}

\begin{proof}
Here $ry\asymp TL/p$ and $\log(2+M/(ry))\ll L$,
so $\Escale_k(M,r)\gg T/p\gg L^2$. On the other hand,
$uy\asymp L^2/p$ and $\log(K^+/L)\asymp L$. Hence
$uy/\log(2+K^+/(uy))\asymp L/p$, and
$\log(2+L/(pk))\asymp p$. This proves \eqref{eq:two-obstruction}.
Choose $\varepsilon_1$ so that the minimum is at least $Bk$.
Since $\log H=\theta^2L^2$ and $\log N\asymp L$, replacing the
inner exponent by any quantity of larger order on this family
would contradict \eqref{eq:two-exp}.

For the weighted assertion, let $\sigma=py/(12800L)$ as in
Proposition~\ref{prop:two-sharp}. Since $L/k\ge1$,
\[
 \frac{\sigma_E}{\sigma}
 =\frac{12800\log(2+E/k)}{(E/L)p}
 \le\frac{12800\bigl(p+\log(2+E/L)\bigr)}{(E/L)p}=o(1).
\]
Thus $\sigma_E\le\sigma$ eventually, and $\sigma_E/r\le\sigma/r_*$
since $r\ge r_*$. Each zero contributing to $K_*$ therefore
has at least as much weight in $K_E(0)$.
Consequently $K_*\le K_E(0)$ and $K_E(v)\le K^+$ for all $|v|\le H$.
By monotonicity,
\[
 \Escale_k(K^+,u)\le\inf_{|v|\le H}\Escale_k(K_E(v),u)
 \le\Escale_k(K_*,u).
\]
The outer terms are both $\asymp L$ by \eqref{eq:big-mass} and
the calculation above. This proves \eqref{eq:weighted-obstruction}.
In particular, $\Wcount_{\sigma_E}(v,u;r)\le q<k$ and
$\Escale_k(\avlog(v,r),r)\ge E$ hold at every height,
and $E\ge Bk$ eventually. The remaining condition on the inner
exponent in \eqref{eq:two-test} fails already at height zero.
Omitting it would give $1/N\ll H^{-1}+\ee^{-bE}=o(1/N)$.
\end{proof}

\subsection{Several target counts for the same function}
The construction in Theorem~\ref{thm:sharp-radius} is made for an
initial value of $k$. It also tests a range of other targets without
any change to the function or the length.

\begin{corollary}\label{cor:simul}
Use the construction in Section~\ref{sub:match} with $D=L$,
$\delta=1/4$ and $T=\ee^{\theta L}$. Let $q$ be the number of
model zeros chosen there for the initial target $k$.
For every fixed $0<\varepsilon<1$ the same $f,x,H$ satisfy
\begin{equation}\label{eq:simul}
 \color{Berry}
 \ddist_j\asymp_\varepsilon R_M(L,j)\asymp_\varepsilon L/T,\qquad
 E_j^*\asymp_\varepsilon L
\end{equation}
simultaneously for all real $1\le j\le L$ with $j>q$ and
$p_j=1+\log(L/j)\ge\varepsilon p$. Here $E_j^*$ uses the same
smaller width $\delta_0$ as in Corollary~\ref{cor:sharp-cancel}.
In particular, starting with $k=1$ tests all $1\le j\le L^{1-\varepsilon}$.
\end{corollary}

\begin{proof}
Since $q+1\asymp k$ and $q+1\le2j$, we have $p_j\le p+O(1)$.
Hence $p_j\asymp_\varepsilon p$ and \eqref{eq:scal} gives
$R_M(L,j)\asymp_\varepsilon L/T=o(\delta)$.
The strip \eqref{eq:strip} contains at most $q<j$ zeros, while
Theorem~\ref{thm:box} supplies a single height for all upper
bounds. This proves the first comparison. For the second,
$U_*\asymp L/p\asymp_\varepsilon L/p_j$ and
$\log(2+U_*/j)\asymp_\varepsilon p_j$. Now use
$\Delta_0\gg L$. When $k=1$ we have $q=0$ and $p=1+\log L$.
Then $p_j\ge\varepsilon p$ is equivalent to
$j\le\ee^{1-\varepsilon}L^{1-\varepsilon}$. This includes all
$1\le j\le L^{1-\varepsilon}$, and throughout the full range
$E_j^*/j\gg_\varepsilon L^\varepsilon$.
\end{proof}

\subsection{The ordinate weight at a prescribed count}\label{sub:ord}

The lattice in Proposition~\ref{prop:weight} tests the ordinate
weight when $k$ is large. For small $k$ a height can be chosen
very close to a lattice point. We now construct examples with
few zeros in a central range of ordinates and with small growth
on much smaller disks outside this range.

For $\tau>0$ write
\begin{equation}\label{eq:ord-count}
 V_\tau(v,r)=\sum_{|\rho-z_v|<r}
               \exp\left(-\tau\frac{(\im\rho-v)^2}{r}\right).
\end{equation}
Omitting the horizontal decay makes this an upper bound for the
corresponding count in \eqref{eq:W}.

\begin{theorem}\label{thm:ord}
Fix $c,C\ge2$, $b>0$ and $B\ge1$. Let $L\to\infty$ and prescribe
any real $1\le k=k(L)\le L$ and any $G=G(L)\to\infty$. Put
\[
 E=BL,\qquad p=1+\log(L/k),\qquad
 \sigma_1=\frac{py}{12800L},\qquad
 \sigma_2=\frac yE\log(2+E/k).
\]
For all sufficiently large $L$ there are real completely
multiplicative functions $f$, $|f|\le1$, and $x,\delta,H$ with
$F$ holomorphic as in \eqref{eq:box} and $S_f(x)\ne0$ such that,
for $N=x/|S_f(x)|$,
\begin{equation}\label{eq:ord-size}
 H\ge cN,\qquad c\log(2N)\le L\le y/2,\qquad
 H^{-1}+\ee^{-bE}=o(1/N).
\end{equation}
For every $|v|\le H$ there is a radius $0<r_v\le\delta$
such that, with $X_v=\avlog(v,r_v)$,
\begin{align}
 & R_{X_v}(L,k)\le r_v,\qquad
    \min\{\Escale_k(X_v,r_v),\Escale_k(k,r_v)\}\ge E,
       \label{eq:ord-adm}\\
 &\color{Berry}
    \max_{i=1,2} V_{G\sigma_i}(v,r_v)<k .
       \label{eq:ord-fail}
\end{align}
The radii can be chosen from a set of at most two values.
\end{theorem}

Thus multiplying the ordinate term in \eqref{eq:W} by $G$ defeats
the conclusion $K\ge2k$ in Theorem~\ref{thm:two} at the prescribed
$L,k$. At each candidate height there is an admissible radius
where the conclusion fails. In Theorem~\ref{thm:two-cancel} take
$u=r=r_v$. The modified $K$ is smaller than $k$, so
\eqref{eq:ord-adm} implies the two exponent conditions by
monotonicity. This contradicts the proposed conclusion by
\eqref{eq:ord-size}. Taking $L=E/B$ covers every prescribed
$1\le k\le E/B$. Both obstructions hold even with the horizontal
decay omitted.

The examples depend on the prescribed count. The radius may
depend on the height. Proposition~\ref{prop:ord-fixed} below
shows why this distinction matters when $k=o(L)$.

For large $p$ the construction has three steps. We compose the
model from Section~\ref{sec:models} with a rational map of degree
two. This confines the singularities to two points away from
the real axis and gives at most two preimages per model zero.
We approximate the composition on a region containing both a
central strip and a right half-plane. Finally we realize the
approximation by primes. The central strip bounds the number
of zeros with small ordinate, while the half-plane gives small
growth on disks at the other heights.

\smallskip
\noindent\textcolor{Teal}{\textit{A numerical reduction.}}
For $X\ge0$ and $d=ry/L$ the sufficient condition
\begin{equation}\label{eq:ord-suff}
 d\ge D_0\left(1+\frac{\log(3+X/L)}p\right)
\end{equation}
implies \eqref{eq:ord-adm} with $X,r$ in place of $X_v,r_v$,
for a large enough $D_0=D_0(C,B)$. Indeed it gives the radius
bound directly. For $X'=X$ or $k$,
\[
 U'=\frac{ry}{\log(2+X'/(ry))}\ge D_0 L/p,\qquad
 \log(2+U'/k)\ge\log(2+\ee^{p-1}/p)\gg p.
\]
The last inequality follows by continuity on bounded intervals
and the asymptotic as $p\to\infty$. Now use $ry\ge D_0L$.

\smallskip
\noindent\textcolor{Teal}{\textit{Bounded $p$.}}
For any fixed $p_0$ we can handle $p\le p_0$ with the lattice
example. Use $Y=(L/c')^3$ with $c'>\max\{c,1/(bB)\}$ in
Theorem~\ref{thm:family}, and restrict the width to $r_v=\delta
=A'\lambda$ for a sufficiently large fixed $A'$. As in
Proposition~\ref{prop:moderate}, $X_v\ll A'L/c'$ and
$d=A'/(2c')$, so \eqref{eq:ord-suff} holds. Also
$\log N\sim L/(2c')$ and $\log H=3L/(5c')$, giving
\eqref{eq:ord-size}. Since $\sigma_i\lambda\gg_{c',B}1$, the
ordinate estimate in Proposition~\ref{prop:weight} gives
$V_{G\sigma_i}(v,r_v)\ll_{A',c',B}\log L+L/\sqrt G=o(k)$
uniformly in this range. We choose $p_0$ at the end.

\subsection{A rational change of variable}\label{sub:ord-map}

We use the model $P$ in \eqref{eq:model}. In this proof $D$ is
a new scale, taken sufficiently large. Set
\begin{equation}\label{eq:ord-map}
 \begin{gathered}
 \Phi(z)=\frac{5/4}{(1+z)^2+1/4},\qquad s_D=5D/8,\\
 W(w)=s_D(1-\Phi(w/D)),\qquad P_D(w)=\frac{P(W(w))}{P(s_D)}.
 \end{gathered}
\end{equation}
The rational map $W$ has just two poles, at $-D\pm\ii D/2$.
We only use holomorphy of the composition $P_D$ away from these
points. For real $x,t$, putting
$X=1+x$ gives
\begin{equation}\label{eq:mod-phi}
 |(1+x+\ii t)^2+1/4|^2
 =(X^2+1/4)^2+2(X^2-1/4)t^2+t^4.
\end{equation}
Thus $\re W(w)\ge W(\re w)$ for $\re w\ge-D/4$.
Direct differentiation gives $W(0)=0$, $W'(0)=1$ and
$1\le W'(x)\le2$ on $[-D/4,0]$.

\begin{lemma}\label{lem:ord-kernel}
For the absolute $\beta$ in \eqref{eq:model} sufficiently large,
$P_D(w)=\exp(\Lapl\nu(w))$ on $\re w\ge0$ for a real density
$\nu$ on $[0,\infty)$ with
$|\nu(u)|\le\ee^{-u}/200$, uniformly in $q,D$.
\end{lemma}

\begin{proof}
For $t\ge1$ put $H_t(w)=\exp(-tW(w))-\exp(-ts_D)$.
We first show, for $|x|\le D/8$, that
\begin{equation}\label{eq:ord-L1}
 \int_{\mathbb R}|H_t(x+\ii v)|\dd v
       \ll \ee^{-tW(x)}\sqrt{D/t}.
\end{equation}
For $|v|\le D$, \eqref{eq:mod-phi} implies
$\Phi(x/D)-|\Phi((x+\ii v)/D)|\gg(v/D)^2$.
Integrating the resulting Gaussian and the constant
$\ee^{-ts_D}$ gives the required bound on this interval.
For $|v|\ge D$ the difference is $\gg1$ and
$|\Phi((x+\ii v)/D)|\ll(D/v)^2$. Factoring out $\ee^{-ts_D}$
and using $|\ee^z-1|\le |z|\ee^{|z|}$ bounds the remaining
integral by $\ll\ee^{-tW(x)}tD^2\exp(-c_1tD)$ for some $c_1>0$.
This proves \eqref{eq:ord-L1}.

For $u\ge0$ define the real kernel
\[
 h_t(u)=\frac1{2\pi}\int_{\mathbb R}
       H_t(x+\ii v)\ee^{(x+\ii v)u}\dd v .
\]
For fixed $D,t$, $H_t(w)=O_{D,t}(|w|^{-2})$ at infinity.
Cauchy's theorem makes the integral independent of $|x|\le D/8$.
Taking $x=-1$ and interchanging the absolutely convergent
integrals gives, for $\re w\ge0$,
\[
 \Lapl h_t(w)=\frac{1}{2\pi\ii}\int_{-1-\ii\infty}^{-1+\ii\infty}
                       \frac{H_t(z)}{w-z}\dd z=H_t(w).
\]
The contour closes clockwise to the right and the residue is
$-H_t(w)$. To estimate the kernel take
$x=-1-\operatorname{sgn}(u-t)\sqrt{D/t}$, which is allowed for
large $D$. Since $W(x)=x+O(x^2/D)$, \eqref{eq:ord-L1} yields
\[
 \ee^u|h_t(u)|\ll \sqrt{D/t}\,\ee^{2t}
             \exp\big(-\sqrt{D/t}\,|u-t|\big).
\]
Indeed $tx^2/D\ll1+t/D$. For fixed $u\ge0$ the substitution
$z=(u-t)\sqrt{D/t}$ has $-\dd z/\dd t=(1+u/t)\sqrt{D/t}/2$.
Consequently
\[
 \int_1^\infty\sqrt{D/t}\exp\big(-\sqrt{D/t}\,|u-t|\big)\dd t\le4.
\]
By \eqref{eq:osc} and \eqref{eq:lambda},
$\sup_{t\ge1}\ee^{2t}|\lambda(t)|$ can be made arbitrarily
small, uniformly in $q$, by the initial choice of $\beta$.
Hence $\nu(u)=\int_1^\infty\lambda(t)h_t(u)\dd t$ satisfies
the asserted bound even with absolute values inside the integral.
Fubini's theorem and \eqref{eq:lambda} now give
$\Lapl\nu(w)=\Lapl\lambda(W(w))-\Lapl\lambda(s_D)$, as required.
\end{proof}

\subsection{Approximation away from the two poles}\label{sub:ord-approx}

Fix $R\ge10$ and use the coordinate $z=w/D$. Define
\[
 \mathcal K_R=\{\re z\ge-1/4\}\ \cup\
       \{\re z\ge-R-1,\ |\im z|\le1/4\}\ \cup\ \{\infty\}.
\]
We need accurate approximation on $\mathcal K_R$ and an upper
bound throughout the larger half-plane $\re z\ge-2R$. It is
important that the coefficient of $D$ in the exponential below
be independent of $R$.

\begin{lemma}\label{lem:ord-approx}
There is an absolute $C_*>0$ such that, with
$J=\lceil(q+1)\exp(C_*D)\rceil$ and $D$ sufficiently large in
terms of $R$, there is a rational function $Q$ with real
coefficients and no poles in $\re w\ge-2RD$ satisfying
\begin{align}
 |Q(Dz)-P_D(Dz)|&\le \ee^{-J}(1+|z|)^{-2}
                          &&(z\in\mathcal K_R\setminus\{\infty\}),
                                      \label{eq:ord-close}\\
 \log^+|Q(Dz)|&\ll_R J &&(\re z\ge-2R).
                                      \label{eq:ord-global}
\end{align}
It has at most $2q$ zeros, counted with multiplicity, in
\begin{equation}\label{eq:ord-strip}
 -RD\le\re w\le0,\qquad |\im w|\le D/5.
\end{equation}
Moreover $Q(w)=\exp(\Lapl\mu(w))$ on $\re w\ge0$, with
$\mu$ real and $|\mu(u)|\le\ee^{-u}/100$ for $u\ge0$.
\end{lemma}

\begin{proof}
\noindent\textcolor{Teal}{\textit{Approximation.}}
Write $b_\pm=-1\pm\ii/2$ and let $\Gamma$ consist of the two
circles of radius $1/32$ about $b_\pm$.
On $\mathcal K_R$ and on $\Gamma$ we have $|W(Dz)|\ll D$ with
an absolute constant. Thus by \eqref{eq:Ebound} and \eqref{eq:model},
\begin{equation}\label{eq:ord-modelsize}
 \log^+ |P_D(Dz)|\ll(q+1)\exp(C_3D)
\end{equation}
with $C_3$ absolute, using $|P(s_D)|\asymp1$ by \eqref{eq:lambda}.
The function
$U(z)=(z+3R)^2(P_D(Dz)-1)$ is holomorphic off $b_\pm$ on the
Riemann sphere, including at infinity since $\Phi(z)=O(z^{-2})$.
In the exterior of $\Gamma$, $U(z)-U(\infty)$ is the sum of
the Cauchy integrals of $U(\xi)/(z-\xi)$ around the two positively
oriented circles, with factor $1/(2\pi\ii)$.

For each $b=b_\pm$ there is a rational function $g_b$ with
only possible pole at $-3R$, vanishing at infinity, such that
\[
 \sup_{\mathcal K_R}|1-(z-b)g_b(z)|\le1/8.
\]
Indeed the map $s=1/(z+3R)$ sends $\mathcal K_R$ to a compact
set with connected complement. The regions above and below the
central strip are joined to the left of $-R-1$, even after the
point $-3R$ is removed. On this compact set approximate
$1/(1-(3R+b)s)$ uniformly by a polynomial $P_b(s)$ and put
$g_b(z)=sP_b(s)$. To see the approximation directly, the points
$\alpha$ of the complement for which $(s-\alpha)^{-1}$ is in
the uniform closure of the polynomials form a relatively closed
set. It contains all large $\alpha$ and is open by the geometric
series and closure under products. This proves the assertion by
connectedness.

For $\xi$ on the circle about $b$, put
$B_\xi(z)=1-(z-\xi)g_b(z)$. Since $|z-b|\ge1/4$ on $\mathcal K_R$,
we have $|g_b|\le9/2$ and $|B_\xi|\le1/2$ there.
Replace $(z-\xi)^{-1}$ in the two integrals by
\[
 g_b(z)\sum_{\ell=0}^{n-1}B_\xi(z)^\ell
       =\frac{1-B_\xi(z)^n}{z-\xi}.
\]
The kernel error on $\mathcal K_R$ is $O(2^{-n})$, so the error
in $U$ is $O(2^{-n}\max_\Gamma |U|)$. The replacement is bounded
by $\exp(O_R(n))$ on $\re z\ge-2R$ since $g_b$ and $zg_b$ are
bounded there. Take $n=4J$ and $C_*>C_3+1$.
Both $\max_\Gamma|U|$ and $|U(\infty)|$ are at most $\exp(o(J))$
for fixed $R$, uniformly in $q$, by \eqref{eq:ord-modelsize}
and the maximum modulus principle in the exterior.
With $U_n$ the resulting approximation to $U$, set
$Q(Dz)=1+U_n(z)/(z+3R)^2$, choosing the two polynomials
conjugately. This gives \eqref{eq:ord-close} and
\eqref{eq:ord-global}, since $|z+3R|\gg_R1+|z|$ on $\mathcal K_R$.

\smallskip
\noindent\textcolor{Teal}{\textit{Counting the preimages.}}
The zeros of $P$ are $a_j=-\beta+\ii v_j$ for $1\le j\le q$.
For each $j$ write
\[
 W(Dz)-a_j=(s_D-a_j)
 \frac{(z-\alpha_{j,1})(z-\alpha_{j,2})}{(1+z)^2+1/4}.
\]
Both roots have modulus less than $3$, since $|s_D/(s_D-a_j)|\le1$.
Consider the rectangles
\[
 \mathcal R_t=\{-R-1/2<\re z<4,\ |\im z|<t\},
       \qquad 1/5<t<1/4 .
\]
The vertical sides stay at least one unit from all roots.
On the horizontal sides the distances are at least
$\big|t-|\im\alpha_{j,\ell}|\big|$. Since
$\int_{\mathbb R}\log^-|u|\dd u=2$, averaging in $t$ gives a
common rectangle on whose boundary
\[
 \sum_{j=1}^q\log^-|W(Dz)-a_j|\ll_R q.
\]
Here we used the factorization, $|s_D-a_j|\ge1$ and the
$O_R(1)$ bound for the denominator. By \eqref{eq:Ebound} for
arguments of modulus at least one and $|E(\xi)|\gg|\xi|$ for
$|\xi|\le1$, we get on this boundary
\[
 \log|P_D(Dz)|\ge -O_R((q+1)\exp(C_4D))
\]
with $C_4$ absolute since $|W(Dz)|\ll D$ there. Fix
$C_*>\max\{C_3,C_4\}+1$ throughout. This lower bound exceeds
$-J/2$ for large $D$. Rouch\'e's theorem and
\eqref{eq:ord-close} give the same number of zeros for
$Q(Dz)$ and $P_D(Dz)$ in $\mathcal R_t$. There are at most
$2q$ by the factorization. This also covers $q=0$ and proves
the assertion on \eqref{eq:ord-strip}.

\smallskip
\noindent\textcolor{Teal}{\textit{The logarithm on the right.}}
For $\re w\ge-1$ we have $\re W(w)\ge W(-1)\ge-2$.
By \eqref{eq:osc} and \eqref{eq:lambda}, with $\beta>2$ fixed,
\[
 \int_1^\infty\ee^{2t}|\lambda(t)|\dd t
 \ll \int_1^\infty(1+t)\ee^{-(\beta-2)t}\dd t\ll1
\]
uniformly in $q$. Hence $P=\exp(\Lapl\lambda)$ extends by
absolute convergence to arguments with real part at least $-2$,
and $|P_D(w)|\asymp1$. By \eqref{eq:ord-close} the logarithm
$A(w)=\log(Q(w)/P_D(w))$ defined by its series at $1$ satisfies
\[
 |A(w)|\ll\ee^{-J}(1+|w|/D)^{-2}\qquad(\re w\ge-1).
\]
As in Lemma~\ref{lem:ord-kernel}, inversion on $\re w=-1$
gives $A=\Lapl h$ for $\re w\ge0$, where $h$ is real and
$|h(u)|\ll D\ee^{-J-u}$. Taking $\mu=\nu+h$ proves the last
assertion.
\end{proof}

\subsection{Realization and choice of length}\label{sub:ord-real}

Use $Z=Z_q(a)$, $m=aZ$, $T=\ee^m$ and $H=\exp(m^2)$ as in
\eqref{eq:units}, with $a\ge a_{\min}$ and $m\to\infty$.
Fix $A\ge100$ and set $D=Aa$. For each fixed $R\ge10$ assume
$D$ exceeds the threshold of Lemma~\ref{lem:ord-approx}.
The lower threshold on $m$ may depend on the fixed $A,R$.
The implied constant and $d_1,d_2,C_0$ below are absolute.

\begin{lemma}\label{lem:ord-real}
For $Q$ as in Lemma~\ref{lem:ord-approx} there is a real completely
multiplicative $f$ with $|f|\le1$ such that on
$\{\re w>-2RD,\ |w|<2TH\}$,
\begin{equation}\label{eq:ord-real}
 \mathcal F(w)=F(1+w/T)=Q(w)\ee^{g(w)},
 \qquad g\ \text{holomorphic},\qquad |g(w)|\ll1 .
\end{equation}
There exists $x>1$ with $S_f(x)\ne0$ and
\begin{equation}\label{eq:ord-length}
 d_1TZ\le y=\log x\le d_2TZ,\qquad
 0\le\log N=\log\frac{x}{|S_f(x)|}\le C_0m
\end{equation}
for absolute $d_1,d_2,C_0>0$, after increasing $a_{\min}$
by an absolute amount if necessary.
\end{lemma}

\begin{proof}
Let $D_0(w)=\int_0^{T^{-1/2}}\ee^{-wt}\mu(t)\dd t$.
By Lemma~\ref{lem:ord-approx}, $D_0$ is entire and
\[
 |D_0(w)|\le T^{-1/2}\exp(2RD/\sqrt T)=o(1)
                 \qquad(\re w\ge-2RD),
\]
since $a\le(\log m)/2$ and $A,R$ are fixed.
Apply Lemma~\ref{lem:prime} with $T_0=\sqrt T$ to
$\mu\mathbf1_{[T^{-1/2},\infty)}$. This is allowed since
$t|\mu(t)|\le t\ee^{-t}/100$ and $\log(2H)=o(T^{1/6})$.
With $g_0$ the error in \eqref{eq:realize}, we obtain for
$\re w>0$, $|w|<2TH$,
\[
 F(1+w/T)=Q(w)\exp\big(g_0(1+w/T)-D_0(w)\big).
\]
As $2RD/T=o(1)$ and $Q$ has no poles for $\re w\ge-2RD$,
this gives \eqref{eq:ord-real} throughout the stated domain.

To extract the sum, take the solution of $W(-h)=-\beta-a$ with
$0<h<D/4$. It exists and is unique in this interval by the
derivative bounds after \eqref{eq:mod-phi}, which also give
$(\beta+a)/2\le h\le\beta+a$ and $h+1<D/4$.
Use $r_0=a+h$ in the proof of Proposition~\ref{prop:extract}.
On $|w-a|\le r_0-1$ we have
$\re W(w)\ge W(-h+1)\ge-\beta-a+1$, and on
$|w-a|\le r_0+1$ we have $\re W(w)\ge-\beta-a-2$.
Both disks lie in $w/D\in\mathcal K_R$. Thus
\eqref{eq:real}--\eqref{eq:gap}, \eqref{eq:ord-close} and
\eqref{eq:ord-real} give
\begin{align*}
 \log|\mathcal F(-h)|&\ge (1-\xi) Z,\\
 \log\max_{|w-a|\le r_0-1}|\mathcal F(w)|&\le(1-3\xi)Z,\\
 \log\max_{|w-a|\le r_0+1}|\mathcal F(w)|&\le C_2 Z .
\end{align*}
Here $Z_q(a+2)\ll Z_q(a)$ by two applications of
\eqref{eq:gap}. The errors $O(\ee^{a+2}+1)$ are absorbed using
$Z\ge\ee^{2a}$. At $-h$ the model has modulus at least
$\exp(Z/2)$, so the additive approximation error costs at most
one in the logarithm.

These are exactly the bounds \eqref{eq:largeG}--\eqref{eq:outerG}
with $a-r_0=-h$. Since $3a/2\le r_0\le3a$ and $a\ge2$,
$\log(r_0/(r_0-1))\le1/a$ and
$\log((r_0+1)/r_0)\ge1/(4a)$. Consequently the coefficient
argument giving \eqref{eq:coeff} applies unchanged. Partial
summation and the two tail bounds in \eqref{eq:gamma} and the
paragraph following it give \eqref{eq:ord-length}. These steps
use only $|f|\le1$ and the three displayed bounds. The lower
bound on $\log N$ used in \eqref{eq:sum} is unnecessary here.
\end{proof}

\subsection{Proof of the prescribed-count obstruction}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:ord}]
Fix $\theta>0$ so small that
$2C_0\theta<\min\{1/c,bB\}$, with $C_0$ from
Lemma~\ref{lem:ord-real}. Choose $\eta>0$ sufficiently small
and at most $1/16$. Take the largest even integer $q\le\eta k$
if it meets the threshold of Lemma~\ref{lem:quad}, and otherwise
take $q=0$. Thus $2q\le k/8$ and $q+1\asymp k$ with constants
depending on $\eta$. Choose $a$ by
\[
 aZ_q(a)=\theta L=m .
\]
Indeed $a_{\min}Z_q(a_{\min})\ll q+1\le1+\eta L$ with an
absolute implied constant, so $\eta$ can be fixed to guarantee
existence for all large $L$. As in \eqref{eq:target}, monotonicity
and \eqref{eq:scale} give $a\asymp p$. Fix constants
$d_-,d_+>0$ with $d_-p\le a\le d_+p$ before choosing $A,R$.

With $D=Aa$ and the parameters of Lemma~\ref{lem:ord-real},
put $\delta=RD/T$. This is at most $1/4$ eventually.
The box $\Bbox(\delta,H)$ lies in the region of \eqref{eq:ord-real}.
By \eqref{eq:ord-length} and the choice of $\theta$ we have
\eqref{eq:ord-size} and
\begin{equation}\label{eq:ord-scales}
 d_1\theta L/a\le y/T\le d_2\theta L/a,\qquad
 \sigma_i\gg_{b,B,c,C} T\quad(i=1,2).
\end{equation}
For the second inequality use $\log(2+E/k)\asymp_B p$.
We specify the choices of $A,R$ below. All lower thresholds
on $D$ will be met by taking $p>p_0$ with $p_0$ sufficiently
large after these choices.

\smallskip
\noindent\textcolor{Teal}{\textit{Heights outside the central interval.}}
For $|v|T\ge D/10$ take $r_v=D/(1000T)$. Throughout the disk
about $z_v$ of this radius, $z=T(s-1)/D$ satisfies
$\re z\ge-1/1000$ and $|\im z|\ge99/1000$.
The right side of \eqref{eq:mod-phi} is at least its value at
$X=0.999$ and $t=0.099$, which exceeds $1.572>25/16$.
Thus $\re W(Dz)\ge0$, so $|P_D(Dz)|\asymp1$ by
\eqref{eq:lambda}. By \eqref{eq:ord-close} and \eqref{eq:ord-real}
the disk has no zeros and $X_v\ll1$. Since
$r_vy/L\ge d_1\theta A/1000$, we fix $A\ge100$ large enough
for \eqref{eq:ord-suff} to hold.

\smallskip
\noindent\textcolor{Teal}{\textit{Heights in the central interval.}}
For $|v|T<D/10$ take $r_v=\delta$. By \eqref{eq:ord-global}
and \eqref{eq:ord-real}, $X_v\ll_R J$. Since $q+1\le2L$,
\[
 \log(3+X_v/L)\le C_*D+O_R(1)\le(C_*+1)D
\]
once $D$ is sufficiently large in terms of $R$.
Now $r_vy/L\ge d_1\theta RA$ and $D/p\le A d_+$.
Choose $R\ge10$ so large that
\[
 d_1\theta RA\ge D_0(1+(C_*+1)A d_+).
\]
The constant $C_*$ is independent of $R$. This verifies
\eqref{eq:ord-suff}. We can now fix $p_0$ as stated above.

It remains to estimate the ordinate count in this disk.
Jensen's formula applied to $\mathcal F$ at $RD/8+\ii Tv$
with radius $3RD/2$ gives
\begin{equation}\label{eq:ord-jensen}
 n_F(v,\delta)\ll_R J .
\end{equation}
Indeed the zeros in question are within $9RD/8$ of the center.
If the outer circle meets a zero, take radii tending to $3RD/2$
from below that avoid zeros. Each zero being counted contributes
at least $\log(4/3)$ in the limit.
The larger disk lies in the region of \eqref{eq:ord-real}, with
logarithmic upper bound $O_R(J)$ by \eqref{eq:ord-global}.
At the center $\re W(w)\ge0$, so \eqref{eq:ord-close} and
\eqref{eq:ord-real} give $|\mathcal F(w)|\gg1$.

All zeros satisfy $\re\rho\le1$. Among the zeros counted in
\eqref{eq:ord-jensen}, those with $T|\im\rho|\le D/5$ lie in
\eqref{eq:ord-strip} in the $w$ coordinate. There are at most
$2q$ of them. Each remaining zero has
$T|\im\rho-v|\ge D/10$. Hence \eqref{eq:ord-scales} gives,
with some $c_2>0$ depending only on $b,B,c,C$,
\[
 \color{Berry}
 V_{G\sigma_i}(v,r_v)
 \le 2q+O_R\big(J\exp(-c_2GD/R)\big)
 \le k/8+o(k)<k .
\]
Indeed $J\ll k\exp(C_*D)$, $R$ is fixed and $G\to\infty$.
This is uniform in $v$ and requires no relation between the
growth rates of $G$ and $p$. Together with the bounded range
$p\le p_0$ this proves the theorem.
\end{proof}

\subsection{The critical exponent for fixed radii}\label{sub:ord-fixed}
We now require the radii to be independent of the height. They
may still depend on the other data. For $\rho=\beta+\ii\gamma$
write
\[
 \Wcount_{\sigma,G}(v,u;r)=
 \sum_{|\rho-z_v|<u}
 \exp\left(-\sigma\left(1-\beta+G\frac{(\gamma-v)^2}{r}\right)\right).
\]
In particular the horizontal decay in \eqref{eq:W} is unchanged.
Let $G=G(Z)\ge1$ be arbitrary and put
\begin{equation}\label{eq:fixed-scale}
 P=\log(2+Z),\qquad P_1=\frac{1+\log Z}{12800},\quad P_2=P,
 \qquad \Xi=\frac Z{\sqrt{GP}} .
\end{equation}
We consider the following assertions for all sufficiently large
real $Z$, under the assumptions on $f,F,\delta,H$ of
Theorems~\ref{thm:two} and~\ref{thm:two-cancel}. Write
$X_v=\avlog(v,r)$ and let $k\ge1$ be real.
\begin{enumerate}
\item[\rm (i)] \textit{Inverse estimate.}
Let $L=kZ$, $|S_f(x)|=x/N$, $H\ge\mathfrak c N$ and
$\mathfrak c\log(2N)\le L\le y/2$, where $\mathfrak c\ge2$.
Suppose that for some common $0<r\le\delta$ and fixed
$\mathfrak C\ge2$,
\begin{equation}\label{eq:fixed-radius}
 \mathfrak C\frac Ly
 \left(1+\frac{\log(2+X_v/L)}{1+\log Z}\right)\le r
 \qquad (|v|\le H).
\end{equation}
Then for some $|v|\le\mathfrak c N$ we have
$\Wcount_{\sigma_1,G}(v,r;r)\ge2k$, where $\sigma_1=P_1y/L$.
\item[\rm (ii)] \textit{Cancellation.}
Let $E=kZ$, $\sigma_2=P_2y/E$ and take common radii
$0<u\le r\le\delta$. Suppose that for every $|v|\le H$,
\begin{equation}\label{eq:fixed-cancel}
 \Wcount_{\sigma_2,G}(v,u;r)<k,\qquad
 E\le\min\{\Escale_k(X_v,r),\Escale_k(K_v,u)\},
 \quad K_v=\Wcount_{\sigma_2,G}(v,r;r).
\end{equation}
Then $|S_f(x)|/x\ll H^{-1}+\exp(-\mathfrak b E)$
for some $\mathfrak b>0$.
\end{enumerate}
Here $k$ is common to all heights in each test. The height in
(i) may depend on $L,k,r$. Test (ii) uses a strict inner count
in \eqref{eq:fixed-cancel} throughout the fixed-radius problem.
Unless counts are prescribed, the constants and the threshold on
$Z$ are uniform in $k$. In (ii) the implied constant is uniform
in $Z$ even when $\mathfrak b$ varies with $Z$.

\begin{proposition}\label{prop:ord-fixed}
Each of \textup{(i)} and \textup{(ii)} holds with fixed constants
depending only on $G$ if and only if
\begin{equation}\label{eq:fixed-iff}
 \color{Berry}
 \limsup_{Z\to\infty}\frac{\log G(Z)}{\log Z}<2 .
\end{equation}
More precisely, allow $\mathfrak c,\mathfrak b$ to depend on $Z$,
keeping $\mathfrak C$ fixed. Necessary conditions for
\textup{(i)} and \textup{(ii)}, respectively, are
\begin{equation}\label{eq:fixed-necessary}
 \color{Berry}
 \ee^{P_1/\mathfrak c}\le
 \sqrt{\frac{\mathfrak C}{8\pi}}\,\frac Z{\sqrt{G P_1}},
 \qquad (2+Z)^{\mathfrak b}\le\frac{\Xi}{2\sqrt{\pi}}.
\end{equation}
Conversely there are absolute constants $A_1,A_2>0$ and
$\Xi_0\ge\ee^2$ such that for all sufficiently large $Z$ with
$\Xi\ge\Xi_0$ both assertions hold with
\begin{equation}\label{eq:fixed-rates}
 \color{Berry}
 \mathfrak c=A_1\frac P{\log\Xi},\qquad
 \mathfrak b=A_2\frac{\log\Xi}P
\end{equation}
and absolute $\mathfrak C$ and implied constant in \textup{(ii)}.

The equivalence with \eqref{eq:fixed-iff} holds even along any
sequence $Z\to\infty$ with $k\ge1$ prescribed at each $Z$, taking
the limsup along that sequence. For $\Xi\ge\Xi_0$ the orders in
\eqref{eq:fixed-rates} are optimal also for these prescribed counts.
Even for prescribed $k$, (i) with $\mathfrak c\ll P$ or (ii)
with $\mathfrak b\gg1/P$ requires $G\ll Z^2/P$.
The numerical bounds in \eqref{eq:fixed-necessary} concern
estimates uniform in $k$.
\end{proposition}

\begin{corollary}\label{cor:fixed-log}
For $G=Z^{2-\varepsilon}$, $0<\varepsilon<2$ fixed, the optimal
orders of $\mathfrak c$ and $\mathfrak b$ are $1/\varepsilon$
and $\varepsilon$, respectively. For $G=Z^2/P^\alpha$ with any
fixed real $\alpha$, neither assertion holds with fixed constants.
Allow $\mathfrak c,\mathfrak b$ to vary with $Z$ and require
uniformity in $k$. The largest order of $G$ in both assertions
is $Z^2/P$, up to constant factors. More precisely,
\begin{enumerate}
\item For $\alpha<1$ both assertions fail at $G=Z^2/P^\alpha$.
\item For $G=\eta Z^2/P$ with $\eta>0$ sufficiently small and
fixed, the optimal orders are $\mathfrak c\asymp P$ and
$\mathfrak b\asymp1/P$.
\item For $\alpha>1$ fixed and $G=Z^2/P^\alpha$ the optimal
orders are $\mathfrak c\asymp P/\log P$ and
$\mathfrak b\asymp(\log P)/P$.
\end{enumerate}
\end{corollary}

\begin{proof}[Deduction from Proposition~\ref{prop:ord-fixed}]
In the power case $\Xi=Z^{\varepsilon/2}/\sqrt P$.
In particular \eqref{eq:fixed-necessary} requires
$\mathfrak c>1/(6400\varepsilon)$ and $\mathfrak b<\varepsilon/2$
for fixed constants. In the logarithmic case
$\Xi=P^{(\alpha-1)/2}$. Substitution in
\eqref{eq:fixed-necessary} and \eqref{eq:fixed-rates} gives the
stated orders, taking $\eta\le\Xi_0^{-2}$ at the endpoint.

The endpoint coefficients differ in the two tests. In (ii)
a bound uniform in $k$ fails even for $G=Z^2/(4\pi P)$ and
arbitrarily small positive $\mathfrak b(Z)$. Theorem~\ref{thm:eta}
proves sufficiency for every smaller positive coefficient.
Proposition~\ref{prop:eta-k} treats prescribed counts.
In (i) every $G\le BZ^2/P$ with fixed $B>0$ is admissible with
$\mathfrak c\asymp P$ and $\mathfrak C\asymp1+B$. Indeed, fix
$\eta=\Xi_0^{-2}$, let $J=\max\{1,B/\eta\}$ and use (i) for
$G_0=\eta Z^2/P$ at radius $r/J$. We have
$\avlog(v,r/J)\le J^2 X_v$ and $2\log J\le1+\log Z$ for large
$Z$. Thus increasing the original radius constant by a factor
$2J$ ensures \eqref{eq:fixed-radius} at $r/J$ with the absolute
constant. The resulting count is bounded above by the desired
count since $JG_0\ge G$. Conversely at $G=BZ^2/P$ the first
bound in \eqref{eq:fixed-necessary} requires $\mathfrak C\gg B$.
\end{proof}

\subsection{The obstruction from evenly spaced zeros}\label{sub:fixed-neg}
Put $D=kZ$, equal to $L$ in (i) and $E$ in (ii). Take
$t=1/\mathfrak c$ in (i) and $t=\min\{1,\mathfrak b\}$ in (ii).
For \eqref{eq:fixed-necessary} fix any sufficiently large $Z$,
then let $k\to\infty$ with $t,G$ fixed. In particular this limit
requires no lower bound on $t$ uniform in $Z$. For a prescribed
sequence of counts we instead let $Z\to\infty$, assuming
$t\ge a_1/P$ with $a_1>0$ fixed. Then $tD\ge a_1 Z/P$ and
$t^2D\ge a_1^2 Z/P^2$. In both limits
\begin{equation}\label{eq:fixed-limits}
 tD\to\infty,\qquad P/\sqrt{tD}=o(1),\qquad t^2D\to\infty .
\end{equation}

We move $y$ close to the first prime block in Section~\ref{sec:construction} by taking
\[
 Y=(tD)^3,\qquad \lambda=Y^{-2/3},\qquad
 y=Y-3Y^{5/6},\qquad \log H=Y^{1/3}-2Y^{1/6}.
\]
In this paragraph only, write $u=mY$ for a prime block as in
\eqref{eq:block}, and set $w=\exp(-u^{1/3}+u^{1/6})$.
All block primes still exceed $x=\ee^y$. The prime count on the subinterval in
Lemma~\ref{lem:moments} is still $\gg\ee^u w/(J^2u)$ since
$u^{1/3}=o(\sqrt u)$. For \eqref{eq:sampling} we now have
$b_m J^2u/w\le u^3\exp(-u^{1/6})=o(1)$ uniformly for $u=mY\ge Y$.
Also $2Hw\le2\exp(-u^{1/6})$, since $v^{1/3}-2v^{1/6}$ is
increasing for $v>1$. Thus \eqref{eq:Rm} holds with
$\exp(-c_2u^{7/6})$ in the last bound for some absolute $c_2>0$.
The remaining arguments of Lemma~\ref{lem:representation} apply
unchanged. We obtain \eqref{eq:representation} with bounded $g$,
the zeros \eqref{eq:zerosfamily}, and $f(n)=n^{-\lambda}$ for
$n\le x$.

Take $r=\delta=AD/y$ for fixed $A\ge1$. Then $\lambda<r=o(1)$
since $r/\lambda=(A/t)Y/y>1$ and $t^3D^2\to\infty$.
Integral comparison gives, for $N=x/|S_f(x)|$,
\begin{equation}\label{eq:fixed-example}
 \log N=tD-3\sqrt{tD}+o(1),\qquad
 \log H=tD-2\sqrt{tD},\qquad \sigma_i\lambda=tP_i+o(1),
\end{equation}
where $i=1,2$ corresponds to (i), (ii). The error in the last
relation is $O(P/\sqrt{tD})$ by the choice of $y$. As in the proof of
Proposition~\ref{prop:moderate}, uniformly for $|v|\le H$,
\[
 X_v\le (r-\lambda)Y+\log(Y+H)+O(1)
      =AD+o(D)\le 2AD ,
\]
since $Y/y\to1$ and $\lambda Y=tD$.

In (i) take $A=2\mathfrak C$. For $Z$ large in terms of
$\mathfrak C$ we have $\log(2+2A)\le1+\log Z$, giving
\eqref{eq:fixed-radius}. The remaining hypotheses follow from
\eqref{eq:fixed-example} and $D=o(y)$, since
$\log\mathfrak c=\log(1/t)=o(\sqrt{tD})$. Consequently the supremum
of the count for $|v|\le H$ must be at least $2k$.
In (ii) take $A=1$ and $u=r$. For $0\le X\le2D$ one has
$\Escale_k(X,r)=D$ for large $Z$. Indeed $ry=D$ and
$V\ge D/\log 4$, so $V\log(2+V/k)\ge D$. Thus if the
count were everywhere less than $k$, \eqref{eq:fixed-cancel}
would hold. Since $t\le\mathfrak b$, \eqref{eq:fixed-example} gives
\[
 N/H=\ee^{-\sqrt{tD}+o(1)},\qquad
 N\ee^{-\mathfrak bD}\le\ee^{-3\sqrt{tD}+o(1)}.
\]
Both tend to zero, including when $t=\mathfrak b$. Thus (ii)
requires the supremum to be at least $k$ eventually.

In both limits $r\log(2+H)\ll_A1/(t^2D)=o(1)$ by
\eqref{eq:fixed-limits}. The classical zero-free region
\cite[Theorem~3.8]{Titch}, together with nonvanishing on
$\re s=1$ and compactness for bounded ordinates, gives
$1-\re\rho\gg1/\log(2+|\im\rho|)$ for zeta zeros. Thus the
shifted zeta zeros in \eqref{eq:zerosfamily} miss every disk
in question. Only the lattice of spacing $2\pi/Y$ remains.
Every interval of length $\ell$ contains at most $1+\ell Y/(2\pi)$
lattice points. Apply this to the intervals on which
$\exp(-G\sigma_i(w-v)^2/r)>q$ as a function of $w$, then
integrate over $0<q<1$. The integral of the lengths equals
$\sqrt{\pi r/(G\sigma_i)}$, giving
\begin{align}
 \sup_{|v|\le H}\frac{\Wcount_{\sigma_i,G}(v,r;r)}k
 &\le\frac{\ee^{-\sigma_i\lambda}}k
 \left(1+\frac{Y}{2\sqrt{\pi}}\sqrt{\frac{r}{G\sigma_i}}\right)
 \notag\\
 &=\ee^{-tP_i+o(1)}
 \left(\frac1k+\frac Yy\frac{\sqrt A}{2\sqrt{\pi}}
                    \frac{Z}{\sqrt{GP_i}}\right).
 \label{eq:fixed-lattice}
\end{align}
Here $Y/y\to1$ and $ry=AD$. At fixed $Z$, letting $k\to\infty$
in (i) gives the first inequality in \eqref{eq:fixed-necessary}.
In (ii) we obtain $(2+Z)^{\min\{1,\mathfrak b\}}\le\Xi/(2\sqrt{\pi})$,
which forces $\mathfrak b<1$ since $\Xi\le Z/\sqrt P$.
This proves \eqref{eq:fixed-necessary}.

Now let $Z\to\infty$ with $k$ prescribed, possibly $k=1$.
For $t\ge a_1/P$, \eqref{eq:fixed-lattice} and the respective
lower bounds for the supremum give
\[
 \ee^{tP_i}\le(1+o(1))(1/k+C_A\Xi)
\]
with $C_A$ depending only on $A$, since $P_i\asymp P$.
The left side is bounded away from one. As $1/k\le1$, this
forces $\Xi\gg_{A,a_1}1$, or $G\ll_{A,a_1}Z^2/P$.
For fixed positive $t$ this requires $\log\Xi\gg_t P$, hence
\eqref{eq:fixed-iff} along the given sequence. For variable $t$
and $\Xi\ge\Xi_0\ge\ee^2$ we get $t\ll_A(\log\Xi)/P$, which
also holds trivially if $t<1/P$ (take $a_1=1$).
In (ii) the case $t=1$ is again excluded
for large $Z$ by $\Xi\le Z/\sqrt P$. Thus even for prescribed
counts, (i) requires $\mathfrak c\gg_{\mathfrak C} P/\log\Xi$
and (ii) requires $\mathfrak b\ll(\log\Xi)/P$ in this range.

\subsection{Localization in the ordinate}\label{sub:fixed-local}
Covering the Gaussian in \eqref{eq:W} by narrower ones costs
a factor of order $\sqrt G$. We instead average the Taylor order
over a long interval to localize ordinates to a window of length
$O(L/y)$ with summable tails. Shorter averages control the zeros
outside the inner disk.

\begin{lemma}\label{lem:fixed-local}
Assume the hypotheses of the second part of
Proposition~\ref{prop:local}, including the stronger circle bound,
and use \eqref{eq:pars}. Suppose $m\ge8$, $18a\le r\le\delta$,
$|\phi|+r\le H$ and $F$ is holomorphic as in \eqref{eq:box}.
Denote the rate in that proposition by $\sigma_*=py/(12800L)$.
Let $G\ge1$, $0<\sigma\le\sigma_*$ and write
\[
 M(t)=\sup_{|v-\phi|\le r}\Wcount_{\sigma,G}(v,t;r).
\]
If $8d\le u\le r$ and $h\ge1$ is an integer with
$pu/(40d)\ge200(p+h)$, put
\[
 \mathcal A=(1+d\sqrt{G\sigma/r})(M(u)+\ee^{-h}M(r)).
\]
For all $s$ in \eqref{eq:rect} we have
\[
 \log\frac{|F(s)|}{y}\le L+\ee^p+C_0+C_2\ee^p\mathcal A
\]
with absolute $C_0,C_2>0$, taking $\log 0=-\infty$. Moreover
\begin{equation}\label{eq:fixed-local}
 \color{Berry}
 k\ll\left(1+d\sqrt{G\sigma/r}\right)
      \left(M(u)+\ee^{-h}M(r)\right).
\end{equation}
The implied constant is absolute.
\end{lemma}

\begin{proof}
Use the removed zeros $\Zcal$ and the notation of
\eqref{eq:rect}--\eqref{eq:restore}. For each $s$ in
\eqref{eq:rect} with $F(s)\ne0$ and each $\rho\in\Zcal$, put
\[
 z=\frac{D}{z_0-\rho},\qquad b_1=|1-z|,\qquad T=mb_1 .
\]
We have $|\rho-z_\phi|<9a\le r/2$, $|z|\le1+p/m$ and
\begin{equation}\label{eq:fixed-T}
 T=m\frac{|s-\rho|}{|z_0-\rho|}
 \ge\frac p{10d}\bigl(|\rho-z_\phi|-2d\bigr),\qquad
 \max_{\lceil m/2\rceil\le n\le m}|z|^n
 \le \ee^p\ee^{-\sigma(1-\beta)} .
\end{equation}
Indeed $|z_0-\rho|\le10a$, $|s-z_\phi|\le2d$ and the last
inequality follows from \eqref{eq:weight-bound}.

Put $j_0=\lceil m/2\rceil$, $q_0=\lfloor m/4\rfloor$ and
start with $j=j_0+U_0$, where $U_0$ is uniform on
$\{0,\ldots,q_0-1\}$. If $h\le m/8$, add to $j$ another $h$
independent uniforms on $\{0,\ldots,q_1-1\}$, independent of
$U_0$, where $q_1=\lfloor m/(4h)\rfloor$. Then $q_1\ge m/(8h)$
and $q_0+hq_1\le\lfloor m/2\rfloor$. In either case $q_0\ge m/8$
and we use the same distribution on $[j_0,m]$ for every zero.

For $T\ge9p$ we have $|1-tz|\ge b_1/4$ for $0\le t\le1$ by
$b_1\le2|1-tz|+p/m$. In the integral \eqref{eq:oneintegral}
each uniform of length $q$ gives a factor bounded by
\[
 \left|\frac{1-(tz)^q}{q(1-tz)}\right|
 \le\max\{1,|tz|^q\}\min\left\{1,\frac8{qb_1}\right\},
\]
by the triangle inequality and the geometric sum formula.
After taking the expectation inside the integral, retain $t^{j_0}$
and bound the other powers of $t$ by one. The integral contributes
$4|z|/((j_0+1)b_1)\le12/T$, and $8/(q_0b_1)\le64/T$.
All powers of $|z|$ together are bounded by the maximum in
\eqref{eq:fixed-T}. Hence
\begin{equation}\label{eq:fixed-average}
 |\mathbb E\mathcal E_j(z)|\le
 \frac{768}{T^2}\max_{j_0\le n\le m}|z|^n \qquad(T\ge9p).
\end{equation}
If $T\ge200(p+h)$ there is an additional factor $\ee^{-h}$
on the right. Indeed $T\le5m/2$ then forces $h<m/8$, so all
$h$ further averages occur and $8/(q_1b_1)\le64h/T<\ee^{-1}$.

For $|\gamma-\phi|\ge100d$, \eqref{eq:fixed-T} gives $T\ge9p$
and $T\gg|\gamma-\phi|/d$. For smaller separations we may use
the one-sided estimate \eqref{eq:one}. Moreover, whenever
$|\rho-z_\phi|\ge u/2$, we have
$T\ge pu/(40d)\ge200(p+h)$ since $u\ge8d$. Thus in all cases
\[
 \mathbb E\mathcal E_j(z)
 \le C_1\ee^p\frac{\ee^{-\sigma(1-\beta)}}
                       {(1+|\gamma-\phi|/d)^2}
 \begin{cases}
  1,&|\rho-z_\phi|<u/2,\\
  \ee^{-h},&|\rho-z_\phi|\ge u/2
 \end{cases}
\]
with an absolute $C_1$. For the second case we always use the
strengthened form of \eqref{eq:fixed-average}.

For $t=u,r$ we claim that
\begin{equation}\label{eq:fixed-cover}
 \sum_{|\rho-z_\phi|<t/2}
 \frac{\ee^{-\sigma(1-\beta)}}{(1+|\gamma-\phi|/d)^2}
 \ll (1+d\sqrt{G\sigma/r})M(t).
\end{equation}
Assign each zero to a nearest height $v_n=\phi+nw$,
$n\in\mathbb Z$, with $w=\min\{t/2,\sqrt{r/(G\sigma)}\}$.
Then $|v_n-\phi|\le3t/4$ and $|\rho-z_{v_n}|<t$, using
$1-\beta<t/2$ and $|\gamma-v_n|\le w/2$. The horizontal
weight is at most $\ee^{1/4}$ times the weight at $v_n$.
If $w=t/2$, at most three indices occur. Otherwise sum over
$n$, using
\[
 1+2\sum_{n\ge1}(1+(n-1/2)w/d)^{-2}\ll 1+d/w .
\]
This proves \eqref{eq:fixed-cover}. The normalizing radius in
$M(u)$ and $M(r)$ is the same $r$.

Sum the one-sided estimates over $\Zcal$, using
\eqref{eq:fixed-cover} at $u$ and $r$. The expected zero term
in \eqref{eq:restore} is at most $C_2\ee^p\mathcal A$. Averaging
that identity and using \eqref{eq:tail} and the Euler product
bound following \eqref{eq:euler} proves the stated growth bound.
At zeros it is automatic. If $C_2\mathcal A\le6k$, the same
calculation as in \eqref{eq:arc} gives the bound $\log(2y)+22L$
for $\log|F|$ throughout \eqref{eq:rect}. Then \eqref{eq:hm}
contradicts \eqref{eq:point}, proving \eqref{eq:fixed-local}.
\end{proof}

\subsection{Proof of the fixed-radius estimates}\label{sub:fixed-pos}
We prove \eqref{eq:fixed-rates}. Write $D=kZ$ as before,
$\sigma=\sigma_i$ in the respective assertions, and put $u=r$
in (i). Suppose that (i) fails at the proposed constants, or
that the hypotheses of (ii) hold. We first record the bounds
available in either case. For $s>0$ and $X\ge0$,
\begin{equation}\label{eq:ord-transfer}
 D\le\Escale_k(X,s)\quad\Longrightarrow\quad
 sy\ge D,\qquad X\le sy\exp(Psy/D).
\end{equation}
Indeed $V=sy/\log(2+X/(sy))\ge D/P$, as is seen by considering
$V\ge D$ and $V<D$ separately. With $\Delta=uy$ we obtain
\begin{equation}\label{eq:fixed-input}
 ry\ge\Delta\ge D,\qquad
 \log(2+X_v/D)\ll (ry/D)P \qquad (|v|\le H).
\end{equation}
In (i) this follows from \eqref{eq:fixed-radius} with
$\mathfrak C\ge2$. In (ii) use \eqref{eq:ord-transfer} at $r$
and $u$, noting that $\log(ry/D)\le ry/D$. In particular
\begin{equation}\label{eq:fixed-outer}
 K_v\le\Delta\exp(P\Delta/D)\quad\text{in (ii)} .
\end{equation}

Take $\Xi\ge\Xi_0\ge\ee^2$ and $\xi=\log\Xi$, so
$2\le\xi\le\log Z$. For a sufficiently small absolute
$0<\tau\le10^{-8}$ put
\begin{equation}\label{eq:fixed-params}
 \ell=\tau\frac{\xi D}P,\qquad
 p'=\frac{\xi}2,\qquad k'=\ell\ee^{1-p'},\qquad d=\frac{64\ell}y .
\end{equation}
Here $\ell\le y/2$ by \eqref{eq:fixed-input}, and
$1\le k'\le\ell$ for large $Z$ since
$k'=\ee\ell/\sqrt{\Xi}\gg\tau\sqrt Z/P$. In particular
$p'=1+\log(\ell/k')$ and
\[
 \sigma\le Py/D\le p'y/(12800\ell)=Py/(25600\tau D).
\]

Use the constants $c,C$ of Section~\ref{sub:inverse-proof}.
In (i) take $\mathfrak C=C$ and
$\mathfrak c=2cP/(\tau\xi)$. In (ii) suppose $S_f(x)\ne0$ and
write $N=x/|S_f(x)|$. We may assume
\begin{equation}\label{eq:fixed-length}
 cN+r\le H,\qquad c\log(2N)\le\ell .
\end{equation}
Indeed in (i) these follow from the hypotheses, with
$cN+r\le\mathfrak c N$. In (ii) failure of either gives
$1/N\le 2c/H+2\exp(-\ell/c)$ since $r\le1/4$ and $H\ge1$,
which suffices with $\mathfrak b=\tau\xi/(cP)$.

For all $|v|\le H$ we have
\[
 \log(2+X_v/\ell)
 \le\log(2+X_v/D)+\log(P/(\tau\xi))\ll (ry/D)P
\]
by \eqref{eq:fixed-input}, with an absolute constant once
$Z$ is large enough that $\log(P/\tau)\le P$. Hence
\[
 R_{X_v}(\ell,k')
 =C\frac{\ell}y\left(1+\frac{\log(2+X_v/\ell)}{p'}\right)
 \le C' C\tau r\le r
\]
for an absolute $C'$, on fixing $\tau\le1/(C'C)$. In particular
$c\log(2N)\le\delta y$. The proof in
Section~\ref{sub:inverse-proof} selects a point $s_*$ satisfying
\eqref{eq:point} with $|\phi|\le cN$ and $b_*\le\ell/y$.
With $L,k$ replaced by $\ell,k'$ and
$m=\lceil8(p'+\log(2+X_\phi/\ell))\rceil$, that proof gives
$m\ge14$, $17a\le r/2$, $a\le a_0$ and the stronger circle
bound of Proposition~\ref{prop:local}.

Now take $h=\lceil5P\Delta/D\rceil$. Then $d\le64\tau u$ and
\[
 \frac{p'u}{40d}=\frac{P\Delta}{5120\tau D}\ge200(p'+h)
\]
since $p'\le P/2$ and $h\le6P\Delta/D$.
In (i), $|\phi|+r\le cN+r\le\mathfrak c N$, so the contrary
assumption gives $M(r)=M(u)\le2k$.
In (ii) we have $M(u)\le k$ and, by \eqref{eq:fixed-outer},
\[
 \ee^{-h}M(r)\le\Delta\exp(-4P\Delta/D)
          \le D\ee^{-4P}=o(k).
\]
Here $\Delta/D\ge1$ and $|\phi|+r\le H$, so the bounds apply
throughout the interval defining $M$. Lemma~\ref{lem:fixed-local}
now gives
\[
 \frac{\ee\ell}{\sqrt\Xi}=k'
 \ll k(1+d\sqrt{G\sigma/r})
 \ll k\left(1+\frac{\ell\sqrt{GP}}D\right),
\]
using $ry\ge D$. Division by $\ell/\sqrt\Xi$ gives
\[
 1\ll\frac{P\sqrt\Xi}{\tau\xi Z}+\frac1{\sqrt\Xi}
 \le\frac P{\tau\sqrt Z}+\frac1{\sqrt\Xi}.
\]
This is impossible for $\Xi_0$ and $Z$ sufficiently large,
after fixing $\tau$. This proves \eqref{eq:fixed-rates} with
$A_1=2c/\tau$ and $A_2=\tau/c$. Finally \eqref{eq:fixed-iff}
gives $G\le Z^{2-\varepsilon}$ eventually for some $\varepsilon>0$,
so $\log\Xi\ge(\varepsilon\log Z-\log P)/2\gg_\varepsilon P$.
Thus we can increase $\mathfrak c$ and decrease $\mathfrak b$
to fixed constants depending only on the gap, also along any
prescribed sequence. This proves Proposition~\ref{prop:ord-fixed}.

\subsection{The optimal coefficient for cancellation}\label{sub:eta}
We return to test \textup{(ii)} of Section~\ref{sub:ord-fixed}.
The lattice gives the exact threshold once the cancellation
exponent is allowed to be of order $E/P$. We use
\eqref{eq:fixed-average} for a preliminary growth estimate.
To obtain the leading constant we compare values on opposite
sides of the line $\re s=1+1/y$.

\begin{theorem}\label{thm:eta}
Let $\eta>0$, $P=\log(2+Z)$ and $G=\eta Z^2/P$.
Test \textup{(ii)} holds with $\mathfrak b=c_\eta/P$ for some
$c_\eta>0$, uniformly in $k\ge1$ for all sufficiently large $Z$,
if and only if
\begin{equation}\label{eq:eta-threshold}
 \color{Berry}
 0<\eta<\frac1{4\pi}.
\end{equation}
More precisely, let $\epsilon=1-2\sqrt{\pi\eta}>0$.
There are absolute $c_*,C_*>0$ such that under
\eqref{eq:fixed-cancel}, for $G\ge1$ and
$Z/P\ge C_*\epsilon^{-2}\log(2/\epsilon)$,
\begin{equation}\label{eq:eta-saving}
 \color{Berry}
 \frac{|S_f(x)|}x\ll H^{-1}+
       \exp\left(-c_*\epsilon^2\frac E P\right)
\end{equation}
with an absolute implied constant. At and above the threshold
no positive $\mathfrak b=\mathfrak b(Z)$ works uniformly in $k$.
\end{theorem}

Indeed the necessity follows immediately from
\eqref{eq:fixed-necessary}, which gives
$\mathfrak bP\le-\log(2\sqrt{\pi\eta})$.
This bound is of order $\epsilon$ as $\epsilon\downarrow0$.
In Section~\ref{sub:gap} we place the zeros on curves and obtain
an upper bound of order $\epsilon^2$, matching \eqref{eq:eta-saving}.

We need a version of Proposition~\ref{prop:point} with slope
arbitrarily close to one. We keep the height constant absolute.

\begin{lemma}\label{lem:eta-point}
There are absolute $B,K,C>0$ with the following property.
Let $0<\theta\le1/2$, $y\ge C\theta^{-2}$,
$|S_f(x)|=x/N$ and
\[
 W=\frac K\theta\log(2N/\theta),\qquad b_0=W/y\le1/2.
\]
Under the holomorphy hypothesis of Proposition~\ref{prop:point}
with this $b_0$ and $B$ in place of $B_0$, some $|\phi|\le BN$
and $0\le b_*\le b_0$ satisfy
\begin{equation}\label{eq:eta-point}
 \color{Berry}
 |F(\alpha-b_*+\ii\phi)|>4y\exp((1-\theta)b_*y),
 \qquad \alpha=1+1/y .
\end{equation}
\end{lemma}

\begin{proof}
Use the proof of Proposition~\ref{prop:point}, changing the
smoothing parameters in \eqref{eq:H} only for $N\le y^{1/10}$.
In that case put
\[
 \Delta_1=\frac{\theta y}{A_1 N^3},\qquad
 H_1=\frac{A_1^2 N^{7/2}}{\theta^{3/2}y}.
\]
Then $H_1\Delta_1=A_1\sqrt{N/\theta}$ and
$H_1/N\le A_1^2\theta^{-3/2}y^{-3/4}\le A_1^2$.
With $y_1=y-\Delta_1$, the argument for \eqref{eq:conv}
and \eqref{eq:lip} gives
\[
 N|I-G(y)|\ll Ny^{-1/3}
  +N(\Delta_1/y)^{1/3}+N(H_1\Delta_1)^{-2}
 \ll y^{-7/30}+(\theta/A_1)^{1/3}+\theta/A_1^2 .
\]
Here $G=G_\tau$ is the normalized sum from Section~\ref{sec:mean}.
For $N>y^{1/10}$ retain $y_1=y$ and $H_1=A_1^2N$.
Since $W\le y/2$ implies $N\le\ee^{y/(2K)}/2$, the proof of
\eqref{eq:normalized} gives \eqref{eq:Ilarge} in both cases.
Here and below $A_1$ is a sufficiently large absolute constant.
We can take $B$ absolute since $|\tau|\ll N$.

If \eqref{eq:eta-point} fails throughout the rectangle,
$y_1-(1-\theta)y\ge\theta y/2$ gives \eqref{eq:decay} with
$\exp(-\theta by/2)$ in place of $\exp(-by/4)$. We have
\[
 A_1^2\theta^{-3/2}N\le H_1y
 \le A_1^2\theta^{-3/2}N^{11}
\]
in both cases, using $y\ge\theta^{-2}$ and, in the second case,
$y<N^{10}$. The same horizontal and vertical integrals now give
\begin{align*}
 N(|U_+|+|U_-|)
 &\ll N\left(\frac{\theta^{-3}}{(H_1y)^2}
             +\frac{\theta^{-5}}{(H_1y)^4}\right)
 \ll A_1^{-4},\\
 N|V|&\ll NyH_1(1+W^4)\ee^{-\theta W/2}
 \ll A_1^2\theta^{-11/2}N^{12}(2N/\theta)^{-K/4}.
\end{align*}
For the last step use $1+W^4\ll\theta^{-4}\exp(\theta W/4)$.
For $K\ge48$ the final bound is $O(A_1^2\,2^{-K/4})$
uniformly in $N\ge1$ and $0<\theta\le1/2$. Choose $A_1$ first,
then $K$ and $C$, so that \eqref{eq:Ilarge} holds and both
bounds are less than $1/4$. This contradicts \eqref{eq:Ilarge}.
\end{proof}

\subsection{A local growth bound at the critical scale}\label{sub:eta-growth}
In the rest of the proof assume \eqref{eq:fixed-cancel},
\eqref{eq:eta-threshold} and the size conditions in
Theorem~\ref{thm:eta}. Put
\begin{equation}\label{eq:eta-scales}
 T=\frac{E}{Py},\qquad S=yT=\frac EP,\qquad
 w=\frac{k}{y\sqrt\eta},\qquad \sigma_2=1/T .
\end{equation}
By \eqref{eq:fixed-input}, $r\ge u\ge PT$ and
$y\ge4E$. In particular $S/k=Z/P$ is large. We have
\begin{equation}\label{eq:eta-width}
 \frac{G\sigma_2}{r}=\frac{\eta Z^2 y}{Er}
       \le\frac{\eta y^2}{k^2}=\frac1{w^2}.
\end{equation}

Suppose $|\phi|+r\le H$ and set $z=\alpha+\ii\phi$.
For a sufficiently small absolute $\tau>0$ put $R=\tau T$.
We claim that if $s_*=z-b_*$ with $0\le b_*\le R$ and
$|F(s_*)|>4y\exp(b_*y/2)$, then
\begin{equation}\label{eq:eta-rough}
 \log |F(s)|\le\log y+O(S)\qquad(|s-z|\le2R).
\end{equation}
The large value controls the normalization of the analytic
factor after the removal of zeros.

To prove the claim, take $L=k'=\tau S$ in the argument of
Proposition~\ref{prop:local}, using $k'$ as its target count.
Thus $p=1$, $d=64R$ and $m=\lceil8(1+\log(2+X_\phi/L))\rceil$.
We may take $L\ge L_0$ by increasing $C_*$. By
\eqref{eq:fixed-input},
\[
 \log(2+X_\phi/L)
 \le\log(2+X_\phi/E)+\log(P/\tau)\ll r/T ,
\]
with an absolute constant for $Z$ sufficiently large after
fixing $\tau$. Consequently $R_{X_\phi}(L,k')\ll C\tau r$,
where $C$ is the constant of Section~\ref{sub:inverse-proof}.
Fix $\tau\le10^{-8}$ small enough that this radius is at most $r$.
As in that section, $m\ge14$, $a=md\le a_0$, $17a\le r/2$
and \eqref{eq:submean} gives the stronger circle bound in
Proposition~\ref{prop:local}. No height selection is needed here.

Apply the growth bound in Lemma~\ref{lem:fixed-local} with
$\sigma=\sigma_2$ and $h=\lceil5u/T\rceil$. We have
$b_*\le R=L/y$, $L\le y/2$ and $18a\le r$. Also
$\sigma_2\le y/(12800L)$, $8d\le u$ and
$u/(40d)=u/(2560\tau T)\ge200(1+h)$ since $u/T\ge P$.
Here $k'$ only sets the Taylor parameters. With
$M(t)=\sup_{|v-\phi|\le r}\Wcount_{\sigma_2,G}(v,t;r)$ it is
the original count $k$ in \eqref{eq:fixed-cancel} that gives
the first bound below. For the second use \eqref{eq:fixed-outer}.
\[
 M(u)\le k,\qquad
 \ee^{-h}M(r)\le uy\exp(-4u/T)\le E\ee^{-4P}\le k .
\]
By \eqref{eq:eta-width} the quantity $\mathcal A$ in the lemma
is at most $2k(1+d/w)$. This is $O(S)$ since $k\le S$ and
$dk/w=64\tau S\sqrt\eta$. As $p=1$ and $L=\tau S$, the growth
bound proves \eqref{eq:eta-rough} on the left half of the disk,
which lies in \eqref{eq:rect} since $2R\le d$. On the right
half use $|F(s)|\le\zeta(\alpha)\le2y$.

\subsection{Reflection and the sharp constant}\label{sub:eta-reflect}
Keep the hypotheses of \eqref{eq:eta-rough}, and write $\mathcal D$
for the multiset of zeros in $|\rho-z|\le R$. For
$\rho=\beta+\ii\gamma\in\mathcal D$ put
\[
 A_\rho=\alpha-\beta,\qquad t_\rho=\gamma-\phi,\qquad
 m_\rho=\exp(-(1-\beta)/T).
\]
We first convert the Gaussian bound into an interval estimate
without losing a constant. For every interval
$I=[v_1,v_2]\subset[-R,R]$ we have
\begin{equation}\label{eq:eta-interval}
 \color{Berry}
 \sum_{\substack{\rho\in\mathcal D\\t_\rho\in I}}m_\rho
 \le y\sqrt{\eta/\pi}\,|I|+k .
\end{equation}
Indeed if $|v|\le R$ then $|\phi+v|\le H$ and
$|\rho-z_{\phi+v}|\le2R+1/y<u$ for every $\rho\in\mathcal D$.
Thus \eqref{eq:eta-width} and the inner count give
\[
 Q(v)=\sum_{\rho\in\mathcal D}m_\rho
       \exp(-(v-t_\rho)^2/w^2)\le k .
\]
Integrate $Q$ over $I$ and add
$(\sqrt\pi w/2)(Q(v_1)+Q(v_2))$. Each term with $t_\rho\in I$
then contributes at least $\sqrt\pi w\,m_\rho$, since
$\int_a^\infty\ee^{-x^2}\dd x\le(\sqrt\pi/2)\ee^{-a^2}$ for
$a\ge0$ by translating $x$ by $a$. Division by $\sqrt\pi w$
proves \eqref{eq:eta-interval}. In particular
$\sum_{\mathcal D}m_\rho\ll S$.

For any $\lambda>0$, integrate \eqref{eq:eta-interval} over
the level sets of $\lambda/(\lambda^2+t^2)$ in $[-R,R]$.
Its integral over the line is $\pi$ and its maximum is
$1/\lambda$, so
\[
 \sum_{\rho\in\mathcal D}m_\rho
 \frac{\lambda}{\lambda^2+t_\rho^2}
 \le y\sqrt{\pi\eta}+\frac{k}{\lambda}.
\]
The displacement of a zero from the line absorbs its horizontal
weight to first order. In fact, with $A=A_\rho\le R\le T$ and
$U=\lambda^2+t_\rho^2$, we have
\[
 \frac{m_\rho^{-1}}{(A+\lambda)^2+t_\rho^2}
 \le\frac{1+2A/T}{U+A^2}\le\frac1U+\frac1{T^2},
\]
using $1-\beta\le A$, $\ee^v\le1+2v$ on $[0,1]$ and
$2AU/T\le A^2+U^2/T^2$. It follows that
\begin{equation}\label{eq:eta-poisson}
 \sum_{\rho\in\mathcal D}
 \frac{\lambda}{(A_\rho+\lambda)^2+t_\rho^2}
 \le y\sqrt{\pi\eta}+\frac k\lambda+O(y\lambda/T).
\end{equation}

Assume also $b_*\le R/8$. We now show that for $0<b\le\lambda\le R/8$,
\begin{equation}\label{eq:eta-slope}
 \color{Berry}
 \log\frac{|F(z-b)|}{2y}\le
 by\left(2\sqrt{\pi\eta}
             +O\left(\frac{\lambda}T+\frac{k}{y\lambda}\right)\right).
\end{equation}
All implied constants are absolute. The freedom to take $\lambda$
larger than $b$ will allow $b$ to be arbitrarily small.

Remove the zeros by putting
\[
 g(s)=F(s)\prod_{\rho\in\mathcal D}\frac{R}{s-\rho}.
\]
This is holomorphic on $|s-z|\le2R$ and zero-free on
$|s-z|\le R$. Each factor has modulus at most one on the outer
circle and at least $1/2$ at $s_*$. Since
$\#\mathcal D\le\ee\sum_{\mathcal D}m_\rho\ll S$,
\eqref{eq:eta-rough} and the maximum modulus principle give
\[
 \log|g|\le\log y+O(S)\quad (|s-z|\le2R),\qquad
 \log|g(s_*)|\ge\log y-O(S).
\]
On $|s-s_*|<3R/4$ choose the analytic logarithm
$B(s)=\log(g(s)/g(s_*))$ with $B(s_*)=0$.
Thus $\re B(s)\le C_3 S$ there for an absolute $C_3$.
The Schwarz lemma argument in \eqref{eq:bc} gives $|B|\ll S$
on $|s-s_*|\le R/2$. For $|s-z|\le R/8$ we have
$|s-s_*|\le R/4$, so Cauchy's estimate at radius $R/4$ gives
\begin{equation}\label{eq:eta-derivative}
 \max_{|s-z|\le R/8}|B''(s)|\ll S/R^2\ll y/T .
\end{equation}
Here $R/T=\tau$ is an absolute constant.

If $F(z-b)=0$ the claim is immediate. Otherwise, for $|x|\le b$
the segment from $z+x$ to $z+\lambda$ has length at most
$2\lambda$ and lies in the disk in \eqref{eq:eta-derivative}.
Hence
\[
 \log\frac{|g(z-b)|}{|g(z+b)|}
 =-\int_{-b}^{b}\re B'(z+x)\dd x
 =-2b\re B'(z+\lambda)+O(by\lambda/T).
\]
Only $g$ needs to be nonzero along the segment of integration.
At $z+\lambda$ we have
$B'=F'/F-\sum_{\rho\in\mathcal D}(z+\lambda-\rho)^{-1}$.
Restoring the factors at the two endpoints gives
\begin{align}
 \log\frac{|F(z-b)|}{|F(z+b)|}
 &=-2b\re\frac{F'}F(z+\lambda)
   +\sum_{\rho\in\mathcal D}J_\rho
   +O(by\lambda/T),\label{eq:eta-reflect}\\
 J_\rho&=\frac12\log\frac{(A_\rho-b)^2+t_\rho^2}
                               {(A_\rho+b)^2+t_\rho^2}
        +\frac{2b(A_\rho+\lambda)}
                    {(A_\rho+\lambda)^2+t_\rho^2}.\notag
\end{align}
Since $\log(1-v)\le-v$ for $0\le v<1$ and $A_\rho\ge0$,
the logarithmic term in $J_\rho$ is at most
\[
 -\frac{2bA_\rho}{(A_\rho+b)^2+t_\rho^2}
 \le-\frac{2bA_\rho}{(A_\rho+\lambda)^2+t_\rho^2}.
\]
Thus $J_\rho\le 2b\lambda/((A_\rho+\lambda)^2+t_\rho^2)$.
By absolute convergence and \eqref{eq:class},
\[
 |F(z+b)|\le2y,\qquad
 \left|\frac{F'}F(z+\lambda)\right|
 \le-\frac{\zeta'}\zeta(\alpha+\lambda)\ll1/\lambda ,
\]
using the Laurent expansion at one. Substitution in
\eqref{eq:eta-reflect} and \eqref{eq:eta-poisson} proves
\eqref{eq:eta-slope}, as $k\ge1$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:eta}]
Choose a sufficiently small absolute $0<a_1\le\tau/8$ and set
\[
 \lambda=a_1\epsilon T,\qquad \theta=\epsilon/2 .
\]
In \eqref{eq:eta-slope} the two error parameters are
$a_1\epsilon$ and $P/(a_1\epsilon Z)$. By choosing $a_1$ first
and then $C_*$ sufficiently large we can bound the entire error
in parentheses by $\epsilon/4$. Hence whenever the hypotheses
of \eqref{eq:eta-slope} hold, its slope is at most $1-3\epsilon/4$.

We may suppose $S_f(x)\ne0$ and write $N=x/|S_f(x)|$.
Take $B,K,C$ from Lemma~\ref{lem:eta-point}. We have
$y\ge C\theta^{-2}$ by $y\ge4E$ and the size condition on $Z/P$.
Suppose first that
\begin{equation}\label{eq:eta-length}
 BN+r\le H,\qquad
 \frac{K}{\theta y}\log(2N/\theta)\le\lambda .
\end{equation}
Since $\lambda\le r\le\delta$, the required rectangle lies in
$\Bbox(\delta,H)$. Lemma~\ref{lem:eta-point} gives $|\phi|\le BN$
and $0<b_*\le\lambda$ satisfying \eqref{eq:eta-point}. Here
$b_*=0$ is excluded by $|F(z)|\le2y$. Since $1-\theta\ge1/2$
and $b_*\le R/8$, all hypotheses of \eqref{eq:eta-rough} and
\eqref{eq:eta-slope} hold. Taking $b=b_*$ in the latter gives
\[
 |F(z-b_*)|\le 2y\exp((1-3\epsilon/4)b_*y),
\]
contrary to \eqref{eq:eta-point}.

If the first inequality of \eqref{eq:eta-length} fails,
$1/N\le 2B/H$ since $r\le1/4$ and $H\ge1$.
Failure of the second gives
\[
 \frac1N\le\frac4\epsilon
 \exp\left(-\frac{a_1\epsilon^2 S}{2K}\right).
\]
As $S\ge Z/P\ge C_*\epsilon^{-2}\log(2/\epsilon)$, we can
absorb the prefactor by halving the exponent after increasing
$C_*$. This proves \eqref{eq:eta-saving} with $c_*=a_1/(4K)$.
\end{proof}

\subsection{The threshold for prescribed counts}\label{sub:eta-prescribed}
The requirement of uniformity in $k$ in Theorem~\ref{thm:eta}
is essential. At a fixed count the spacing within the Gaussian
window is visible. For $a>0$ write
\[
 \Theta(a)=\sum_{j\in\mathbb Z}\ee^{-a^2j^2},\qquad
 D_\eta(k)=\frac1k\Theta\left(\frac{2\pi\sqrt\eta}{k}\right)
 =\frac1{2\sqrt{\pi\eta}}
   \sum_{n\in\mathbb Z}\exp\left(-\frac{n^2k^2}{4\eta}\right),
\]
where the last equality follows by Poisson summation.
Thus $D_\eta(k)$ decreases strictly in $k$ and extends continuously
to $k=\infty$ with value $1/(2\sqrt{\pi\eta})$. The extension
is jointly continuous for $\eta>0$ and $1\le k\le\infty$, by
uniform convergence on compact $\eta$-intervals.

\begin{proposition}\label{prop:eta-k}
Fix $\eta>0$ and let $G=\eta Z^2/P$. Along any sequence
$Z\to\infty$ with prescribed real $k=k(Z)\ge1$, test \textup{(ii)}
holds with $\mathfrak b=c/P$ for some fixed $c>0$ and a uniform
implied constant if and only if
\begin{equation}\label{eq:eta-k}
 \color{Berry}
 \liminf_{Z\to\infty} D_\eta(k)>1 .
\end{equation}
Any such $c$ satisfies $\ee^c\le\liminf D_\eta(k)$.
If the prescribed counts are unbounded, the liminf is
$D_\eta(\infty)$ and the threshold is that of Theorem~\ref{thm:eta}.
For fixed $k>1$ the admissible range is $0<\eta<\eta_k$, where
$\Theta(2\pi\sqrt{\eta_k}/k)=k$. These thresholds decrease
strictly to $1/(4\pi)$ as $k\to\infty$, with
\begin{equation}\label{eq:eta-asymptotic}
 \color{Berry}
 \eta_k=\frac1{4\pi}+\frac{\ee^{-\pi k^2}}{\pi}
            +O\bigl(k^2\ee^{-2\pi k^2}\bigr).
\end{equation}
For $k=1$ every fixed $\eta>0$ is admissible.
\end{proposition}

\begin{proof}
For necessity suppose \textup{(ii)} holds with $\mathfrak b=c/P$
but $\liminf D_\eta(k)<\ee^c$. Pass to a subsequence on which
$D_\eta(k)$ converges to this liminf.
Use Section~\ref{sub:fixed-neg} with $D=E$, $A=1$,
$u=r$ and $t=c/P$ for large $Z$. As there,
$H^{-1}+\exp(-cE/P)=o(1/N)$, and it suffices to check that
the outer count is everywhere less than $k$. Here $ry=E$ so
\eqref{eq:eta-width} is an equality. Extend the lattice to all
$j\in\mathbb Z$. Its Gaussian sum is maximal at a lattice point,
since all Fourier coefficients are nonnegative by Poisson
summation. As $\sigma_2\lambda=c+o(1)$ in \eqref{eq:fixed-example},
\[
 \sup_{|v|\le H}\frac{\Wcount_{\sigma_2,G}(v,r;r)}k
 \le\frac{\ee^{-c+o(1)}}k
        \Theta\left(\frac{2\pi y\sqrt\eta}{Yk}\right)
 =\ee^{-c+o(1)}\bigl(D_\eta(k)+o(1)\bigr)<1 .
\]
Indeed the normalized theta sum equals $D_{\eta(y/Y)^2}(k)$.
Since $y/Y\to1$, joint continuity on a compact neighborhood of
$\{\eta\}\times[1,\infty]$ makes the error uniform even for
unbounded $k$. This contradicts \textup{(ii)}, proving the
necessary bound.

For sufficiency we use the one-dimensional auxiliary function
of Cohn and Kumar~\cite[Proposition~9.6]{CK}. In the
normalization needed here, for $n\ge1$, $L,w>0$ and any real
$t_1,\ldots,t_n$ it gives
\begin{equation}\label{eq:eta-energy}
 \frac1n\sum_{i,j=1}^n\sum_{m\in\mathbb Z}
 \exp\left(-\frac{(t_i-t_j+mL)^2}{w^2}\right)
 \ge \Theta\left(\frac L{nw}\right).
\end{equation}
We detail the deduction to include coincident ordinates and
the diagonal. Put $a=L/(nw)$, $x_i=nt_i/L$. The function
$u\mapsto\ee^{-a^2u}$ is completely monotone and is $O_a(u^{-1})$
as $u\to\infty$, so the decay hypothesis in the cited result holds.
It gives a continuous nonnegative function $\psi$ supported on
$[-1,1]$ such that
\[
 h(x)=\int_{-1}^1\psi(\xi)\ee^{-2\pi\ii x\xi}\dd\xi
 \le\ee^{-a^2x^2},\qquad
 \psi(0)-h(0)=\Theta(a)-1 .
\]
The inequality at zero follows by continuity. For a positive
integer $M$ give the translates in \eqref{eq:eta-energy}
weights $(1-|m|/M)_+$. This can only decrease the sum.
Replace each Gaussian by $h(x_i-x_j+mn)$, retaining the
correction $1-h(0)$ on $i=j$, $m=0$. This gives a lower bound
even when different indices have the same ordinate.
With $K_M(t)=\sum_{|m|<M}(1-|m|/M)\ee^{2\pi\ii mt}$,
the weighted average of $h$ is
\[
 \frac1n\int_{\mathbb R}\psi(\xi)K_M(n\xi)
       \left|\sum_{i=1}^n\ee^{2\pi\ii x_i\xi}\right|^2\dd\xi
 \ \longrightarrow\
 \frac1{n^2}\sum_{\ell\in\mathbb Z}\psi(\ell/n)
       \left|\sum_{i=1}^n\ee^{2\pi\ii\ell x_i/n}\right|^2
 \ge\psi(0).
\]
Indeed, for fixed $n$ the substitution $t=n\xi$ followed by
periodization gives the Fej\'er means at zero of a continuous
periodic function, with an extra factor $1/n$ from the substitution.
The term $\ell=0$ gives the lower bound. Adding $1-h(0)$
proves \eqref{eq:eta-energy}.

Suppose now that \eqref{eq:eta-k} holds. By joint continuity we
can choose $\eta'>\eta$ and $\nu>0$ with $D_{\eta'}(k)\ge1+2\nu$
eventually along the sequence. Use \eqref{eq:eta-scales} and the
notation of Sections~\ref{sub:eta-growth} and~\ref{sub:eta-reflect}.
The preliminary bound \eqref{eq:eta-rough} is valid for any fixed
$\eta>0$ if we allow constants depending on $\eta$ and take $Z$
large. Indeed the only use there of the upper bound on $\eta$
is in $k(1+d/w)\ll_\eta S$. We may decrease $\tau$ and let
the constants depend on $\tau$ as well. Fix $\tau$ sufficiently
small and $A$ sufficiently large that
\[
 \ee^\tau\left(1+2\sum_{m\ge1}\ee^{-m^2A^2}\right)<1+\nu .
\]

For $I=[v_1,v_2]\subset[-R,R]$ list the $t_\rho\in I$ from
$\mathcal D$ as $t_1,\ldots,t_n$, with multiplicity. Since
$m_\rho\ge\ee^{-\tau}$, the estimate for $Q$ gives
\[
 \sum_{j=1}^n\ee^{-(v-t_j)^2/w^2}\le k\ee^\tau
 \qquad(v\in I).
\]
If $n>0$, apply \eqref{eq:eta-energy} with $L=|I|+Aw$. For
$m\ge1$ we have $t_i-t_j+mL\ge v_2-t_j+mAw$, so the sum over
$j$ at this translate is at most $k\ee^\tau\ee^{-m^2A^2}$ by
the bound at $v_2$. For the negative translate use $v_1$.
Including $m=0$ gives
\[
 \Theta(L/(nw))<k(1+\nu)
     <\Theta(2\pi\sqrt{\eta'}/k).
\]
Hence $L/(nw)>2\pi\sqrt{\eta'}/k$. With
$q=\sqrt{\eta/\eta'}<1$, this yields, also when $n=0$,
\begin{equation}\label{eq:eta-k-interval}
 \sum_{\substack{\rho\in\mathcal D\\t_\rho\in I}}m_\rho
 \le n\le\frac{q y}{2\pi}|I|+\frac{Ak}{2\pi\sqrt{\eta'}}.
\end{equation}

Use \eqref{eq:eta-k-interval} in place of \eqref{eq:eta-interval}.
Integration over the same level sets gives $qy/2$ in place of
$y\sqrt{\pi\eta}$ in \eqref{eq:eta-poisson}, with the remaining
terms $O(k/\lambda+y\lambda/T)$. The reflection argument therefore
gives \eqref{eq:eta-slope} with $q$ in place of $2\sqrt{\pi\eta}$.
The constants now depend only on the fixed choices above.
Take $\theta=(1-q)/2$ in Lemma~\ref{lem:eta-point} and
$\lambda=a_1(1-q)T$ with $0<a_1\le\tau/8$ sufficiently small.
As $k/(yT)=P/Z\to0$, the error in the slope is eventually
at most $(1-q)/4$. The argument from \eqref{eq:eta-length}
onwards proves \textup{(ii)} with $\mathfrak b=c/P$ for
some fixed $c>0$.

Finally for finite $k$, $D_\eta(k)$ decreases continuously
from infinity to $1/k$ as $\eta$ increases from zero to infinity.
The assertions about $\eta_k$ follow by strict decrease in $k$
and the formula for $D_\eta(\infty)$.
For \eqref{eq:eta-asymptotic} put $v_k=4\pi\eta_k-1$ and
$a_k=\pi k^2/(1+v_k)$. The Poisson formula gives
\[
 \sqrt{1+v_k}=1+2\ee^{-a_k}+O(\ee^{-4a_k}).
\]
Since $v_k\to0$, first $v_k\ll\ee^{-\pi k^2/2}$, so
$a_k=\pi k^2+o(1)$ and then $v_k\ll\ee^{-\pi k^2}$.
Consequently $\ee^{-a_k}=\ee^{-\pi k^2}
(1+O(k^2\ee^{-\pi k^2}))$. Squaring the display gives
\eqref{eq:eta-asymptotic}.
\end{proof}

\subsection{The order of the exponent near the threshold}\label{sub:gap}
Let $0<\eta<1/(4\pi)$, $\epsilon=1-2\sqrt{\pi\eta}$ and
$G=\eta Z^2/P$. Define $c_{\rm opt}(\eta)$ to be the supremum of
the $c>0$ for which \textup{(ii)} of Section~\ref{sub:ord-fixed}
holds with $\mathfrak b=c/P$ for all sufficiently large $Z$,
uniformly in $k\ge1$. Thus we ask for
\[
 \frac{|S_f(x)|}{x}\ll_{\eta,c} H^{-1}+\exp(-cE/P)
\]
under \eqref{eq:fixed-cancel}. The threshold on $Z$ may depend
on $\eta,c$. We take the supremum for each fixed $\eta$ before
letting $\epsilon$ tend to zero.

\begin{theorem}\label{thm:gap}
With the absolute constant $c_*$ of Theorem~\ref{thm:eta},
\begin{equation}\label{eq:gap-opt}
 \color{Berry}
 c_*\epsilon^2\le c_{\rm opt}(\eta)
 \le\min\big\{-\log(1-\epsilon),
                    \,2(-\log(1-\epsilon)-\epsilon)\big\}.
\end{equation}
In particular $c_{\rm opt}(\eta)\asymp\epsilon^2$ as
$\epsilon\downarrow0$. The same bounds hold for the supremum
restricted to any sequence $Z\to\infty$ with unbounded prescribed
counts $k$, even allowing the implied constant and starting
point to depend on the sequence.
\end{theorem}

The first upper bound comes from equally spaced zeros on a
vertical line. For the second we put the zeros on curves.
In the coordinate $V$ below, the factor $\cos^2\theta$ from the
horizontal weight compensates for the change of density under
$t=\tan\theta$. We detect the partial sum by one coefficient of
an exponential series whose size is governed by a Poisson probability.

\begin{proof}
The lower bound follows from \eqref{eq:eta-saving}. The first
upper bound follows from \eqref{eq:fixed-necessary}, or from
Proposition~\ref{prop:eta-k} for an unbounded prescribed sequence.
For the second fix $0<q<1-\epsilon$ and put
\[
 I(q)=2(q-1-\log q).
\]
Let $Z\to\infty$ and $k\to\infty$ at arbitrary relative rates.
For an unbounded prescribed sequence we work on a subsequence
with $k\to\infty$, since the asserted estimate must hold there
with the same constant. Write
\[
 P=\log(2+Z),\qquad E=kZ,\qquad S=E/P,\qquad
 Y=S^9,\qquad H=\exp(S^2).
\]
In particular $P=O(\log S)$ since $S\ge Z/P$. For fixed
$\eta,q$ we construct examples satisfying \eqref{eq:fixed-cancel} with
\begin{equation}\label{eq:gap-target}
 \frac{|S_f(x)|}x\gg_q S^{-19/2}\exp\big(-I(q)S-2\sqrt S\big).
\end{equation}
The loss $2\sqrt S+(19/2)\log S$ in the exponent is $o(S)$.

\smallskip
\noindent\textcolor{Teal}{\textit{The model and its realization.}}
Put $a=2qS$, $d=S^{-1/2}$ and $h=S^{-4}$. Let $\kappa$ be the
probability density $\ee^{-t/h}/(h(1-\ee^{-1}))$ on $[0,h]$,
zero elsewhere. Use the functions
\begin{equation}\label{eq:gap-model}
 \begin{aligned}
 K(w)&=\Lapl\kappa(w)=
 \frac{1-\ee^{-1-hw}}{(1-\ee^{-1})(1+hw)},&
 R(z)&=\frac{1-\exp(-a(1-z))}{1-\ee^{-a}},\\
 Q(w)&=R\big(\ee^{-d-w}K(w)\big),& w&=Y(s-1).
 \end{aligned}
\end{equation}
The singularity in the formula for $K$ is removable, so $Q$
is entire. The short averaging interval in $K$ lets us realize
the model using primes while keeping its coefficients separated
near the order of interest.

Since $R(0)=1$, expanding the logarithm for $|z|<1$ gives
\[
 -\log R(z)=\sum_{j\ge1} b_j z^j,\qquad
 b_j=\sum_{\ell\ge1}\frac{\ee^{-a\ell}(a\ell)^j}{\ell\,j!}\ge0 .
\]
By differentiation,
\[
 \sum_{j\ge1}j b_j\ee^{-jd}
   =\frac{a\ee^{-d}}{\exp(a(1-\ee^{-d}))-1}
   \ll_q S\exp(-q\sqrt S).
\]
Consequently $Q=\exp(\Lapl\mu)$ for $\re w\ge0$, with
\[
 \mu(t)=-\sum_{j\ge1} b_j\ee^{-jd}\kappa^{*j}(t-j).
\]
Here $\kappa^{*j}$ is the $j$-fold convolution. Each shifted
density has mass one, support in $[j,j(1+h)]$ and supremum
$O(1/h)$ by convolution with a probability density. Thus the
series converges absolutely in $L^1$ and
\[
 \sup_{t\ge1}t|\mu(t)|\ll h^{-1}\sum_{j\ge1}j b_j\ee^{-jd}=o(1).
\]

Apply Lemma~\ref{lem:prime} with both scale parameters equal to
$Y$. We have $\log(2H)=S^2+\log 2\le Y^{1/3}/2$ for large $S$.
It matters here that Lemma~\ref{lem:prime} requires no exponential
moment. Indeed, all terms in $\mu$ have the same sign and
\[
 \int_0^\infty\ee^t|\mu(t)|\dd t
 \ge\sum_{j\ge1} b_j\ee^{(1-d)j}=\infty ,
\]
since $d<1$ and $\sum_j b_j=\lim_{z\uparrow1}(-\log R(z))=\infty$.
As $Q$ is entire we obtain a real completely multiplicative
$f$ with $|f|\le1$ and
\begin{equation}\label{eq:gap-realize}
 F(s)=\ee^{g(s)}Q(Y(s-1)),\qquad
 \sup_{\Omega}|g|\ll\ee^{-Y/4},\qquad
 \Omega=\{\re s>2/3,\ |s-1|<2H\}.
\end{equation}

\smallskip
\noindent\textcolor{Teal}{\textit{Isolating a coefficient.}}
Set $m=\lceil2S\rceil+1$ and $\sigma=1/S$. Choose a fixed
smooth function $\psi$ supported in $(-1/4,1/4)$ and equal
to one on $[-1/8,1/8]$. With
$\widehat\psi(v)=\int_{\mathbb R}\psi(t)\ee^{-\ii vt}\dd t$,
Fourier inversion and absolute convergence give
\begin{align*}
 A&=\sum_{n\ge1}\frac{f(n)}{n^{1+\sigma/Y}}
               \psi\left(\frac{\log n}Y-m\right)\\
  &=\frac1{2\pi}\int_{\mathbb R}\widehat\psi(v)\ee^{-\ii mv}
                 F(1+(\sigma-\ii v)/Y)\dd v .
\end{align*}
On this line $|F|\le\zeta(1+\sigma/Y)\ll SY$, while
$|Q(\sigma-\ii v)|\ll1$ by \eqref{eq:gap-model} since
$|\ee^{-d-w}K(w)|\le1$. As $\widehat\psi(v)\ll(1+|v|)^{-2}$,
the tails $|v|>H$ for either function contribute $O(SY/H)$.
For $|v|\le H$ the argument of $F$ lies in $\Omega$. By
\eqref{eq:gap-realize} the total error in replacing $F$ by
$Q(\sigma-\ii v)$ in the integral is therefore
$O(\ee^{-Y/4}+SY/H)=O(\exp(-S^2/2))$.

Now expand $R$ itself in \eqref{eq:gap-model},
\[
 R(z)=1-\frac1{\ee^a-1}\sum_{j\ge1}\frac{a^jz^j}{j!}.
\]
For $j\ge1$ the integral of the $j$th power of
$\ee^{-d-w}K(w)$ against the same Fourier weight equals
\[
 \ee^{-jd}\int_{\mathbb R}\ee^{-\sigma t}
              \kappa^{*j}(t-j)\psi(t-m)\dd t .
\]
The expansion is absolutely summable on the line of integration.
For $j<m$ the support ends at $j(1+h)\le m-1+mh<m-1/4$,
and for $j>m$ it starts at $j\ge m+1$. Since $mh=o(1)$,
$\psi(t-m)=1$ throughout $[m,m(1+h)]$. The constant term
contributes $\psi(-m)=0$. Hence
\begin{equation}\label{eq:gap-coeff}
 A=-\frac{a^m\ee^{-md}}{(\ee^a-1)m!}
             \big(\ee^{-\sigma}K(\sigma)\big)^m
       +O\big(\exp(-S^2/2)\big).
\end{equation}
Here $-h\sigma\le\log K(\sigma)\le0$, $m\sigma=O(1)$ and
$md=2\sqrt S+O(S^{-1/2})$. By Stirling's formula the logarithm
of the modulus of the main term in \eqref{eq:gap-coeff} is
\begin{align*}
 &-a+m(1+\log(a/m))-md-\tfrac12\log m+O(1)\\
 &\qquad=-I(q)S-2\sqrt S-\tfrac12\log S+O_q(1),
\end{align*}
since $a=2qS$ and $m=2S+O(1)$. For fixed $q$ this main term
dominates the error in \eqref{eq:gap-coeff}.
For $B(u)=u^{-1-\sigma/Y}\psi((\log u)/Y-m)$, partial summation gives
\[
 |A|\le\sup_{|(\log u)/Y-m|\le1/4}\frac{|S_f(u)|}{u}
                 \int_1^\infty t|B'(t)|\dd t .
\]
The integral is $O(Y)$ since $t|B'(t)|\ll 1/t$ on the support,
an interval of logarithmic length $Y/2$. Thus there is some
$x=\ee^y$ with $|S_f(x)|/x\gg |A|/Y$ and
\begin{equation}\label{eq:gap-y}
 m-1/4\le y/Y\le m+1/4,\qquad y/Y>2S .
\end{equation}
This gives \eqref{eq:gap-target} since $Y=S^9$.

\smallskip
\noindent\textcolor{Teal}{\textit{The projected zero count.}}
Use $T=S/y$ as in \eqref{eq:eta-scales} and choose
\[
 u=r=\delta=PT=E/y,\qquad
 \alpha_0=\frac1{YT}=\frac{y}{SY}>2,\qquad
 b=Yr=P/\alpha_0<P/2 .
\]
In particular $\delta<1/4$ for large $S$, and
$\Bbox(\delta,H)\subset\Omega$. For the zeros $\rho$ in
this box put $w_\rho=Y(\rho-1)$, so $-b\le\re w_\rho\le0$.
We claim that for any bounded interval $J\subset\mathbb R$,
\begin{equation}\label{eq:gap-proj}
 \color{Berry}
 \sum_{\substack{\rho\in\Bbox(\delta,H)\\\im w_\rho\in J}}
          \exp(\alpha_0\re w_\rho)
 \le \frac a{2\pi}|J|+O(1+|J|).
\end{equation}

On $\re w\ge-P$ we have $\re(1+hw)\ge1/2$, so $K$ is
nonzero and admits a logarithm vanishing at zero. By
\eqref{eq:gap-model},
\[
 \frac{K'}K=h\left(\frac1{\ee^{1+hw}-1}-\frac1{1+hw}\right)
                =O(h).
\]
Thus $V(w)=w+d-\log K(w)$ is injective there with nonvanishing
derivative. Indeed integration along the segment between any
two points gives
$|V(w_1)-V(w_2)-(w_1-w_2)|\ll h|w_1-w_2|$.
The zeros of $R$ are simple since $R'(z)=-a/(1-\ee^{-a})$
at a zero. By \eqref{eq:gap-realize} each $w_\rho$ satisfies
$\exp(-V(w_\rho))=1-2\pi\ii n/a$ for some integer $n$.
As $V'$ never vanishes, each such zero is simple. With
$\theta_n=\arctan(2\pi n/a)$ we have
\[
 \im V(w_\rho)=\theta_n+2\pi l,\qquad
 \re V(w_\rho)=\log\cos\theta_n,\qquad l\in\mathbb Z .
\]
Each pair $(n,l)$ occurs at most once. Since
$|K(w_\rho)|\le\exp(hb)$ and $hb<d$, we have
\begin{equation}\label{eq:gap-cos}
 \exp(\alpha_0\re w_\rho)
 \le \exp(2\re w_\rho)
 =\ee^{-2d}|K(w_\rho)|^2\cos^2\theta_n
 \le\cos^2\theta_n .
\end{equation}
This is where the choice of the order $m$ just above $2S$
in \eqref{eq:gap-y} is used.

For any interval $J_0\subset(-\pi/2,\pi/2)$,
\[
 \sum_{\theta_n\in J_0}\cos^2\theta_n
 \le\frac a{2\pi}\int_{\tan J_0}\frac{\dd t}{1+t^2}+O(1)
 =\frac a{2\pi}|J_0|+O(1).
\]
Indeed the mesh in $t$ is $2\pi/a$, and comparison with the
integral on either side of zero costs at most one term per side.
If $\im w_{\rho_1},\im w_{\rho_2}\in J$, then
$|w_{\rho_1}-w_{\rho_2}|\le |J|+b$. The estimate for differences
of $V$ thus puts all corresponding $\im V(w_\rho)$ in an interval
of length at most $|J|+O(h(|J|+P))$, independently of the
location of $J$. Its intersections
with the disjoint intervals $2\pi l+(-\pi/2,\pi/2)$ have total
length at most $|J|+O(h(|J|+P))$. There are $O(1+|J|)$
nonempty intersections. Summing the preceding estimate over
them and using \eqref{eq:gap-cos} and $ahP=o(1)$ proves
\eqref{eq:gap-proj}.

With $ry=E$ we have equality in \eqref{eq:eta-width}.
Put $W=Yk/(y\sqrt\eta)\le P/(2Z\sqrt\eta)=o(1)$. For each
$|v|\le H$ the disk defining $K_v$ lies in the box, and hence
\begin{align}
 K_v&\le\sum_{\rho\in\Bbox(\delta,H)}
    \exp(\alpha_0\re w_\rho)
    \exp\left(-\frac{(\im w_\rho-Yv)^2}{W^2}\right)\notag\\
 &\le \frac{aW}{2\sqrt\pi}+O(1+W)
 =\frac{2q}{\alpha_0(1-\epsilon)}k+O(1) .\label{eq:gap-gauss}
\end{align}
The second line follows by applying \eqref{eq:gap-proj} to the
intervals on which the Gaussian exceeds $t$ and integrating over
$0<t<1$. Their integrated length is $\sqrt\pi W$. Thus
$K_v/k\le q/(1-\epsilon)+O(1/k)$ uniformly in $v$, since
$\alpha_0>2$. The strict gap $q<1-\epsilon$ gives $K_v<k$
as soon as $k$ is sufficiently large, without any growth
condition on $k$ relative to $Z$.

\smallskip
\noindent\textcolor{Teal}{\textit{Growth and conclusion.}}
Throughout the box, $|\ee^{-d-w}K(w)|\le\exp((1+h)b)$.
Thus \eqref{eq:gap-model} and \eqref{eq:gap-realize} give
\[
 X_v\le\sup_{\Bbox(\delta,H)}\log^+|F|
      \ll 1+a\exp((1+h)b)\ll S\sqrt{2+Z}.
\]
For $X=X_v$ or $K_v$ it follows that
$\log(2+X/E)\le 3P/4$ eventually, uniformly in $v$. Therefore
$V_0=ry/\log(2+X/(ry))\ge4S/3$ and
\[
 V_0\log(2+V_0/k)\ge\frac{4S}3\log(2+4Z/(3P))\ge E
\]
for large $Z$, since the logarithm is asymptotic to $P$.
Hence $\Escale_k(X,r)=E$ in both cases. As $u=r$,
\eqref{eq:gap-gauss} now proves all of \eqref{eq:fixed-cancel}.

Finally compare \eqref{eq:gap-target} with \textup{(ii)}. Since
$H^{-1}=\exp(-S^2)$, each fixed admissible $c$ satisfies
\[
 cS\le I(q)S+2\sqrt S+\tfrac{19}2\log S+O(1),
\]
where the constant may depend on $c,\eta,q$ and on the prescribed
sequence. First let $S\to\infty$, obtaining $c\le I(q)$.
Then let $q\uparrow1-\epsilon$ and take the supremum over $c$.
This proves the second upper bound in \eqref{eq:gap-opt}. Since
$2(-\log(1-\epsilon)-\epsilon)=\epsilon^2+O(\epsilon^3)$,
the claimed order follows.
\end{proof}

In particular a uniform lower bound of order $\epsilon$ is
impossible. The next construction improves the upper bound
in \eqref{eq:gap-opt} for small $\epsilon$.

For comparison, fix $1\le K<\infty$. There is a $c_K>0$ such
that \textup{(ii)} holds with $\mathfrak b=c_K/P$ uniformly for
$1\le k\le K$ and $0<\eta\le\eta_0=1/(4\pi)$ whenever $G\ge1$
and $Z$ is sufficiently large in terms of $K$. Indeed,
$D_{\eta_0}(K)>1$ by the terms with $n\ne0$ in the Poisson sum.
Choose $\eta'>\eta_0$ and $\nu>0$ so that
$D_{\eta'}(K)\ge1+2\nu$. This same margin holds for every
$1\le k\le K$, so the sufficiency proof of
Proposition~\ref{prop:eta-k} at $\eta_0$ is uniform on $[1,K]$.
For smaller $\eta$ both counts in \eqref{eq:fixed-cancel}
can only increase, and $\Escale_k(X,u)$ is nonincreasing in $X$.
Thus the hypotheses at $\eta$ imply those at $\eta_0$.

\subsection{A strict improvement of the quadratic constant}\label{sub:strict}
The second upper bound in \eqref{eq:gap-opt} has leading coefficient
one. We obtain a smaller bound for each sufficiently small
$\epsilon>0$ by keeping the full growth function in the proof.

\begin{theorem}\label{thm:strict}
Fix the function $U$ constructed in the proof of
Lemma~\ref{lem:front}, choosing $q$ and $\lambda$ once and for all.
Let $L$ be its growth function and put $\epsilon=1-2\sqrt{\pi\eta}$. There is an
absolute $b_0>0$ such that for all sufficiently small $\epsilon>0$,
\begin{equation}\label{eq:strict}
 \color{Berry}
 c_{\rm opt}(\eta)\le \mathcal I(\epsilon)
 :=2\max_{0\le b\le b_0}\{b-(1-\epsilon)L(b)\}
 <2[-\log(1-\epsilon)-\epsilon].
\end{equation}
With $v=L''(0+)>1$ and $w_3=L'''(0+)$, the upper bound satisfies
\[
 \mathcal I(\epsilon)=\frac{\epsilon^2}{v}
  +\left(\frac1v-\frac{w_3}{3v^3}\right)\epsilon^3+O(\epsilon^4).
\]
The same bound holds for the supremum restricted to any sequence
$Z\to\infty$ with unbounded prescribed counts $k$. In particular,
\[
 c_*\le\liminf_{\epsilon\downarrow0}
      \frac{c_{\rm opt}(\eta)}{\epsilon^2}
 \le\limsup_{\epsilon\downarrow0}
      \frac{c_{\rm opt}(\eta)}{\epsilon^2}
 \le 1/v<1 .
\]
\end{theorem}

The zeros of $R(z)$ in \eqref{eq:gap-model} lie on $\re z=1$. We deform this line and add a
second distribution of zeros on $|z|=3$. The relevant constraint
is on the angular projection after weighting by $|z|^{-2}$.
The extra circle allows us to increase the second derivative of
the growth along the positive axis while preserving that constraint.
We first give the continuous construction, then replace its measure
by zeros of an entire function.

\begin{lemma}\label{lem:front}
There is a real-valued continuous subharmonic function $U$ on
$\mathbb C$, invariant under conjugation, with $U(z)=O(1+|z|)$
and $U=0$ on $|z|\le1$. Its measure $\nu=\Delta U/(2\pi)$,
where $\Delta$ is the planar Laplacian, has the following properties.
\begin{enumerate}
\item It is supported on a graph $\Gamma=\{X(t)+\ii t:t\in\mathbb R\}$
and the circle $|z|=3$. The graph lies in $|z|\ge1$ and its
argument increases strictly from $-\pi/2$ to $\pi/2$. The graph
density with respect to $\dd t$ is bounded above and bounded away
from zero. Both this density and $X$ are smooth and bounded with
bounded derivatives of every order. The circle density is smooth.
\item For every arc $I$ of angles,
\begin{equation}\label{eq:front-proj}
 \int_{\arg z\in I}|z|^{-2}\dd\nu(z)\le\frac{|I|}{2\pi}.
\end{equation}
\item For some absolute $v>1$ and all sufficiently small $b>0$,
$\ee^b$ is outside the support, and
\begin{equation}\label{eq:front-growth}
 L(b):=\max_{|z|=\ee^b} U(z)=U(\ee^b)
      =b+\tfrac12 vb^2+O(b^3).
\end{equation}
With $L(0)=0$, this function on $b\ge0$ admits a real analytic
extension across zero. We take all derivatives there from the right.
\end{enumerate}
\end{lemma}

\begin{proof}
\noindent\textcolor{Teal}{\textit{The circle measure.}}
Write $a=1/20$ and $R=3$. For an even nonnegative function $q$
on the circle let $q_j=\int_{-\pi}^{\pi}q(\theta)\ee^{-\ii j\theta}
\dd\theta/(2\pi)$. Put
\[
 B(z)=R^2\int_{-\pi}^{\pi}\log(1-z\ee^{-\ii\theta}/R)
                  q(\theta)\frac{\dd\theta}{2\pi}
     =-R^2\sum_{j\ge1}\frac{q_j}j(z/R)^j\qquad(|z|<R).
\]
We choose $q$ rational in $\cos\theta$ with only possible pole
at $\cos\theta=3$ and vanishing at infinity as a rational function.
We require
\begin{equation}\label{eq:front-q}
 q_2=-a/8,\qquad B''(1)>1/10,\qquad
 q(\theta)\le(a/4)\sin^2\theta\quad (|\theta|\le\pi/2).
\end{equation}
To see this, first use a unit mass at $\pi$ and a symmetric
pair of total mass one at $\pm\pi/2$. Their separate contributions
to $q_2$ are $1,-1$ and those to $B''(1)$ are
$-9/16,18/25$, respectively, by integrating
$-\re\bigl((\ee^{\ii\theta}-1/R)^{-2}\bigr)$. With weights
$1-a/8$ and $1$ we get $q_2=-a/8$ and
\[
 B''(1)=\frac{18}{25}-\left(1-\frac a8\right)\frac9{16}
       =\frac{2061}{12800}>\frac1{10}.
\]
Approximate the two measures separately, in the weak topology, by
continuous even nonnegative densities supported in $\cos\theta<0$,
moving the pair slightly into that open semicircle.

For each such density $f$, put $u=(1-\cos\theta)/(3-\cos\theta)$.
On $0\le u\le1/2$ approximate
$\sqrt{f/(u(1-u))}$ uniformly by a real polynomial $p$, using
zero near $u=0$ for the quotient. Then $u(1-u)p(u)^2$ has the
prescribed rational form since $u\to1$ at infinity. It approximates
$f$ uniformly. On $\cos\theta\ge0$ the polynomial is uniformly
small and $u(1-u)=2(1-\cos\theta)/(3-\cos\theta)^2
\le\frac12\sin^2\theta$. Denote the two rational approximations
by $q^{[1]},q^{[2]}$ and set
\[
 q=\tau q^{[1]}+q^{[2]},\qquad
 \tau=\frac{-a/8-q^{[2]}_2}{q^{[1]}_2}.
\]
As the approximations improve, $\tau\to1-a/8>0$. This gives the
moment exactly, preserves the strict bound for $B''(1)$ by
continuity of its kernel, and gives the last inequality in
\eqref{eq:front-q} by taking the polynomial errors small enough.

Let $D=R(3+\sqrt8)$. The function $B$ continues to $\re z<D$.
Indeed, as a rational function of $\xi=\ee^{\ii\theta}$, $q$
has possible poles only at $3\pm\sqrt8$ and vanishes at infinity.
By partial fractions its positive Fourier part
$q_+(\xi)=\sum_{j\ge1}q_j\xi^j$ is rational with only possible
pole at $3+\sqrt8$. Since
$q=q_0+q_+(\xi)+q_+(1/\xi)$, we have $q_+(\infty)=-q_0$.
Thus $B'(z)=-R^2q_+(z/R)/z$ is regular at zero and has expansion
$M/z+O(1/z^2)$ at infinity with $M=R^2q_0$.
In particular $B(z)=M\log(-z)+C+O(1/z)$ at infinity in
$\re z\le 2$, using the branch real on the negative axis.

\smallskip
\noindent\textcolor{Teal}{\textit{Matching the two sides of the graph.}}
Define
\[
 \mathcal T f=f+(2-z)f',\qquad p_0(z)=a(z-1)/z,\qquad
 J(z)=-(\mathcal T B)(2-z)-p_0(z).
\]
There is a holomorphic $A$ on $\re z>0$, real on the real axis,
such that $\mathcal T A=J$. Indeed
$J'(2)=2B''(0)-a/4=-2q_2-a/4=0$, and we may take
\[
 A(z)=J(2)+(z-2)\left(c-\int_2^z
               \frac{J(\xi)-J(2)}{(\xi-2)^2}\dd\xi\right).
\]
The integrand is regular at $2$. In the common strip put $V=A+B$
and choose the real $c$ to give $V(1)=0$. Then
\[
 \mathcal T V(z)=(\mathcal T B)(z)-(\mathcal T B)(2-z)-p_0(z),
 \qquad V'(1)=0,\qquad V''(1)=2B''(1)-a>0 .
\]
In particular
\begin{equation}\label{eq:front-robin}
 \re(\mathcal T V)(1+\ii t)=-at^2/(1+t^2).
\end{equation}
As $|z|\to\infty$ with $\re z\ge1/2$ we have
$J(z)=-M\log z+C'+O(1/z)$, whence
\[
 A(z)=c_1 z-M\log z+C''+O(1/z)
\]
with $c_1$ real. For example, subtract from $A$ a function
$-M\log z+c_2$ whose image under $\mathcal T$ matches the logarithm
and constant in $J$, then integrate the remaining $O(1/z)$
divided by $(z-2)^2$ at infinity. The remainders have convergent
expansions in $1/z$ there. Hence on $1/2\le\re z\le3/2$ we have
$\re V=O(1)$ and $V'=c_1+O((1+|z|)^{-2})$.

For a small positive constant $\lambda$ let
$G_0(z)=z-1+\lambda V(z)$. Its real part is strictly increasing
in the real direction throughout this strip and has opposite signs
at its edges. Define $X(t)$ by $\re G_0(X(t)+\ii t)=0$.
Then $X$ is smooth and even, $X(0)=1$, and
\[
 X(t)=1+O(\lambda\min\{t^2,1\}),\qquad
 X'(t)=O\bigl(\lambda\min\{|t|,(1+t^2)^{-1}\}\bigr).
\]
These estimates follow by implicit differentiation and the bounds
on $V$ above. Higher derivatives are bounded as well.
Thus $X(t)^2+t^2\ge1+t^2/2$ and $X-tX'>0$ for sufficiently
small $\lambda$.

\smallskip
\noindent\textcolor{Teal}{\textit{The potential and its projection.}}
Write $z=x+\ii t$ and put
\[
 U(z)=\lambda R^2\int_{-\pi}^{\pi}
        \log|1-z\ee^{-\ii\theta}/R|\,q(\theta)\frac{\dd\theta}{2\pi}
     +\begin{cases}
       -\lambda\re B(z), & x\le X(t),\\
       \re(z-1+\lambda A(z)), & x>X(t).
      \end{cases}
\]
In the strip the piecewise summand is the maximum of its two
harmonic branches, since the right branch minus the left is
$\re G_0$. The circle potential is continuous and subharmonic.
Indeed, the circle mass in any disk of radius $r<1$ is $O(r)$,
so the local logarithmic singularity contributes
$O(r(1+|\log r|))$ uniformly. Thus $U$ is continuous and
subharmonic, and the expansions of $A,B$ give the stated growth.

For $|z|<R$ the circle potential equals $\lambda\re B$. Since
$X(t)>0$ and $X(t)^2+t^2\ge1+t^2/2$, the unit disk lies to the
left of $\Gamma$ or on it, so $U=0$ there. Near $1$ we have
$U=\max\{0,\re G_0\}$. On $|z|=\ee^b$ any point to the right of
$\Gamma$ has $t^2\le2(\ee^{2b}-1)$ and hence tends to $1$ as
$b\downarrow0$. The function $\re G_0(\ee^{b+\ii\theta})$ is even
in $\theta$, with second angular derivative $-(1+\lambda V''(1))<0$
at $(0,0)$, so it is strictly concave in $\theta$ nearby.
As $G_0(1)=0$ and $G_0'(1)=1$, the maximum for small $b>0$ is
$L(b)=G_0(\ee^b)>0$. This formula gives the analytic extension
from the right. For $b<0$ the radial maximum itself is zero.
We obtain \eqref{eq:front-growth} with
\begin{equation}\label{eq:front-v}
 v=1+\lambda V''(1)>1 .
\end{equation}

The circle part of $\nu$ is $\lambda R^2 q(\theta)\dd\theta/(2\pi)$.
On the graph the jump in normal derivative is $|G_0'|$, so the
other part is $|G_0'(z)|\,|\dd z|/(2\pi)$. These contributions
add even at intersections by linearity of the distributional
Laplacian. The graph density has the bounds in part~(1) by
the estimates on $V'$ and $X$. Along the graph, $X'=\im G_0'/\re G_0'$
and $\theta=\arg z$ satisfy
\[
 \left|\frac{\dd z}{\dd t}\right|=\frac{|G_0'|}{\re G_0'},
 \qquad
 \frac{\dd\theta}{\dd t}=\frac{X-tX'}{|z|^2}
   =\frac{\re(zG_0')}{|z|^2\re G_0'}>0 .
\]
Thus the weighted projection of the graph relative to
$\dd\theta/(2\pi)$ has density
\begin{align*}
 \frac{|G_0'(z)|^2}{\re(zG_0'(z))}
 &=1+\lambda\re(\mathcal T V)(1+\ii t)
       +O\bigl(\lambda^2\min\{t^2,1\}\bigr)\\
 &=1-\lambda a\,\frac{t^2}{1+t^2}
       +O\bigl(\lambda^2\min\{t^2,1\}\bigr).
\end{align*}
To check uniformity put $w=1+\ii t$. Since
$X=1-\lambda\re V(w)+O(\lambda^2)$, we have
\begin{align*}
 \re(zG_0'(z))&=1+\lambda\re(wV'(w)-V(w))+O(\lambda^2),\\
 |G_0'(z)|^2&=1+2\lambda\re V'(w)+O(\lambda^2).
\end{align*}
Indeed $V'$ and $(zV')'$ are bounded throughout the strip, and
$\re(wV'(w))=c_1+O((1+|t|)^{-1})$ since $c_1$ is real.
Thus the denominator is uniformly bounded away from zero.
On $|t|\le1$ smooth dependence on $\lambda$ gives an
$O(\lambda^2)$ remainder for the quotient in the $C^2$ norm
in $t$. It is even and vanishes at zero since $G_0'(1)=1$,
so it is $O(\lambda^2t^2)$ there. The second equality for the
density uses \eqref{eq:front-robin}. By \eqref{eq:front-q} the
circle adds at most
\[
 \frac{\lambda a}4\sin^2\theta
 =\frac{\lambda a}4\frac{t^2}{X^2+t^2}
 \le\frac{\lambda a}2\frac{t^2}{1+t^2}.
\]
The remaining margin absorbs the error since
$\min\{t^2,1\}\le2t^2/(1+t^2)$. Outside this semicircle only the
circle contributes, with bounded density $\lambda q$. Fixing
$\lambda>0$ sufficiently small proves \eqref{eq:front-proj}.
\end{proof}

\subsection{Discretizing the two measures}\label{sub:discrete}
Let $d>0$ be a small auxiliary parameter and put
\[
 U_d(z)=U(z)+9d\log^+(|z|/3),\qquad \nu_d=\Delta U_d/(2\pi).
\]
This adds $9d\,\dd\theta/(2\pi)$ on $|z|=3$, making the circle
density bounded away from zero. The bound in \eqref{eq:front-proj}
is multiplied by $1+d$, while \eqref{eq:front-growth} is unchanged.
All estimates involving a limit in this subsection are for fixed $d$.

Write $E_1^*(z)=(1-z)\exp z$. We claim
\begin{equation}\label{eq:front-rep}
 U_d(z)=\int\log|E_1^*(z/\xi)|\dd\nu_d(\xi).
\end{equation}
Indeed $\nu_d(\{|\xi-z|\le r\})\ll r$ for all $z,r$, by the
bounded densities. For $s=|z|\ge2$ the part with $|\xi|>2s$
is $O(s)$ by the quadratic bound for the logarithm near zero.
On $|\xi|\le2s$ the linear term costs $O(s\log(2s))$ by dyadic
summation, using $|\xi|\ge1$. The positive part of the other
term is at most $\log(1+s)$ per unit mass. Its negative part
integrates to $O(s)$ by integrating the masses of
$|\xi-z|\le2s\ee^{-t}$ over $t\ge0$. The same local estimate
gives continuity. Since $\Delta\log|z-\xi|=2\pi\delta_\xi$,
the difference in \eqref{eq:front-rep} is harmonic on the plane
and $O(s\log(2s))$ at infinity. Interior derivative estimates
make it affine. Its value and gradient vanish at zero, proving
the claim. On $|z|<1$ we can integrate the power series of
$\log E_1^*(z/\xi)$ term by term since $\int|\xi|^{-2}\dd\nu_d<\infty$.
The resulting holomorphic function vanishes at zero and has
real part $U_d=0$ throughout the disk. It is identically zero, so
\begin{equation}\label{eq:front-mom}
 \int \xi^{-j}\dd\nu_d(\xi)=0\qquad(j\ge2).
\end{equation}

Let $M_d$ be the total mass of the circle component of $\nu_d$.
Let $n$ tend to infinity through positive reals with $N=nM_d$
an integer. On the graph use
the signed cumulative mass coordinate from $t=0$ (negative for
$t<0$). On the circle use cumulative mass from $\theta=0$ over
one period. In both coordinates place a point at each midpoint
$(l+1/2)/n$, $l\in\mathbb Z$, in the coordinate range.
Write $\Xi_n$ for the resulting multiset. Conjugation acts on
the mass coordinates by $u\mapsto-u$ on the graph and
$u\mapsto M_d-u$ modulo $M_d$ on the circle. Both preserve
the midpoint grids, so $\Xi_n$ is invariant under conjugation.
The inverse coordinate maps to the two curves have bounded
derivatives of every positive order since the smooth densities
have bounded derivatives and positive lower bounds for fixed $d$. Set
\[
 P_n(z)=\prod_{\xi\in\Xi_n} E_1^*(z/\xi).
\]
The counting bound $\#\{\xi\in\Xi_n:|\xi|\le s\}\ll_d ns$
for $s\ge1$ gives $\sum_{\Xi_n}|\xi|^{-2}<\infty$. Thus the
product converges normally with zero multiset $\Xi_n$, and
\begin{equation}\label{eq:front-global}
 \log^+|P_n(z)|\ll_d n(1+|z|)\log(2+|z|).
\end{equation}
Here the same splitting as in \eqref{eq:front-rep} suffices
since only an upper bound is needed.

We record three consequences of this discretization. First,
for $|z|\le\ee^{-d/2}$ and the logarithm vanishing at zero,
\begin{equation}\label{eq:front-small}
 \log P_n(z)=O_d(n^{-7}).
\end{equation}
Indeed, for $j\ge2$ the sum of $\xi^{-j}$ over $\Xi_n$ is
$O_d(n^{-7}(1+j)^8)$ by \eqref{eq:front-mom} and quadrature. To see this,
apply the midpoint rule in the mass coordinate. For a smooth
function $f$ on the line with integrable derivatives through
order eight and vanishing boundary terms, the error in the
unnormalized sum is at most
$C n^{-7}\int|f^{(8)}|$. This follows by periodizing with period
$1/n$ and bounding each nonconstant Fourier coefficient by
$n(2\pi n |l|)^{-8}\int|f^{(8)}|$ for $l\ne0$. For the circle
write $\widehat f_m$ for the Fourier coefficients in the mass
coordinate, normalized by $1/M_d$. The midpoint sum minus
$n\int_0^{M_d} f(u)\dd u$ equals
\[
 N\sum_{l\ne0}(-1)^l\widehat f_{lN},\qquad
 |\widehat f_{lN}|\le
 \frac{1}{M_d(2\pi n|l|)^8}\int_0^{M_d}|f^{(8)}(u)|\dd u,
\]
by summing the Fourier series and integrating by parts eight
times. For $f=\xi^{-j}$ in either coordinate,
each derivative through order eight is
$O_d((1+j)^8|\xi|^{-2})$ for $j\ge2$, and on the line
$|\xi|$ is comparable to one plus the absolute mass coordinate.
This justifies the estimates and the periodization.
Summation against $-z^j/j$ proves \eqref{eq:front-small}.

Second, for $z_n\to z$,
\begin{equation}\label{eq:front-conv}
 \limsup_{n\to\infty}\frac1n\log|P_n(z_n)|\le U_d(z),
\end{equation}
with convergence to $U_d(z)$ off the support of $\nu_d$.
Indeed the normalized point measures converge on compactly
supported continuous functions by midpoint summation. Take
$A>2(1+\sup_n|z_n|)$ and insert a continuous cutoff between zero
and one, equal to one on $1\le|\xi|\le A$ and supported on
$1/2<|\xi|<2A$. On its support, replacing $\log|1-z_n/\xi|$ by
its maximum with $-M$ gives an upper bound and makes the kernels
converge uniformly for fixed $M$. The discarded tails of the
original kernel are $O(A^{-1})$ in both the integral and the
normalized sums, by dyadic summation of $O(|\xi|^{-2})$ with
constants depending on $d$ and the bound for $|z_n|$. Take the
upper limit in $n$, let $M\to\infty$ by monotone convergence,
then let $A\to\infty$. Off the support the logarithm needs no
truncation for large $n$ and we get equality in the limit.

Third, for every bounded interval $I\subset\mathbb R$,
\begin{equation}\label{eq:front-angle}
 \sum_{\substack{\xi\in\Xi_n,\ l\in\mathbb Z\\
                   \arg\xi+2\pi l\in I}}|\xi|^{-2}
 \le \frac{n(1+d)}{2\pi}|I|+O_d(1+|I|).
\end{equation}
An arc has at most two preimage intervals on each curve in the
chosen coordinates. On each bounded mass interval the number of
midpoints differs from $n$ times its length by at most two,
including any choice of endpoints. The graph weight
$(X(t)^2+t^2)^{-1}$ is integrable and of bounded variation in the
mass coordinate, since it is $O((1+t^2)^{-1})$ and its derivative
in $t$ is $O((1+|t|)^{-3})$. Partial summation on bounded
truncations therefore has an $O_d(1)$ error independent of
the truncation. Let the truncations increase to cover each
interval. The circle weight is constant. Now use
\eqref{eq:front-proj} with the factor $1+d$ and split $I$ into
half-open periods and a remaining arc, counting any endpoints
separately if needed.

\subsection{A coefficient and the realization by primes}\label{sub:strict-proof}
\begin{proof}[Proof of Theorem~\ref{thm:strict}]
By \eqref{eq:front-growth}, $L(0)=0$, $L'(0+)=1$ and
$L''(0+)=v>1$. Choose $b_0>0$ so small that $L''(s)>\ee^s$
and $\ee^s<3$ for $0\le s\le b_0$, and that
\eqref{eq:front-growth} holds throughout $0<s\le b_0$.
For sufficiently small $\epsilon>0$ there is a unique
$b_\epsilon\in(0,b_0)$ with $(1-\epsilon)L'(b_\epsilon)=1$.
This is the maximizer in \eqref{eq:strict}.

Fix such an $\epsilon$ and then fix $0<d<\epsilon^2$.
We let $Z,k\to\infty$ with $P,E,S,Y,H$ as in
Section~\ref{sub:gap}. Throughout this proof $o(S)$ and $o(1)$
refer to this limit with $\epsilon,d$ fixed. Put
\[
 q_*=1-\epsilon-d,\qquad n=2q_* S+O_d(1),
\]
choosing $n$ by rounding $2q_* S$ times the circle mass to the
nearest integer and dividing by that mass. In particular
$n/(2S)\to q_*$. We use the entire functions $P_n$ just constructed.

\smallskip
\noindent\textcolor{Teal}{\textit{Selecting the coefficient.}}
Write $P_n(z)=\sum_{j\ge0}c_{j,n}z^j$. Take $b=b_{\epsilon,d}$
to be the solution in $(0,b_0)$ of
\[
 q_*L'(b)=1+2d.
\]
It exists for all sufficiently small $\epsilon$ since
$(1+2d)/q_*\to1$ uniformly for $0<d<\epsilon^2$ as
$\epsilon\downarrow0$. For fixed $\epsilon$ we have
$b_{\epsilon,d}\to b_\epsilon$ as $d\downarrow0$.
For all sufficiently large $S$ there is an integer $m$ with
\begin{equation}\label{eq:strict-coeff}
 1+d\le \frac m{2S}\le1+3d,\qquad
 \log|c_{m,n}|\ge nL(b)-mb-o(S).
\end{equation}
Indeed, for fixed $0<s\le b_0$ we have
\[
 \log|P_n(\ee^s)|=nL(s)+o(S),\qquad
 \log\max_{|z|=\ee^s}|P_n(z)|=nL(s)+o(S).
\]
The first equality follows from \eqref{eq:front-conv} off the
support, and the second by applying its upper bound to convergent
subsequences of maximizing points. Here $U_d=U$ on these circles.

Choose $t>0$ with $b\pm t\in(0,b_0)$ so small that both
difference quotients of $q_*L$ at $b$ with steps $\pm t$
belong to $[1+3d/2,1+5d/2]$. By Cauchy's estimate on the two
circles,
\[
 |c_{j,n}|\ee^{jb}\le
 \exp\{nL(b\pm t)\mp jt+o(S)\}.
\]
Use the plus sign for $j>2S(1+3d)$ and the minus sign for
$j<2S(1+d)$. In both cases the exponent at the cutoff is at
most $nL(b)-dSt+o(S)$, and the bound decreases geometrically
away from the cutoff. Hence the sum of both tails is
$o(|P_n(\ee^b)|)$. Thus the sum of $|c_{j,n}|\ee^{jb}$ over the
remaining $O(S)$ indices is at least $|P_n(\ee^b)|/2$ for large
$S$. Taking the largest term costs only $O(\log S)$ in the
logarithm, proving \eqref{eq:strict-coeff} without a sign assumption.
Put $\mathcal I_d(\epsilon)=2[(1+3d)(b+d)-q_*L(b)]$.
Since $m\le2S(1+3d)$ and $n=2q_*S+O_d(1)$, it follows that
\begin{equation}\label{eq:strict-cost}
 \log|c_{m,n}|-md\ge -S\mathcal I_d(\epsilon)-o(S).
\end{equation}

\smallskip
\noindent\textcolor{Teal}{\textit{Realization.}}
Put $h=S^{-4}$ and use the probability density $\kappa$ and
$K=\Lapl\kappa$ of \eqref{eq:gap-model}. Now take
\[
 Q(w)=P_n(\ee^{-d-w}K(w)),\qquad w=Y(s-1).
\]
Writing $\log P_n(z)=\sum_{j\ge1}\ell_j z^j$ at zero,
\eqref{eq:front-small} gives
$|\ell_j|\ll_d n^{-7}\ee^{jd/2}$. The coefficients are real.
For $\re w>0$ we have $Q=\exp(\Lapl\mu)$ with
\[
 \mu(t)=\sum_{j\ge1}\ell_j\ee^{-jd}\kappa^{*j}(t-j),
 \qquad \sup_{t\ge1}t|\mu(t)|
 \ll h^{-1}\sum_{j\ge1}j|\ell_j|\ee^{-jd}
 \ll_d S^{-3}.
\]
Here $\|\kappa^{*j}\|_\infty\le\|\kappa\|_\infty\ll h^{-1}$
and $j\le t\le j(1+h)$ on the $j$th support. The series converges
absolutely in $L^1$, and $\mu$ is real and supported in $[1,\infty)$.
Thus Lemma~\ref{lem:prime} with $T_0=T=Y$ applies for large $S$
since $\log(2H)\le Y^{1/3}/2$. As $Q$ is entire we
obtain \eqref{eq:gap-realize} with this $Q$ and a real completely
multiplicative $f$ with $|f|\le1$.

Use the sum $A$ and cutoff $\psi$ preceding \eqref{eq:gap-coeff}
with this $m$ and $\sigma=1/S$. On $\re w=\sigma$ we have
$|Q(w)|\ll1$ by \eqref{eq:front-small}, so the Fourier tail and
realization errors are again $O(\exp(-S^2/2))$. The power series
of $P_n$ converges absolutely on $|z|\le\ee^{-d}$. Each term of
index $j\ge1$ is supported after inversion in $[j,j(1+h)]$,
and $mh=o(1)$. Thus only $j=m$ contributes, giving
\[
 A=c_{m,n}\ee^{-md}\big(\ee^{-\sigma}K(\sigma)\big)^m
     +O(\exp(-S^2/2)).
\]
As $m\sigma=O(1)$ and $\ee^{-h\sigma}\le K(\sigma)\le1$,
\eqref{eq:strict-cost} shows that the error is negligible.
Partial summation as in \eqref{eq:gap-y} costs $O(Y)$, with
$\log Y=o(S)$. We obtain $x=\ee^y$ satisfying
\begin{equation}\label{eq:strict-lower}
 \color{Berry}
 |y/Y-m|\le1/4,\qquad
 \frac{|S_f(x)|}{x}\ge
 \exp\{-S\mathcal I_d(\epsilon)-o(S)\}.
\end{equation}

\smallskip
\noindent\textcolor{Teal}{\textit{Checking the count at every height.}}
Let $T=S/y$ and $u=r=\delta=PT=E/y$. By
\eqref{eq:strict-coeff} and \eqref{eq:strict-lower},
\[
 \alpha_0=\frac{y}{SY}\ge 2(1+d)-\frac{1}{4S}>2,\qquad
 0<\delta=\frac{P}{\alpha_0Y}<\frac14
\]
for large $S$ since $d$ is fixed and $P=O(\log S)$. Thus
$\Bbox(\delta,H)\subset\Omega$, and for its zeros
$w_\rho=Y(\rho-1)$ satisfies $-P/2\le\re w_\rho\le0$.
As in the proof of \eqref{eq:gap-proj},
$V_0(w)=w+d-\log K(w)$ is injective on $\re w\ge-P$ and
$V_0'=1+O(h)$ there. Each zero satisfies
\[
 \ee^{-V_0(w_\rho)}=\xi\in\Xi_n,\qquad
 \im V_0(w_\rho)=-\arg\xi+2\pi l
\]
for an integer $l$. Each occurrence of $\xi$ and each $l$
determine at most one such zero. Multiplicities are preserved
since $-\ee^{-V_0}V_0'$ never vanishes. Also
$|K(w_\rho)|\le\exp(hP/2)$, so $hP/2<d$ gives
\[
 \exp(\alpha_0\re w_\rho)
 \le\exp(2\re w_\rho)=
 \ee^{-2d}|K(w_\rho)|^2|\xi|^{-2}\le|\xi|^{-2}.
\]
If $\im w_\rho$ lies in a bounded interval $J$, the corresponding
$\im V_0(w_\rho)$ lie in an interval of length at most
$|J|+O(h(|J|+P))$ by integration along segments.
Apply \eqref{eq:front-angle} to the reflected interval, replacing
$l$ by $-l$. Since $nhP=o(1)$, this gives
\[
 \sum_{\substack{\rho\in\Bbox(\delta,H)\\\im w_\rho\in J}}
       \exp(\alpha_0\re w_\rho)
 \le\frac{n(1+d)}{2\pi}|J|+O_d(1+|J|).
\]
Apply this estimate to the level sets of the Gaussian centered
at $Yt$ as in \eqref{eq:gap-gauss}. Their integrated length is
$\sqrt\pi W$, where
\[
 W=\frac{Yk}{y\sqrt\eta}=\frac{P}{\alpha_0 Z\sqrt\eta}=o(1).
\]
Thus the integrated error is $O_d(1+W)=O_d(1)$. Uniformly for
$|t|\le H$ we get
\begin{equation}\label{eq:strict-gauss}
 \frac{K_t}k\le\frac{n(1+d)W}{2\sqrt\pi k}+O_d(1/k)
 \le\frac{q_*(1+d)}{1-\epsilon}+o(1)<1 .
\end{equation}
Indeed, the first term equals $n(1+d)/(\alpha_0 S(1-\epsilon))$,
$\alpha_0>2$, $n/(2S)\to q_*$ and $k\to\infty$. The strict
margin is $(1-\epsilon)-q_*(1+d)=d(\epsilon+d)>0$.

Throughout the box the argument of $P_n$ has modulus at most
$\exp((1+h)P/2)$. By \eqref{eq:front-global} and
\eqref{eq:gap-realize},
\[
 X_t\le\sup_{\Bbox(\delta,H)}\log^+|F|
        \ll_d SP\sqrt{2+Z}.
\]
Since $ry=E=SP$, for $X=X_t$ or $K_t$ we obtain
$\log(2+X/E)\le P/2+O_d(1)\le3P/4$ for large $Z$. The
calculation following \eqref{eq:gap-gauss} gives
$\Escale_k(X,r)=E$. As $u=r$, this proves all of
\eqref{eq:fixed-cancel}.

\smallskip
\noindent\textcolor{Teal}{\textit{Removing the auxiliary parameter.}}
Since $H^{-1}=\ee^{-S^2}$, a coefficient $c>\mathcal I_d(\epsilon)$
in test \textup{(ii)} would contradict \eqref{eq:strict-lower}
as $S\to\infty$. For an unbounded prescribed sequence it suffices
to use a subsequence with $k\to\infty$. Thus every admissible $c$
satisfies $c\le\mathcal I_d(\epsilon)$ for each fixed $d$.
Only now let $d\downarrow0$. Since $b_{\epsilon,d}\to b_\epsilon$,
taking the supremum over $c$ gives
\[
 c_{\rm opt}(\eta)\le 2[b_\epsilon-(1-\epsilon)L(b_\epsilon)]
                    =\mathcal I(\epsilon).
\]
No uniformity of the quadrature errors in $d$ is needed.

Integrating $L''(s)>\ee^s$ twice and using $L(0)=0$ and $L'(0+)=1$
gives $L(b)>\ee^b-1$ for $0<b\le b_0$. At the
positive maximizer $b_\epsilon$ this gives
\[
 \mathcal I(\epsilon)
 <2\max_{b\ge0}\{b-(1-\epsilon)(\ee^b-1)\}
 =2[-\log(1-\epsilon)-\epsilon],
\]
where the last maximum occurs at $-\log(1-\epsilon)$.

\smallskip
\noindent\textcolor{Teal}{\textit{The third-order term.}}
In the formula for $\mathcal T V$ preceding \eqref{eq:front-robin}
the difference of the two terms involving $B$ is odd about $1$.
Consequently
\[
 V'''(1)-V''(1)=(\mathcal T V)''(1)=-p_0''(1)=2a.
\]
Differentiating the right-hand branch $L(b)=G_0(\ee^b)$ gives
\[
 w_3=G_0'(1)+3G_0''(1)+G_0'''(1)
    =1+\lambda(3V''(1)+V'''(1))=4v-3+2a\lambda .
\]
Since $v>0$, the analytic inverse function theorem applies to
$L'$ at zero. Comparing coefficients in
$L'(b_\epsilon)=(1-\epsilon)^{-1}$ gives
\[
 b_\epsilon=\frac{\epsilon}{v}
    +\left(\frac1v-\frac{w_3}{2v^3}\right)\epsilon^2
    +O(\epsilon^3).
\]
Substituting in \eqref{eq:strict} gives
\begin{align*}
 \mathcal I(\epsilon)
 &=2\epsilon b_\epsilon-vb_\epsilon^2
     +\epsilon vb_\epsilon^2-\tfrac13 w_3 b_\epsilon^3
     +O(\epsilon^4)\\
 &=\frac{\epsilon^2}{v}
    +\left(\frac1v-\frac{w_3}{3v^3}\right)\epsilon^3
    +O(\epsilon^4),
\end{align*}
since $2\epsilon b_\epsilon-vb_\epsilon^2
=\epsilon^2/v-v(b_\epsilon-\epsilon/v)^2$.
The lower bound follows from Theorem~\ref{thm:eta}.
\end{proof}

The expansion of $\mathcal I$ leaves open whether
$c_{\rm opt}(\eta)/\epsilon^2$ converges.

\section{Application to the Riemann zeta function}\label{sec:zeta}
For $x>1$ and $t\in\mathbb R$, write
\[
 S(x,t)=\sum_{n\le x}n^{\ii t}.
\]
Gonek, Graham and Lee~\cite{GGL} discuss the connection between
zeta sums and the Lindel\"of hypothesis. Dong, Wang and
Zhang~\cite{DWZ} study approximations and large values of these sums.
For bounds under the Riemann hypothesis see Yang~\cite[Theorem~5]{Yang}.
Harper~\cite{Harper} and Gao~\cite{Gao} study typical sizes and moments.
More recent work treats smooth approximations~\cite{DZZ1},
the distribution of the maximum over $x$ at a random
height~\cite{DZZ2} and moments of orders two to four~\cite{DWWZS}.
We give a proof of a zero count for $S(x,t)$ using the two
local propositions. We return to the implications of Yang's
estimate in Section~\ref{sec:rh}.

We use the notation
\[
 Q=\log T,\qquad y=\log x,\qquad \rho=\beta+\ii\gamma.
\]
Whenever $S(x,t)\ne0$ we write $N=x/|S(x,t)|$, so $N\ge1$.
We count non-trivial zeros $\rho$ of $\zeta$ with multiplicity. Put
\[
 n(u,r)=\#\{\rho:\ |\rho-(1+\ii u)|<r\}.
\]
Implied constants are absolute unless a dependence is indicated.

For $y>0$, $1\le k\le L$ and a constant $C$ to be fixed, put
\begin{equation}\label{eq:radius}
 J_y(L)=\frac{Q\sqrt L}{y^{3/2}},\qquad
 r_y(L,k)=C\,\frac{L}{y}
 \left(1+\frac{\log(2+J_y(L))}{1+\log(L/k)}\right).
\end{equation}

\begin{theorem}\label{thm:main}
There are absolute constants $c,C\ge 2$ and $T_0$ with the following
property. Suppose $T\ge T_0$ and
\begin{equation}\label{eq:large}
 T\le |t|\le 2T,\qquad |S(x,t)|=x/N,\qquad
 c\log(2N)\le y/2\le Q/4.
\end{equation}
There is a real $\phi$ with $|\phi-t|\le cN$ such that
\begin{equation}\label{eq:main}
 \color{Berry} n\bigl(\phi,r_y(L,k)\bigr)\ \ge\ 2k
 \qquad(c\log(2N)\le L\le y/2,\quad 1\le k\le L).
\end{equation}
Both $L$ and $k$ may be real. Whenever $r_y(L,k)\le1/4$,
the same $\phi$ also satisfies the two-disk inequality
\eqref{eq:zeta2} below for every integer $h\ge1$.
\end{theorem}

Taking $k=L$ gives at least $2L$ zeros in a disk of radius
\begin{equation}\label{eq:full}
 \ll \frac{L}{y}\log\left(2+\frac{Q\sqrt L}{y^{3/2}}\right).
\end{equation}
With $k=\sqrt L$, the term involving the logarithm in
\eqref{eq:radius} decreases by a factor $1+\tfrac12\log L$.
The same center works for both counts and for every intermediate
choice of $k$. The only lower bound on $y$ in \eqref{eq:large} is
$2c\log(2N)$. For fixed $k$, both $J_y(L)$ and
$L/(1+\log(L/k))$ are nondecreasing for $L\ge k$. Thus the
smallest radius in \eqref{eq:radius} occurs at
$L=\max\{k,c\log(2N)\}$. The extra flexibility in $k$ matters
when $k<c\log(2N)$.

\subsection{Proof of the zeta estimate}
We choose $c,C$ afresh for the zeta application. For $3T/4\le|\phi|\le3T$ we have
\begin{equation}\label{eq:ten}
 n(\phi,10)>Q
\end{equation}
for all sufficiently large $T$. Indeed the count with
$|\gamma-\phi|\le5$ is at least
$(5/\pi-2\cdot0.10076-o(1))Q$ by
Bellotti and Wong~\cite[Theorem~1.1]{BW}, using conjugation for
negative heights. The main term is obtained by differencing at
$|\phi|\pm5$, and the error at each endpoint is at most
$0.10076Q+O(\log Q)$. Since $0<\beta<1$, even the zeros
at the two endpoints lie at distance less than $\sqrt{26}<10$
from $1+\ii\phi$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:point} to $f(n)=n^{-\ii t}$.
Then $S_f(x)=\overline{S(x,t)}$ and $F(s)=\zeta(s+\ii t)$.
Choose $c$ at least as large as in the proof of
Theorem~\ref{thm:box}. The rectangle in Proposition~\ref{prop:point}
misses the pole at $1-\ii t$ since $B_0N\ll T^{1/(4c)}=o(T)$.
Denote the selected height for $F$ by $\phi_f$, put
$\phi=t+\phi_f$ and let $s_*=\alpha-b_*+\ii\phi_f$.
Then $|\phi-t|\le cN$ and $3T/4\le|\phi|\le3T$ for large $T$.

For each pair in \eqref{eq:main} use \eqref{eq:pars} with
\[
 J=J_y(L),\qquad
 m=\left\lceil A_0\bigl(p+\log(2+J)\bigr)\right\rceil .
\]
Here $A_0\ge8$ is an absolute constant to be fixed. We have
\[
 a\le64(A_0+1)\frac Ly\left(1+\frac{\log(2+J)}p\right).
\]
Choose $C=640(A_0+1)/a_0$, so $r_y(L,k)\ge10a/a_0$.
If $a\ge a_0$, then $r_y(L,k)\ge10$ and \eqref{eq:ten} gives
more than $Q\ge4k$ zeros.
Suppose $a<a_0$, so the disk $|s-s_*|\le16a$ misses the pole of $F$.

For $|s-(s_*+\ii t)|=16a$ we claim that
\begin{equation}\label{eq:vk}
 |\zeta(s)|\ll Q^{2/3}\exp(C_1Qa^{3/2}).
\end{equation}
For $\sigma=\re s\le1$ this is the Vinogradov--Korobov estimate
of Bellotti~\cite[Theorem~1.1]{Bellotti}, since
$\sigma\ge1-17a>1/2$ and $|\im s|\asymp T$. For $\sigma\ge1$ apply the maximum modulus
principle to $\zeta(s)\exp((s-1-\ii\phi)^2)$ on
\[
 1\le\sigma\le2,\qquad |\im s-\phi|\le T/4.
\]
On the left side the same estimate gives $O(Q^{2/3})$ and
on the right side we have absolute convergence. On the horizontal
sides Euler summation up to $\lfloor T\rfloor$ gives
$\zeta(s)\ll Q$, and the exponential has modulus at most
$\exp(1-T^2/16)$. This gives $|\zeta(s)|\ll Q^{2/3}$ for
$1\le\sigma\le2$ and $|\im s-\phi|\le1$, proving \eqref{eq:vk}.

Since $a\ge1/y$, we have $Q^{2/3}/y\le(Qa^{3/2})^{2/3}$.
Hence \eqref{eq:vk} yields
\[
 \max_{|s-s_*|=16a}\log(|F(s)|/y)\ll 1+Qa^{3/2}.
\]
Now $Qa^{3/2}=(64m/p)^{3/2}LJ$ and $J\le\exp(m/A_0)$. Thus
\[
 \frac{1+Qa^{3/2}}{L2^{m/2}}
 \le \bigl(1+(64m)^{3/2}\bigr)
      \exp\bigl(-((\log 2)/2-1/8)m\bigr).
\]
The implied constant in the bound for $\log(|F|/y)$
is independent of $A_0$. Since $m\ge A_0$, we may fix $A_0$
large enough for the stronger circle bound in
Proposition~\ref{prop:local}. Its first assertion gives at least
$2k$ zeros of $F$ within $9a$ of $1+\ii\phi_f$. Translation by
$\ii t$ gives non-trivial zeros of $\zeta$ in the open disk
since $9a<r_y(L,k)$ and $|\phi|\ge3T/4$.

If $r=r_y(L,k)\le1/4$, then $a<a_0$ and the translated closed
disk misses the pole. By the second assertion of
Proposition~\ref{prop:local} and \eqref{eq:twomass}, dropping
the weights gives, for every integer $h\ge1$,
\begin{equation}\label{eq:zeta2}
 n(\phi,\min\{r,2^{16}(L/y)(1+h/p)\})
          +\ee^{-h} n(\phi,r)\ge2k,\qquad p=1+\log(L/k).
\end{equation}
\end{proof}

\subsection{The relevant ranges}\label{sub:ranges}
For $T\le |t|\le2T$ and $2\le y\le Q/2$ there is an absolute $b>0$ such that
\begin{equation}\label{eq:direct}
 \frac{|S(x,t)|}{x}\ll x^{-1/2}+\exp(-by^3/Q^2).
\end{equation}
Indeed, for integers $2\le M\le |t|$ and $M<M'\le2M$,
Bellotti~\cite[Theorem~1.5]{Bellotti} gives
\[
 \abs{\sum_{M<n\le M'} n^{\ii t}}
 \ll M\exp\left(-\frac{(\log M)^3}{132.94357(\log |t|)^2}\right).
\]
Take the shift there equal to one and translate the index, treating a
single term trivially. Complex conjugation permits either sign of $t$.
Apply the estimate on dyadic intervals starting at
$\lfloor\sqrt x\rfloor$ and sum the resulting bounds. The left
endpoints $M$ satisfy $\log M\gg y$ and $\sum M\ll x$, and the
initial segment contributes $O(\sqrt x)$. This proves \eqref{eq:direct}.
Since $y^3/Q^2\le y/4$, it follows that
\begin{equation}\label{eq:J}
 |S(x,t)|=x/N\quad\Longrightarrow\quad
 y^3\ll Q^2\log(2N),\qquad J_y(L)^2\gg L/\log(2N).
\end{equation}
In particular, if $N\le y^\eta$ for fixed $\eta$, the range
$y\gg_\eta Q^{2/3}(\log Q)^{1/3}$ with sufficiently large implied
constant is already excluded.

In \cite[Theorem~1.1]{DWWZ} we obtained $L/360$ zeros with radius
$R=LQ/y^2$ for $y\ge\sqrt Q$, $N\le y^{1/100}$ and
$cN^6\le L\le y/2$ in the range $y\le Q/2$. Observe that
\[
 R^2=\frac Ly J_y(L)^2,\qquad R=\frac Ly\frac Qy,\qquad
 J_y(L)\le Q/y.
\]
After $C$ is fixed, we may increase $c$ in Theorem~\ref{thm:main}
so that \eqref{eq:J} gives
$C(1+\log(2+J_y(L)))\le J_y(L)$ throughout its range. Thus
$r_y(L,L)\le\min\{R,R^2\}$, with a gain tending to infinity over
both radii as $J_y(L)\to\infty$. This compares the formulas
on their common parameter range. In fact, under RH the large
sum hypothesis \eqref{eq:large} is impossible for $y\ge\sqrt Q$
for sufficiently large $c$, as shown in Section~\ref{sec:rh}.

\section{The local zero criterion}\label{sec:criterion}
For $0<\delta\le1/4$ let
\[
 \Ncal_\delta(u)=\#\{\rho:\ \beta\ge1-\delta,\ |\gamma-u|\le\delta\}.
\]
Every zero in the disk of radius $\delta$ about $1+\ii u$ contributes
to this count. In the following result $r_Y$ denotes \eqref{eq:radius}
with $y$ replaced by the starting value $Y$ of $\log x$.

\begin{theorem}\label{thm:criterion}
Let $c,C$ be as in Theorem~\ref{thm:main}. Fix $A,\eta>0$.
Suppose $T$ is sufficiently large in terms of $A,\eta$,
$T\le |t|\le 2T$, $3\le Y\le Q/2$ and $0<\delta\le1/4$.
Suppose that for some real $\ell,k$,
\begin{equation}\label{eq:choices}
 c\log(2Y^\eta)\le\ell\le Y/2,\quad 1\le k\le\ell,\quad
 r_Y(\ell,k)\le\delta.
\end{equation}
If
\begin{equation}\label{eq:windows}
 \Ncal_\delta(u)< 2k \qquad\text{for every } |u-t|\le cQ^\eta,
\end{equation}
then
\begin{equation}\label{eq:conclusion}
 \color{Berry} |S(x,t)|\ll_{A,\eta} \frac{x}{(\log x)^\eta}
 \qquad(\ee^Y\le x\le T^A).
\end{equation}
\end{theorem}

The choice $k=\sqrt\ell$ yields the following explicit length scale.

\begin{corollary}\label{cor:short}
Fix $0<\delta\le1/4$ and $A,\eta>0$. For a sufficiently large
constant $D_{\delta,\eta}$, put
\begin{equation}\label{eq:Y}
 \color{Berry}
 Y=D_{\delta,\eta}\frac{\log_2 T\,\log_3 T}{\log_4 T}.
\end{equation}
For all sufficiently large $T$ and $T\le |t|\le 2T$, the bound
\eqref{eq:conclusion} holds if
\[
 \Ncal_\delta(u)<2\sqrt{c\log(2Y^\eta)}
 \qquad (|u-t|\le cQ^\eta).
\]
\end{corollary}

The permissible count here grows like $(\log_3 T)^{1/2}$.
For $\eta=1/100$ this gives a saving of $(\log x)^{1/100}$
even at the lower endpoint. Proposition~\ref{prop:sharp} shows
that the order of $Y$ in \eqref{eq:Y} is necessary for each fixed
$\delta,\eta$, even if every window in \eqref{eq:windows} is
zero-free. This comparison does not determine the optimal constant.

\subsection{Proofs of the short-sum bounds}
For the longer sums we record an unconditional estimate. We include
the argument to keep the upper limit on $x$ separate from the local
zero hypothesis.

\begin{lemma}\label{lem:long}
If $2\le T\le|t|\le2T$ and $x\ge\sqrt T$, then
\begin{equation}\label{eq:long}
 |S(x,t)|\ll x T^{-1/12}.
\end{equation}
\end{lemma}

\begin{proof}
Write $U=|t|$ and $f(u)=t(\log u)/(2\pi)$. For $X\ge1$ let
$B(X)=\sum_{X<n\le 2X} n^{\ii t}$. We use van der Corput
differencing and the second derivative estimate, as in
\cite[Chapter~8]{IK}. For $1\le H\le X$ an integer, they give
\begin{align*}
 |B(X)|^2
 &\ll \frac{X^2}{H}+\frac XH\sum_{h=1}^{H}
   \left(X\sqrt{\frac{Uh}{X^3}}+\sqrt{\frac{X^3}{Uh}}\right)\\
 &\ll \frac{X^2}{H}+\sqrt{UXH}+\frac{X^{5/2}}{\sqrt{UH}}.
\end{align*}
Indeed, $|f''(u+h)-f''(u)|\asymp Uh/X^3$ on the interval of
summation for the $h$th difference. When $X\ge U^{1/3}$ take
$H=\lfloor XU^{-1/3}\rfloor$. This gives
\[
 |B(X)|\ll U^{1/6}X^{1/2}+U^{-1/6}X.
\]
For $X<U^{1/3}$ the first term dominates the trivial estimate.
Summing over $X=x/2,x/4,\ldots$ down to $X\ge1$ and adding the
bounded remainder yields
$|S(x,t)|\ll U^{1/6}x^{1/2}+U^{-1/6}x$.
For $x\ge\sqrt T$ this implies \eqref{eq:long}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:criterion}]
For $\sqrt T\le x\le T^A$ we have $y\le AQ$, so
\eqref{eq:long} implies \eqref{eq:conclusion}. Suppose now that
$Y\le y\le Q/2$ and $|S(x,t)|\ge x/y^\eta$. Write
$|S(x,t)|=x/N$, where $1\le N\le y^\eta$, and set
\begin{equation}\label{eq:scaling}
 L=\frac{y}{Y}\ell,\qquad k'=\frac{y}{Y}k .
\end{equation}
Since $\log(2u^\eta)/u$ decreases for $u\ge3$, we have
\[
 c\log(2N)\le c\log(2y^\eta)\le L\le y/2.
\]
Also $L/k'=\ell/k$ and $J_y(L)=(Y/y)J_Y(\ell)$, so that
$r_y(L,k')\le r_Y(\ell,k)\le\delta$.
By Theorem~\ref{thm:main} there exists $\phi$ with
$|\phi-t|\le cN\le cQ^\eta$ such that
\[
 \Ncal_\delta(\phi)\ge n(\phi,r_y(L,k'))\ge 2k'\ge 2k,
\]
contrary to \eqref{eq:windows}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:short}]
Take $\ell=c\log(2Y^\eta)$ and $k=\sqrt\ell$.
For fixed $D_{\delta,\eta}$, as $T\to\infty$,
\[
 \ell\sim c\eta\log_3 T,\qquad
 1+\log(\ell/k)\sim\tfrac12\log_4 T,\qquad
 \log(2+J_Y(\ell))\sim\log_2 T.
\]
Thus $r_Y(\ell,k)=(2Cc\eta+o(1))/D_{\delta,\eta}$.
Choosing $D_{\delta,\eta}>2Cc\eta/\delta$ ensures
\eqref{eq:choices} for all sufficiently large $T$.
Theorem~\ref{thm:criterion} now gives the result.
\end{proof}

\subsection{Allowing more zeros}
If one takes $k=\ell$, a convenient sufficient condition is
\begin{equation}\label{eq:many}
 \ell=\frac{\delta Y}{C(1+\log(2+Q\sqrt{\delta}/Y))}
       \ge c\log(2Y^\eta).
\end{equation}
Indeed $\ell\le\delta Y$, so $J_Y(\ell)\le Q\sqrt{\delta}/Y$
and $r_Y(\ell,\ell)\le\delta$. For fixed $\delta$, \eqref{eq:many}
holds when $Y\ge D'_{\delta,\eta}\log_2 T\,\log_3 T$ with
$D'_{\delta,\eta}$ sufficiently large and $Y\le Q/2$.
For a shrinking window, take $\delta=Q^{-1/4}$ and $Y=Q^{3/5}$.
Then $\ell\asymp Q^{7/20}/\log Q$, so \eqref{eq:windows} tolerates
a growing number of zeros in each such window.

\subsection{Two windows for zeta sums}
One can retain the starting length \eqref{eq:Y} and require
the smaller zero count only in a shrinking window.

\begin{corollary}\label{cor:zetatwo}
Fix $A,\eta,B>0$ and $0<\delta\le1/4$. Take $Y$ as in
Corollary~\ref{cor:short}. For a sufficiently large constant
$C_2=C_2(\delta,\eta,B)$ put $\delta_1=C_2\log_3 T/\log_2 T$.
For large $T$ and $T\le|t|\le2T$, \eqref{eq:conclusion} holds if
for each $|u-t|\le cQ^\eta$ we have
\begin{equation}\label{eq:zetacounts}
 \color{Berry}
 \Ncal_{\delta_1}(u)+\frac{\Ncal_\delta(u)}{(\log_2 T)^{B+1}}
 <2\sqrt{c\log(2Y^\eta)} .
\end{equation}
\end{corollary}

For instance, if $\Ncal_\delta(u)\le(\log_2 T)^B$, it suffices
that $\Ncal_{\delta_1}(u)<2\sqrt{c\log(2Y^\eta)}-1/\log_2 T$.

\begin{proof}
Use $\ell=c\log(2Y^\eta)$, $k=\sqrt\ell$ as before and
$h=\lceil(B+1)\log_3 T\rceil$.
Suppose $Y\le y\le Q/2$ and $|S(x,t)|\ge x/y^\eta$.
Use $L,k'$ from \eqref{eq:scaling}. Then $r_y(L,k')\le\delta$
and $p=1+\log(L/k')=1+\tfrac12\log\ell\sim\tfrac12\log_4 T$.
The inner radius in \eqref{eq:zeta2} is bounded by
\[
 2^{16}\frac{\ell}{Y}(1+h/p)
 \ll_{\delta,\eta,B}\frac{\log_3 T}{\log_2 T}.
\]
Take $C_2$ large enough for this to be at most $\delta_1$.
At the height $\phi$ given by Theorem~\ref{thm:main},
$|\phi-t|\le cN\le cQ^\eta$. Apply \eqref{eq:zeta2} there with
target $k'$. Since $\ee^{-h}\le(\log_2 T)^{-B-1}$, we obtain
\[
 2k'\le\Ncal_{\delta_1}(\phi)
       +(\log_2 T)^{-B-1}\Ncal_\delta(\phi)<2k
\]
by \eqref{eq:zetacounts}, contradicting $k'\ge k$.
Lemma~\ref{lem:long} covers larger $x$ up to $T^A$.
\end{proof}

\subsection{Sharpness of the length scale}
We combine two existing results to show that the order of
\eqref{eq:Y} cannot be reduced by imposing a zero-free window.

\begin{proposition}\label{prop:sharp}
Fix $0<\delta\le1/4$ and $h,B>0$. There are arbitrarily large
$T$, with $t\in[T,2T]$ and $x$ satisfying
\[
 \log x=y\sim h\,\frac{\log_2 T\,\log_3 T}{\log_4 T},
 \qquad \frac{|S(x,t)|}{x}=y^{-h+o(1)},
\]
such that $\Ncal_\delta(u)=0$ for every $|u-t|\le(\log T)^B$.
\end{proposition}

\begin{proof}
Let $U$ tend to infinity and take
\[
 y=h\,\frac{\log_2 U\,\log_3 U}{\log_4 U},\qquad x=\ee^y.
\]
Here $y=o((\log_2 U)^2/(\log_3 U)^2)$. Apply Dong, Wang and
Zhang~\cite[Theorem~1.2]{DWZ} with phase zero. Their relative error
is $O(1/y+y(\log_3 U)^2/(\log_2 U)^2)=o(1)$. Thus there is a set of
$t\in[1,U]$ of measure at least $U^{1-2/y}$ on which
\begin{equation}\label{eq:dwz}
 \frac{|S(x,t)|}{x}=(1+o(1))\rho_D(y/\log_2 U)=y^{-h+o(1)}.
\end{equation}
The last equality follows from \eqref{eq:hil}, since
$u=y/\log_2 U$ satisfies $u\log u\sim h\log y$.

Let $Z$ count the zeros with $\beta\ge1-\delta$ and
$0<\gamma\le2U$. Discard $t<\sqrt U$ and all $t$ within
$(\log U)^B+\delta$ of any of these ordinates. By the zero-density
estimate of Guth and Maynard~\cite[Theorem~1.2]{GM}, the discarded
measure is at most
\[
 \sqrt U+2\bigl((\log U)^B+\delta\bigr)Z
 \le\sqrt U+U^{15\delta/(8-5\delta)+o(1)}=o(U^{1-2/y}),
\]
since $15\delta/(8-5\delta)\le5/9$ and $y\to\infty$. We may therefore choose
$t\in[\sqrt U,U]$ satisfying \eqref{eq:dwz} outside the discarded
set. Put $T=t$. Then $\log_j T\sim\log_j U$ for $j=2,3,4$,
and the union of the windows in the proposition is contained
in $|\gamma-t|\le(\log U)^B+\delta$, where $0<\gamma<2U$
for large $U$. Hence none contains a zero.
\end{proof}

For any $0<D<\eta$, take $D<h<\eta$ and $B>\eta$.
The examples in Proposition~\ref{prop:sharp} satisfy
\eqref{eq:windows} for every $k\ge1$, and $y$ exceeds
$D\log_2 T\,\log_3 T/\log_4 T$. Also $x\le T^A$ for any fixed
$A>0$ and sufficiently large $T$ since $y=o(\log T)$. Yet
$y^\eta|S(x,t)|/x=y^{\eta-h+o(1)}\to\infty$.
Thus no such $D$ can replace $D_{\delta,\eta}$ in
Corollary~\ref{cor:short}.

\begin{remark}
Some upper control on $x$ is necessary in \eqref{eq:conclusion}.
For fixed $t$, Euler summation gives
$S(x,t)=x^{1+\ii t}/(1+\ii t)+O(1+|t|\log x)$, so
$|S(x,t)|/x\to(1+t^2)^{-1/2}$ as $x\to\infty$.
\end{remark}

\section{Comparison with a proof using RH}\label{sec:rh}

We isolate the role of RH in the zeta application. For recent
reports on formal verification and an account of the proof,
see \cite{Banks,Lean,Suth}. In this section we take RH as an
explicit input to Yang's theorem. This gives a second proof of
Theorem~\ref{thm:main} and allows us to omit the count hypothesis
in Theorem~\ref{thm:criterion}. The argument is specific to the zeta
sums and gives no such reduction for general $F$ in \eqref{eq:box}.

\begin{proposition}\label{prop:rh}
Assume RH and let $T\le |t|\le2T$ with $T$ sufficiently large.
\begin{enumerate}
\item With sufficiently large absolute $c,C$ in
Theorem~\ref{thm:main}, every pair satisfying \eqref{eq:large}
and the constraints in \eqref{eq:main} has $r_y(L,k)\ge10$.
Consequently one may take $\phi=t$.
\item Fix $A,\eta,\varepsilon>0$. Without any hypothesis on
$\Ncal_\delta$, we have $|S(x,t)|\ll_{A,\eta,\varepsilon}x/y^\eta$
throughout
\begin{equation}\label{eq:rhscale}
 (2\eta+\varepsilon)\frac{\log_2 T\,\log_3 T}{\log_4 T}
 \le y\le A\log T .
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Yang~\cite[Theorem~5, (3)]{Yang} with height parameter
$T/2$, using conjugation for negative $t$. For $2\le x\le\sqrt T$
the result is
\begin{equation}\label{eq:yang}
 |S(x,t)|\ll\Psi(x,Z),\qquad
 Z=(\log(T/2))^2(\log_2(T/2))^{20}.
\end{equation}
Indeed $x\le T/2$ and the entire range of $|t|$ lies between
$T/2+(\log(T/2))^2(\log_2(T/2))^{15}$ and $(T/2)^{1000}$.

Write $u=y/\log Z$. For $u\ge1$ we claim that
\begin{equation}\label{eq:dickupper}
 \frac{\Psi(x,Z)}x\le \exp(-u\log u+O(u)).
\end{equation}
Put $\lambda=(\log u)/\log Z\in[0,1/2]$, using $y\le Q/2$.
Let $n_Z$ denote the largest $Z$-smooth divisor of $n$ and write
$n_Z^\lambda=\sum_{d\mid n}g(d)$. Then $g$ is multiplicative,
$g(p^j)=p^{j\lambda}-p^{(j-1)\lambda}$ for $p\le Z$, $j\ge1$,
and $g(p^j)=0$ for $p>Z$, $j\ge1$. In particular $g\ge0$.
Since $\sum_{m\le X}m^{-\lambda}\le X^{1-\lambda}/(1-\lambda)$,
\begin{align*}
 \Psi(x,Z)
 &\le\sum_{n\le x}n^{-\lambda}n_Z^\lambda
   =\sum_{d\le x}\frac{g(d)}{d^\lambda}\sum_{m\le x/d}m^{-\lambda}\\
 &\le\frac{x^{1-\lambda}}{1-\lambda}\sum_{d\ge1}\frac{g(d)}d
   =\frac{x^{1-\lambda}}{1-\lambda}
     \prod_{p\le Z}\frac{1-p^{-1}}{1-p^{-1+\lambda}} .
\end{align*}
Convexity gives $p^\lambda-1\le(u-1)\log p/\log Z$ for $p\le Z$.
Thus the logarithm of the product is
$\ll\sum_{p\le Z}(p^\lambda-1)/p\ll u$, by
$\sum_{p\le Z}(\log p)/p\ll\log Z$. This proves
\eqref{eq:dickupper} since $\lambda y=u\log u$.

For part (1), set $v=y/\log Q$. As $\log Z\sim2\log Q$,
\eqref{eq:yang} and \eqref{eq:dickupper} give
\begin{equation}\label{eq:rhN}
 \log(2N)\gg1+v\log(2+v).
\end{equation}
For bounded $v$ use $N\ge1$. If $y\ge\sqrt Q$, then
$\log(2+v)\gg\log Q$, so \eqref{eq:rhN} contradicts
$c\log(2N)\le y/2$ for sufficiently large $c$.
Otherwise $J_y(L)\ge Q^{1/4}$. The function $w/(1+\log w)$ is
increasing for $w\ge1$, so \eqref{eq:rhN} and
$L\ge c\log(2N)$ yield $L/(1+\log L)\gg1+v$. Therefore
\[
 r_y(L,k)\ge\frac{C}{4v}\frac{L}{1+\log L}\ge10
\]
on choosing $C$ sufficiently large. By \eqref{eq:ten} the disk
at $\phi=t$ contains more than $Q\ge4k$ zeros.

For part (2), fix $h>0$ and take $y=h\log_2 T\,\log_3 T/\log_4 T$.
At this length we have
\[
 u\sim\frac{h}{2}\frac{\log_3 T}{\log_4 T},\qquad
 u\log u\sim\frac{h}{2}\log y .
\]
Consequently \eqref{eq:yang} and \eqref{eq:dickupper} yield
\begin{equation}\label{eq:rhpower}
 |S(x,t)|/x\le y^{-h/2+o(1)}.
\end{equation}
Take $h=2\eta+\varepsilon$. For any fixed $D_0>0$ the quotient
$u(\log u-D_0)/\log y$ is increasing above this endpoint for
large $T$, since $u=y/\log Z$ and $y/\log y$ is increasing.
Choosing $D_0$ to absorb the error in \eqref{eq:dickupper}
proves the estimate up to $\sqrt T$. Lemma~\ref{lem:long}
covers the rest of \eqref{eq:rhscale}.
\end{proof}

Under RH the windows in \eqref{eq:windows} are of course empty
since $\delta\le1/4$. For these choices of $c,C$, part~(1)
also proves Theorem~\ref{thm:criterion} directly, without using
the local zero count. Indeed, a sum with $|S(x,t)|\ge x/y^\eta$
and $Y\le y\le Q/2$
would give the admissible pair $L,k'$ in \eqref{eq:scaling}
with $r_y(L,k')\le\delta\le1/4$, contrary to part~(1).
Lemma~\ref{lem:long} covers the remaining lengths.

By part~(2) every coefficient above $2\eta$ suffices in
\eqref{eq:rhscale}, while Proposition~\ref{prop:sharp} excludes
every coefficient below $\eta$.

\begingroup\small
\section*{Acknowledgements}
The authors used OpenAI's ChatGPT for assistance with the proofs,
the constructions in Sections~\ref{sec:construction}--\ref{sec:finish}
and the exposition.
Z.~Dong and W.~Wang were supported by the National Natural Science
Foundation of China under grants 1240011770 and 1250012812,
respectively. H.~Zhang was supported by the Fundamental Research
Funds for the Central Universities (grant 531118010622), the National
Natural Science Foundation of China (grant 1240011979), and the
Hunan Provincial Natural Science Foundation of China (grant 2024JJ6120).
\par\endgroup
\renewcommand{\bibliofont}{\fontsize{9.5}{11.5}\selectfont}

\end{document}